\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{194962}
\definecolor{sea}{HTML}{007468}
\definecolor{clay}{HTML}{9C411F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered]{hyperref}
\newcommand{\papertitle}{Pressure distance and the cost of short equilibrium paths}
\hypersetup{pdftitle={Pressure distance and the cost of short equilibrium paths},pdfauthor={Mark Gladden - Astra 6.3}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\diag}{diag}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\mathrm d}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon Math #1}}
\allowdisplaybreaks[1]

\title{\papertitle}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For two distinct positive-temperature finite-range Gibbs states of a quantum spin chain, how much interaction is needed to join them by a short path in the pressure Hessian? With a fixed bound on the norm of a translated density admitting both endpoints, the least peak first moment of interaction norms for length at most $L$ has order $\log(1/L)$. Each path has finite range and the thermodynamic limit comes first. We prove a dimension-free susceptibility estimate and construct paths at the endpoint budget using two spectral labels. We prove nonattainment under slack, exhibit an active minimizing arc and quantify the effect of weak long interactions on finite changes and response near saturation. A separate slow-driving bound includes a static correction. For finite-memory processes and marked hyperbolic metrics we prove separation under uniform restrictions and collapse as these restrictions are removed. The metric construction includes paths of finite-support Green metrics. General Manhattan curves are twice continuously differentiable but can fail to admit a cubic expansion at every finite tilt.
\end{abstract}

\section{The price of a short path}
Give a term of log weight on $r$ consecutive sites the charge $(r-1)$ times its operator norm. It can cross $r-1$ different cuts. The following result allows a competitor to use any finite range, however large compared with its charge.

All logarithms are natural. We use the operator norm for an interaction and the full trace norm $\|D\|_1=\Tr |D|$ for a state difference. On an open chain take $G=-\beta H$, $Z(G)=\Tr e^G$, with $0<\beta<\infty$ and finite-dimensional sites. For a translation-invariant list $a=(a_r)$ of Hermitian interval terms use all complete starts, so
$G_n(a)=\sum_{r\le n}\sum_{i=1}^{n-r+1}\tau_i a_r$
where $\tau_i$ places the first site at $i$. Set
\[
 K(a)=\sum_{r\ge2}(r-1)\|a_r\|,\qquad
 P(a)=\lim_n n^{-1}\log Z(G_n(a)),\quad X_a=DP_a,\quad g_a=D^2P_a .
\]
Terms with holes pay for their assigned hull. Lists can be combined by right padding into one density. Padding affects only end terms in the pressure limit. For the next theorem use one density of norm at most $J$ translated at every start. A certificate at this density is any finite translated list with the same stationary Gibbs state. Its cost is $K$ of the list. The norm constraint is on the actual density. The charge of a path is the supremum over time of the infimum over such certificates. The range ceiling, when present, applies to the chosen densities. Endpoints prescribe states, meaning all stationary local expectations. Write $d_{m,J,H}$ for the infimum of lengths under the three indicated ceilings, with empty infimum $+\infty$. Paths are continuous and piecewise $C^1$ in a common finite density space for each competitor. Take the volume limit there before increasing the range. Write $ds^2=g_a(da,da)$ and $L=\int ds$.

\newpage
\begin{theorem}[Unrestricted range]\label{t:price}
Fix distinct stationary Gibbs states $A,B$ on the same finite spin space with finite-range, positive-temperature representatives of norm at most $J$. The least peak charge (infimum) among paths of length at most $L$ satisfies
\[
 \mathcal K_J(L)\asymp_{A,B,J}\log(1/L)\qquad(L\downarrow0).
\]
With charge cap $H$ and density range at most $m$, the distance satisfies
$-\log d_{m,J,H}(A,B)\asymp_{A,B,J}\min(m,H)$ as the minimum diverges. At every interior point of the upper paths one can require a pair of translates with nonzero commutator.
\end{theorem}

The resource is a sum of norms. A bound on the norm of a sum after cancellation would describe a different problem. At arbitrary finite volume allow different site dimensions and onsite terms of any size. For each $r\ge2$ let $j_r$ bound the sum of norms at \emph{each start} with that hull length. Put $K=\sum(r-1)j_r$. A maximum over individual cuts need not control this envelope. For instance, disjoint terms of respective cut spans $1,\ldots,n$, each of norm one, have maximum cut sum one and require $K\ge n(n+1)/2$.

\begin{theorem}[Susceptibility]\label{t:susc}
In every such open volume, for at most one Hermitian probe $U_i$ at each complete start $i$, supported in $[i,i+\ell-1]$,
\begin{equation}\label{eq:susc}
 D^2\log Z_G\Big(\sum_i U_i,\sum_i U_i\Big)
 \le \ell e^{CK}\sum_i\|U_i\|^2
\end{equation}
with a numerical $C$. No bound on the number of nontrivial tensor factors in a term is required.
\end{theorem}
Our constants $c,C>0$ may vary between estimates. They are numerical in the proof of Theorem~\ref{t:susc}. Duhamel differentiation at $\rho=e^G/Z(G)$ gives the Bogoliubov--Kubo--Mori (BKM) covariance
\[
 g_G(U,U)=\int_0^1\Tr\rho^s\bar U\rho^{1-s}\bar U\,ds\le\Var_\rho U,\qquad
 \bar U=U-\Tr(\rho U)I .
\]
Indeed the logarithmic mean of two eigenvalues lies below the arithmetic mean. Ordinary variance cannot be bounded above by invoking \eqref{eq:susc}. Products give the optimal onsite constant one at zero charge. For bonds $K Z_i Z_{i+1}$ of Ising spins the odd transition eigenvalue is $\tanh K$, so the susceptibility per site of $\sum Z_i$ tends to $(1+\tanh K)/(1-\tanh K)=e^{2K}$. A small transverse field preserves this value to arbitrary accuracy at each fixed $K$ by continuity. Thus $C\ge2$. The theorem bounds a finite-volume quadratic form. The constants in the two-sided path orders may also depend on the chosen fixed endpoints and $J$.

\subsection{What the comparisons share}
If a convex $C^2$ pressure has gradient $X$, then for a fixed test $U$
\begin{equation}\label{eq:dual}
 |\dd X(U)|\le \sqrt{g(U,U)}\,ds .
\end{equation}
This is Cauchy--Schwarz, with an extra factor $\sqrt{\lambda}$ on the right if the metric is $g/\lambda$. Conversely, for pressure $f$ along a chord, if $f(1)-f(0)-f'(0)\le\eta<1$ and $\int f''\le M$, then
\begin{equation}\label{eq:chord}
 \int_0^1\sqrt{f''}\le\sqrt{\eta\log(1/\eta)}+\sqrt{M\eta}.
\end{equation}
Use $\int(1-t)f''\le\eta$, splitting at $1-\eta$ and applying Cauchy--Schwarz twice. The zero case follows by a limit. These comparisons explain the two questions in Table~\ref{tab:map}. Which tests have controlled susceptibility? Which admissible intermediate points nearly saturate two supporting planes?

\begin{table}[ht]
\caption{Where the estimates enter. Fixed probes use \eqref{eq:dual} in all three equilibrium models. The bath comparison also involves the inverse generator.}\label{tab:map}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Setting & Separation or obstruction & Construction or sharpness\\
\midrule
Quantum chain & Theorems~\ref{t:susc}, \ref{t:price}, interval tests and the first moment & Two labels and \eqref{eq:chord}, Section~\ref{s:labels}\\
Attainment & Growing windows exclude slack minima, Theorem~\ref{t:slack} & Active arcs, Theorem~\ref{t:active} and Proposition~\ref{t:trade}\\
Small budgets & Arbitrary signed block tests, Lemma~\ref{l:signed} & Cubic saving and range threshold, Theorems~\ref{t:cubic} and~\ref{t:ceiling}\\
Populations & Rare counts and coherent terms, Theorem~\ref{t:sat} & Pinching, intermediate changes and switches, Theorems~\ref{t:pin}, \ref{t:inter}, \ref{t:switch}\\
Slow driving & Ordered inverse and static correction, Theorem~\ref{t:bath} & Termwise tails in a Gaussian sampler, Section~\ref{s:bath}\\
Finite memory & Conditional Fisher information, Theorem~\ref{t:memory} & Mixture rows and a separate intermediate kernel\\
Marked metrics & Localized word probes, Theorem~\ref{t:cap} & Normalized chords and changing random walks, Section~\ref{s:green}\\
\bottomrule
\end{tabularx}
\end{table}

The arguments have three separate starting points. Appendix~\ref{a:scale} proves Theorem~\ref{t:susc} directly in finite volume. The proofs about growing windows in Appendices~\ref{a:window} and~\ref{a:signed} use that bound for different purposes, respectively to detect motion and to optimize a signed test. Appendix~\ref{a:rare} rescales the latter problem when the density of defects tends to zero. The symbolic and geometric arguments start afresh in Section~\ref{s:memory}.

The dynamic comparison needs a rate hypothesis of its own. The static distance can decrease while relaxation slows down. On the geometric side Theorem~\ref{t:defect} supplies a continuous Hessian for paths in a quotient space. Theorems~\ref{t:floor} and~\ref{t:sharp} explain why a bound uniform in the endpoints and a third derivative would be stronger than the calculus used here.

The dimension-independent nearest-neighbor estimate of Rouz\'e and Stilck Fran\c ca \cite[Theorem 5.2, (5.5) and Remark 5.3]{rf} already gives a useful fixed-range result. Block the largest cut span $r\ge1$. The two incident bond norms sum to at most $2K$. Summing their profile $C\exp[-ce^{-8K}\sqrt j/(1+2K)]$ over block distances costs $C(1+2K)^2e^{16K}$. The squared norm of each grouped onsite probe costs another factor $r$ by Cauchy--Schwarz. Thus already this route bounds the onsite BKM form by $Cr(1+2K)^2e^{16K}\sum_i\|U_i\|^2$, enough for exponential order at a fixed range ceiling and density bound. Even one weak long link can make this last factor useless. We give the scale argument in Appendix~\ref{a:scale}. It builds on real-time Gibbs transport \cite{hast,capel} and doubled trace methods \cite[Lemma 9 and Proposition 10]{kk}, \cite[Appendix A]{rf}. Kim and Garc\'ia-Pintos \cite[Theorem S8, (S22)--(S23)]{kim} obtain a single-exponential Hessian moment in fixed Pauli geometry, where range controls the count of terms at a distance. Scandi and Alhambra \cite[Theorem 8, (293)--(300)]{sa} give holomorphy for specified translated perturbations assuming a surface bound, clustering and a real-time locality estimate. Here the only interaction input to \eqref{eq:susc} is the per-start envelope. In particular, the price of a weak scale must tend to zero with its strength.

\section{Separation and the two-label path}\label{s:labels}
The following consequence of the proof of Theorem~\ref{t:susc} will also be useful for regularity. Across $n$ consecutive cuts crossed only by a fixed finite-range envelope, ordinary covariance of contractions to opposite sides is $O(e^{-cn})$ with envelope-dependent constants, allowing arbitrary terms wholly outside. By attaching a classical bit on one side controlling a change of log weight there, and balancing its two probabilities by a scalar bias, the difference of remote means obeys the same bound. Indeed half this difference is covariance with the sign of the bit.

\paragraph{Passage to pressure.}
A split changes log partition by at most $K$ by Lipschitz continuity. Concatenation gives existence and $|\log Z_n-nP|\le K$. At fixed range cut the two ends of a subinterval in turn. The preceding bit comparison, losing at most one range at a cut, gives convergence of all bulk means, also with a fixed local real tilt, uniformly on compact sets. The resulting stationary state gives the limiting first derivatives by averaging. For contractions $U,V$ on fixed windows the normalized mean of $U$ at a complex tilt $zV$ has bounded second derivative on a small numerical disc. Indeed
$\|e^{A+iB}\|_1\le\Tr e^A$ for Hermitian $A,B$ by the Lie product formula and Schatten H\"older, and the normalized denominator is within $1/2$ of one on a smaller disc by Cauchy's estimates. A forward quotient thus costs $O(t)$ error. At separation $j$ the bit comparison bounds the quotient by $Ce^{-cj}/t$. Take $t=e^{-cj/2}$ for domination. At fixed displacement take the bulk limit first, then $t\to0$. Summing by domination gives locally uniform convergence of the second derivatives per site. Integrating on segments proves $P\in C^2$ and identifies $X_a$ and $g_a$.

For a fixed finite-range $a$ the stationary marginal and open Gibbs matrix satisfy
\begin{equation}\label{eq:open}
 \lambda_a^{-1}\rho_n(a)\le (X_a)_n\le\lambda_a\rho_n(a)
\end{equation}
as in \cite[Lemma 2.1]{hmo}. Here is a direct proof. Write $G=G_0+V$ on cutting out the interval. Expand $e^{-tG_0}Ve^{tG_0}$ in nested commutators. For range $r$, after $q$ enlargements of the running hull of an initial term its length is at most $r(1+q)$. At most $2r$ starts enlarge it and at most $r(1+q)$ are internal. Disjoint commutators vanish. Choosing the enlarging positions and using the exponential factorial gives a majorant
$C_a\sum_q(C_a|t|)^q e^{C_a(1+q)|t|}/q!$.
Thus $e^{-tG_0}e^{tG}$ and its inverse are uniformly bounded up to $t=1/2$ by their differential equations. Multiply by the adjoint there, conjugate back, normalize and restrict, then take the bulk limit. By operator monotonicity of log, two such representatives of the same state have open weights differing by $O(1)$ modulo scalars. Their pressure increments agree under any common tilts. Finite Gibbs variation gives $P(a)\ge h(Y)+Y(a)$ for every stationary $Y$ with entropy rate $h$, with equality for $X_a$ by \eqref{eq:open} and bounded relative entropy. Any maximizing state gives the same gradient by convexity.

For a Hermitian contraction $U$ of length $\ell$ apply \eqref{eq:susc} to all translates at tilts $|t|\le h$. Integrate with weight $h-|t|$, divide by volume and pass to the limit. The second difference is at most $h^2\ell e^{C(K+(\ell-1)h)}$. Let $h\downarrow0$. This proof permits any pointwise certificate with identical pressure increments, without differentiating its choice. By \eqref{eq:dual} and trace duality with any fixed separating window,
\begin{equation}\label{eq:trace}
 \Delta=\|A_\ell-B_\ell\|_1\le\sqrt\ell\int e^{CK(t)/2}\,ds\le\sqrt\ell e^{CH/2} L.
\end{equation}
Use any measurable upper bound for the charge, or just the peak. Indeed the pointwise estimate passes to the infimum over certificates before integration. Some fixed $\ell$ has $\Delta>0$, so $H\ge(2/C)\log(\Delta/(\sqrt\ell L))$. The given densities also certify $(m-1)J$. In particular $d_{m,J,H}\ge (\Delta/\sqrt\ell)\exp[-C\min(H,(m-1)J)/2]$.

\paragraph{Construction at the endpoint budget.}
Join each nontracial endpoint $X=X_a$ to the trace $\tau$ separately. Put $p=P(a)$, $b=p-\log d$ for spin dimension $d$. Then $|b|\le J$ and $b\ge\tau(a)>-J$, since equality at $-J$ would force $a=-JI$. Entropy subadditivity gives $h(X)<\log d$ since some marginal is nontracial. Hence $X(a)>\tau(a)$. Let $r$ be the range of $a$, take $l=\lfloor m/2\rfloor\ge r$ and split $G_l(a)/l$ at the midpoint of these means into high and low projections $E,T$, assigning equality to $E$. Then
$X_l(T)+\tau_l(E)\le C_a e^{-c_a l}$.
Indeed in the open Gibbs state and trace the scaled log moments of $G_l(a)$ tend to $P((1+t)a)-p$ and $P(ta)-\log d$. Apply exponential Markov with small fixed negative and positive $t$, respectively, then \eqref{eq:open}.

On two blocks let $H_l=\sum_{i=1}^l a_i$ include starts entering the second block, and write $P_{UV}=U\otimes V$. Set
\[
 lv=P_{EE}H_lP_{EE}+lbP_{TT}-lJ(P_{ET}+P_{TE}).
\]
Thus $\|v\|\le J$. The probability of missing $EE$ in $X$ is at most $2X_l(T)$ by stationarity, and similarly for $TT$ in $\tau$. For any projection $Q$ and contraction $U$, state Cauchy--Schwarz gives $|\rho(U-QUQ)|\le2\sqrt{\rho(I-Q)}$. Therefore $X(v)=X(a)+O(e^{-cl})$ and $\tau(v)=b+O(e^{-cl})$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.13cm,y=1cm,font=\small]
\foreach \i/\lab/\col in {0/E/ink,1/E/ink,2/E/ink,3/T/sea,4/T/sea,5/E/ink,6/E/ink}{
 \draw[draw=\col,fill=\col!8] (\i,0) rectangle ++(.94,.58);
 \node[text=\col] at (\i+.47,.29) {$\lab$};}
\foreach \i/\lab/\col in {1/H_l/ink,2/H_l/ink,3/-lJ/clay,4/lb/sea,5/-lJ/clay,6/H_l/ink}{
 \draw[\col,thick] (\i-.53,.64) -- (\i-.53,.79) -- (\i+.47,.79) -- (\i+.47,.64);
 \node[above,text=\col] at (\i-.03,.8) {$\lab$};}
\draw[ink,very thick,->] (.04,-.23)--(1.9,-.23);
\draw[ink,very thick,->] (1.04,-.44)--(2.9,-.44);
\node[anchor=west] at (3.15,-.34) {two retained start groups};
\end{tikzpicture}
\caption{One grid in the proof of Theorem~\ref{t:price}. Each box holds $l$ spins. The $H_l$ entries are compressed to their indicated sectors. The arrows show the two-block supports allowed for starts in the first run. The last $E E$ pair of a run can have starts reaching the final block. An unlike pair pays $-lJ$ instead.}\label{fig:grid}
\end{figure}

The sum with one-site shifts of $v$ is the average of $l$ grid sums of $lv$. By convexity bound log partition by the average of their log partitions. A grid has $N$ complete blocks, $N-1$ pairs and $O(l)$ unused sites. Its labels commute with that grid. For a run of $s$ equal labels the log partition within the sector costs at most $(s-1)lp+l\log d+C_0$, $C_0=2(r-1)J$. This is immediate for $T$. For $E$ compress the entire sum for $(s-1)l$ starts. Scalar Jensen in a compression eigenbasis bounds the trace exponential by the full trace exponential. Drop at most $r-1$ starts entering the final block, then use the split bound (Figure~\ref{fig:grid}). This includes $s=1$, with empty log partition zero. Thus a run is charged only one end loss, independently of $s$. Each change pays $-lJ$, so a word with $w$ changes costs at most
$Nlp+C_0-lb+w(C_0-l(J+b))$.
Sum over $2\binom{N-1}w$ words and take volume to infinity at fixed $l$. Thus
\[
 P(v)\le p+l^{-1}\log(1+e^{C_0-l(J+b)}).
\]
For $u=a,0$ the supporting-plane remainder at $v$ is at most $\eta=Ce^{-cl}$. Apply \eqref{eq:chord} with $M=4J$. Join the two halves, omitting a tracial half. Use effective range $\min(m,1+\lfloor H/J\rfloor)$, or range of order $\log(1/L)$ for a prescribed small length. This proves the orders in Theorem~\ref{t:price}.

To ensure literal noncommutation, pad to the effective range $m$ larger than both endpoint ranges. Take traceless end factors $X,Z$ with $[Z,X]\ne0$ and a nonzero Hermitian middle $M$ trace-orthogonal to the middle coefficients of both vertices $v$ expanded in end bases. There are at most $2d^4$ constraints. Scale $W=X\otimes M\otimes Z$ to norm $J$. Replace internal vertices, including an internal zero, by $(1-\epsilon)u+\epsilon W$. In the commutator with the shift by $m-1$, trace against the two outer factors and both disjoint middles. Short left terms miss the shared site, short right terms miss the far end, and the surviving coefficient is a nonzero multiple of $[Z,X]$ times the squared $W$ coefficient. The old affine support subtracted along each chord leaves values in $[0,\eta]$. The new values lie in $[-2J\epsilon,\eta+2J\epsilon]$ by Lipschitz continuity. Integrated curvature with weight $\min(t,1-t)$ is the endpoint sum minus twice the midpoint, hence $O(\eta+J\epsilon)$. Split off both end intervals of length $\eta$ as in \eqref{eq:chord} and use $0<\epsilon\le\eta$. This proves the assertion for the chosen representatives.

\section{Slack, stationarity and observation on a growing window}
Now allow infinite lists in $\mathcal B$ with $\|x\|_{\mathcal B}=\sum r\|x_r\|<\infty$. A path is strongly absolutely continuous, with Bochner velocity $v$ and speed $q=\sqrt{g_x(v,v)}$. Use length $\int q$ and energy $\int q^2$ on unit time. The energy infimum equals squared distance by Cauchy--Schwarz and the new clock $\int_0^t(q+\epsilon)/(L+\epsilon)$, whose inverse is Lipschitz and whose new energy is at most $(L+\epsilon)L$. Impose a finite cap $B$ on $\mathcal C(x)=\sum w_r\|x_r\|$, $w_r\asymp r$ for $r\ge2$, $0\le w_1<\infty$. In particular $K$ leaves onsite fields free.

\begin{theorem}\label{t:slack}
Pressure on $\mathcal B$ is Fr\'echet $C^2$. Different feasible stationary states have positive finite distance. If one endpoint admits a strictly feasible representative, neither length nor energy has a minimizer between them. More generally, along any minimizer between different states the infimum of the charge over all representatives of the current state equals $B$ at every time. On a free interval an energy-stationary path with locally bounded variation of its velocity is state-constant, provided variations by every fixed finite-slot test times a smooth interior cutoff are admitted in both signs.
\end{theorem}

Feasibility here concerns the actual absolutely continuous lift, and endpoints specify states. Strict feasibility means cost strictly below $B$. The nonattainment conclusion also applies with an open cap between any two distinct feasible states. Energy stationarity means vanishing first variation on compact subintervals, with the stated test class. An active constraint may preclude one sign of a proposed variation.

Here and below $p_x=DP_x$ denotes also the stationary state. We need the following observation principle.
\begin{lemma}\label{l:detect}
On bounded $K$ sets, $\sqrt{g_x(v,v)}\le C\sum\sqrt r\|v_r\|$. For any fixed $x,v\in\mathcal B$ with $g_x(v,v)>0$ and $b>0$,
\[
 \liminf_{R\to\infty}\|(p_{x+bv/\sqrt R})_R-(p_x)_R\|_1>0 .
\]
Furthermore $p_x=p_y$ exactly when $x-y$ has constant density expectation across all stationary states.
\end{lemma}
Appendix~\ref{a:window} proves the regularity and the lemma. The first inequality comes directly from Theorem~\ref{t:susc}. Our proof of the second controls high spectral frequencies. Even a single log $aZ+t\sqrt a X$ with Pauli matrices has limiting curvature one at zero as $a\to\infty$, though all fixed-$t$ states converge to the same projector.

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{t:slack}]
Equation \eqref{eq:trace} persists by the lemma, and the chord gives finiteness. Write $\mathcal D$ for the constant-expectation subspace. Integration of $DP$ shows a translation by $k\in\mathcal D$ adds only its common expectation to pressure. Thus time-dependent absolutely continuous shifts in $\mathcal D$ preserve both costs. The quotient charge $\inf_{k\in\mathcal D}\mathcal C(x+k)$ is continuous in the lift and depends only on the state. At any strict point choose one fixed shift giving margin nearby, interpolating it to zero by a cutoff supported there. Convexity preserves feasibility.

On a strict interval with changing states choose a strong differentiability point $\tau$ where some fixed local mean has nonzero derivative, also a Lebesgue point of $q$, and of $q^2$ for energy. Put $x=x(\tau)$, $v=\dot x(\tau)$, $d=b/\sqrt R$, $x_j=x(\tau+jd)$, $p_j=p_{x_j}$, $\sigma_j=(p_j)_R$. The $o(d)$ error from the linear increment costs $o(1)$ by \eqref{eq:trace} on its chord. Hence $\|\sigma_1-\sigma_0\|_1\ge c>0$. For fixed $N>4/c$, telescope twice to get
\[
 c\le 2/N+\tfrac{N-1}2\max_{1\le j<N}\|\sigma_{j+1}-2\sigma_j+\sigma_{j-1}\|_1.
\]
By tracelessness some effect $W$ in slot $R$ gives $(2p_j-p_{j-1}-p_{j+1})(W)\le-\kappa<0$.

Keep the path unchanged outside $[\tau+(j-1)d,\tau+(j+1)d]$. A chord $a\to z$ in time $d$ costs $(p_z-p_a)(z-a)/d$ in energy by integration. Move the middle vertex of two such chords to $y=x_j+hW$, $h=\eta/R$. The change times $d$ is exactly
\[
 h(2p_j-p_{j-1}-p_{j+1})(W)+(p_y-p_j)(2x_j-x_{j-1}-x_{j+1})+2h(p_y-p_j)(W).
\]
The last two terms are $O(h\sqrt R)o(d)=o(h)$ and $O(h^2 R)$ by the lemma. Since $w_R h\le C\eta$, the moved vertex fits the margin for small $\eta$ and its chords are feasible by convexity. They are strongly absolutely continuous even if the original velocity is only integrable. Fix small $\eta>0$ and gain at least $\kappa h/(2d)$ in energy. The original chords cost $2d q(\tau)^2+o(d)$ uniformly over these finitely many indices. The gain is of order $d$, beating the Lebesgue-point error for energy. For length compare $2d q(\tau)+o(d)$ with $\sqrt{2d E_{\rm new}}$. This requires no square integrability of the original speed. Thus every strict component of a minimum is state-constant. Its quotient charge is constant as well, so it cannot end at an active point.

For stationarity write $w=h(t)W$ with smooth compactly supported $h$, $p_s=DP(x+sw)$. Then
\[
 E_s-E_0=s\int p_s'(w')\,dt-\int(p_s-p_0)(dv)
\]
by integration by parts with the vector measure $dv$. Divide by $s$ and use $C^2$ continuity on the compact path. Stationarity gives $D_t^2p_x(W)=-g_x(W,dv)$, of variation bounded by $C\sqrt R\,|dv|$ for all slot-$R$ contractions. Choose the above $\tau$ also with $|dv|([\tau,\tau+Nd])=O_\tau(Nd)$ by measure differentiation. Testing against a triangular tent of height $d$ bounds every second difference by $O_\tau(N\sqrt R\,d^2)=o(1)$, contradicting the effect just constructed. Each variation is taken at fixed $R$.
\end{proof}

\paragraph{A shorter discrimination argument under an extra variance bound.}
Shortening used just one fixed $b$. At the chosen $x,v$ pick a local Hermitian $F$ with $g_x(v,F)\ne0$ by finite approximation. Suppose $G_R(F)$ has \emph{ordinary} variance at most $VR$ in the two open states at $x,x+bv/\sqrt R$, with $V$ independent of fixed $b$ for all sufficiently large $R$ depending on $b$. This holds, for example, for fixed finite-range $x,v$ by Lemma~\ref{l:mix}. On adding a small detector field, normalized open pressure differs from pressure by $O(1/R)$ uniformly in a fixed neighborhood by the split estimate. Bracketing derivatives by the two secants at $\pm R^{-1/2}$ and using bounded limiting curvature costs $O(R^{-1/2})$. The two open means per site therefore differ by at least
$(b|g_x(v,F)|/2-C)/\sqrt R$ eventually. For large fixed $b$ the spectral midpoint test has both errors $O(b^{-2})$ by Chebyshev.

For either parameter $z$, $D((p_z)_R\Vert\rho_R(z))\le4K(z)$. Indeed cutting the two seams changes the log weight by norm at most $2K(z)$, bounding both terms of the Gibbs relative entropy difference. Restrict to the interval, average positions by convexity and take the ambient limit by lower semicontinuity. An open error $e$ and stationary error $p$ satisfy $p\log(1/e)\le4K(z)+\log2$ by binary data processing. Thus one large $b$ makes both stationary errors less than $1/4$. This suffices for the two-chord argument. Theorem~\ref{t:susc} alone does not imply the extra variance premise. Appendix~\ref{a:window} proves the full lemma for every $b$.

\begin{corollary}[Strict loss at each fixed range]\label{t:fixed}
In Theorem~\ref{t:slack}, suppose both endpoints have feasible lifts through range $m$, and one is strictly feasible in the unrestricted quotient. Then the length infimum at this fixed $m$ is strictly larger than the unrestricted one.
\end{corollary}
\begin{proof}
Choose an orthogonal Hermitian basis of identity and traceless letters of norm at most one. Expand in words, remove outer identities and collect translates, retaining each nonempty pattern with nonidentity ends once. This gives linear coordinates modulo $\mathcal D$. Indeed translation and scalars are gauges, and the tracial form on the section is diagonal positive by orthogonality. Locally on this finite section $g$ dominates a positive multiple of the Euclidean metric. For this step use Ji and Wang \cite[Theorem 1.1, (1.2), Section 2.1]{jw} at inverse temperature one. On the open chain the distinct translates are traceless contractions of bounded size, diameter, overlap and total strength per site on each bounded coordinate ball. Their normalized trace Gram matrix is diagonal bounded below independently of volume at fixed $m$, as required in (2.2)--(2.3) there. Each coefficient occurs $n-O(m)$ times. Divide by $n$ and pass to pressure.

If fixed-range paths approached the unrestricted infimum, stop their sections at first exit from a small closed Euclidean ball about the strict endpoint missing the other endpoint. Add one common gauge making the ball strict. Parametrize these portions with bounded Euclidean speed by the local lower bound. A subsequence converges uniformly with a limit ending on the sphere. Its length is at most the liminf by freezing the uniformly convergent metric and using weak lower semicontinuity of the integral of a norm. Shorten this moving strict limit by the argument above, keeping its ends. Short chords to the original exits in this section and zero-length convex gauge segments rejoin the original paths, contradicting the unrestricted infimum. There is no uniform gap in $m$ in this argument.
\end{proof}

\section{An attained minimum with an active constraint}\label{s:active}
For qubits let $Z=\diag(1,-1)$, $m=p_x(Z)$ and $\chi=g_x(Z,Z)$. On the Ising line with pair $cZZ$ and field $hZ$, the leading transfer eigenvalue is $e^c(\cosh h+\sqrt{\sinh^2h+e^{-4c}})$. Differentiation gives
\[
 m=\frac{\sinh h}{\sqrt{\sinh^2 h+e^{-4c}}},\qquad
 F(c,m)=e^{2c}(1-m^2)\sqrt{1-(1-e^{-4c})m^2}=\chi .
\]
\begin{theorem}\label{t:active}
There exist $B_0,m_*>0$ such that $K(x)\le B\le B_0$, $|m|\le m_*$ imply $\chi\le F(B,m)$. Between Ising states of pair $BZZ$ and means $-m_*<m_-<m_+<m_*$ the field arc minimizes length over the full closed cap, with value $\int_{m_-}^{m_+}F(B,u)^{-1/2}\,du$.
\end{theorem}
\begin{proof}
Write $x^{(2)}$ for the first two slots, $J_2=\|x_2\|$, $k=K-J_2$, and subscript 2 for truncated quantities. We have $|m-m_2|\le Ck$. We first show for small traceless onsite part
\begin{equation}\label{eq:loss}
 \chi-\chi_2\le(2-\eta)k\qquad(\eta>0).
\end{equation}
Add spans in order. Mark a contraction $W$ on a length-$r$ interval $I$, $r\ge3$, and align cells of size $r$ with $I$ at zero. Put $A_i=r^{-1/2}\sum_{j\in i} Z_j$. The derivative of the unscaled full susceptibility for this insertion is $r\sum_{i,j}D^3\log Z[W,A_i,A_j]$. All terms except $(0,0)$ in the sum total $o(1)$ absolutely and uniformly as $B\to0$. Indeed the mixed derivative estimate in Appendix~\ref{a:window} gives a summable bound in offsets. Cutting $I$ free changes real log partitions by at most $2B$ and kills the indicated derivatives. Third differences with step $u=B^{1/4}$ give $O(B/u^3+u)$ for each, so use domination.

Set $M=e^{CB}$ from \eqref{eq:susc} and $A=A_0$. The function
$f(z)=e^{-Mz^2/4}\Tr(W e^{G+z\bar A})/Z(G)$
is bounded by $e^{M|z|^2/4}$ by trace H\"older and the real curvature bound. Cauchy at $2/\sqrt M$ gives $|f''(0)|\le eM/2$. The desired coefficient is $f''(0)+(M/2-g_G(A,A))f(0)$, hence at most $(e+1)M/2$ in absolute value. After multiplication by $r/(r-1)$ this leaves strict room below 2 for $r\ge32$. For $3\le r<32$ remove all non-onsite terms meeting $I$ at cost $\le 2rB$, using the same difference argument. At zero onsite field the coefficient pairs $W$ by normalized trace with $S_r^2/r-I_{\rm id}$, $S_r=\sum_{j\in I} Z_j$. Its tracial rms is $\sqrt{2(r-1)/r}$, giving at most $\sqrt3$ after pricing. Continuity for these finite blocks covers small fields. Sum over starts with their norms, integrate, divide by volume and take limits to obtain \eqref{eq:loss}.

Absorb diagonal one-body pieces of $x_2$ into the field, discarding scalar and end terms. Let $c$ be its normalized trace coefficient of $ZZ$, $D$ its off-diagonal part, and $hZ+t_1 X+t_2 Y$ the new onsite log in Pauli coordinates. Then $|c|\le J_2$ and $\|D\|_{2,\rm tr}^2\le J_2^2-c^2\le2J_2(J_2-c)$ in normalized Hilbert--Schmidt norm. The $C^2$ residual $\chi_2-F(c,m_2)$ vanishes at $t=D=0$, as do first transverse derivatives by diagonal pairing even after field differentiation. At $h=c=0,D=0$ it is $\tanh |t|/|t|-1$. The negative $t$ Hessian near zero and bounded mixed and $D$ Hessians give an upper bound $-a|t|^2+C\|D\|_{2,\rm tr}^2$ by completing the square. Raising $c$ to $J_2$ absorbs the positive term since $F_c(0,0)=2$. Use $F_c\ge2-\eta/3$, $C|F_m|\le\eta/3$ near zero and $B-J_2\ge k$ to absorb \eqref{eq:loss}. Outside the chosen small bare field neighborhood product susceptibility is bounded by $\tanh\lambda/\lambda$ for traceless field norm $\lambda$ by the radial Hessian of $\log(2\cosh\lambda)$. This is uniformly below one. The change is $O(B)$ by \eqref{eq:stage} below. Shrink $B_0,m_*$ accordingly.

Apply \eqref{eq:dual} to a primitive with derivative $F(B,m)^{-1/2}$ between the specified means and zero outside. The field arc achieves equality. The stationary mixtures of constant and alternating strings with uniform one-site laws differ by $2B$ in energy density, forcing quotient charge at least $B$. This certificate uses free onsite fields.
\end{proof}
\section{Finite changes at small budgets}\label{s:finite}
Fix a faithful product log $H$ and finite lists $u_0,u_1$ of price $\mathcal C\le1$ as above, with $w_r/r\to\gamma>0$. Prescribe the states of $H+B u_i$, under $\mathcal C(Y-H)\le B$. Write
\[\begin{gathered}
 v=u_1-u_0,\quad a=g_H(v,v)>0,\quad z=u_0+tv,\quad
 T(y)=D^3P_H[y,v,v],\\
 \rho_*(t)=\inf_{k\in\mathcal D}\mathcal C(z(t)+k),\quad s_*=\int_0^1(1-\rho_*)\,dt .
\end{gathered}\]
Here the third derivative is taken in finite coordinates at a fixed finite-range base, and $T$ extends from finite slots by continuity. This does not require a third Fr\'echet derivative on $\mathcal B$. The number $b=b_H(v)$ is the limiting trace norm of the second derivative at zero of the product block state tilted in log by $tG_r(v)/\sqrt r$. The tilt can introduce interactions.

\begin{theorem}\label{t:cubic}
With $\beta=b/\gamma>0$ the distance satisfies
\[
 d_B^2=B^2a+B^3\left(\int_0^1T(z)\,dt-\beta s_*\right)+o(B^3).
\]
For paths of energy $d_B^2+o(B^3)$ and $y=(Y-H)/B$,
\begin{equation}\label{eq:escape}
 \int_0^1\mathcal C(y_{>A/B})\,dt\longrightarrow s_*\qquad(0<A<\infty).
\end{equation}
When $s_*>0$, a range ceiling $R_{\max}$ recovers this expansion exactly through cubic order if and only if $BR_{\max}\to\infty$.
\end{theorem}
The time integral uses the energy clock. Relative near optimality alone says much less, since the chord already has the right quadratic term.

\subsection{The signed experiment}
Use $|U|_j=\sum r^j\|U_r\|$. We record two estimates including their uniformities.
\begin{lemma}\label{l:sort}
If $X$ has maximum range $l$ and the sum of the crossing envelopes of $X,Y$ is sufficiently small, then
\begin{equation}\label{eq:sorted}
 |(g_{X+Y}-g_X)(U,V)|\le C_l\sum_{a,b,c}m\sqrt{ij}\|Y_a\|\|U_b\|\|V_c\|,
 \qquad i\le j\le m\ \text{sort } a,b,c .
\end{equation}
This holds also per site in open volume, and for the change of the coincident mixed derivative per site of $\log\Tr e^{s(G+uG_n(U))}e^{(1-s)(G+wG_n(V))}$, $0<s<1$.
\end{lemma}
\begin{proof}
Add $Y$ by increasing spans. At stage $a$ use cells of size $d=\max(l,a,b,c)$. For the two smaller slots of length $k=i,j$, divide a group of starts in a cell by $\sqrt{dk}$ times its density norm. This bounds the seminorm by \eqref{eq:susc} and keeps real tilt cost bounded. Pay $d$ times density norm for the largest group in operator norm. As for \eqref{eq:stage} there is a uniform small disc of centered partition ratios near one, also for the two exponentials by H\"older. For separated groups take doubled traces with assignments (all, none) and (left, right). Setting any intervening bond to zero on both copies kills the difference. Integrate one derivative in each of $D$ empty gap bonds. Ordered Duhamel volumes cancel permutation counts, giving bound $C(2Ke^{2K})^D$ relative to the original doubled partition, where $K$ bounds the cell bonds. Indeed each insertion has norm $\le2K$, changing the real partition costs $\le e^{2KD}$ and H\"older uses exponents reciprocal to time fractions. Distributing derivatives over the two exponentials costs $(s+1-s)^D$. Center at the original base throughout. Taking logs only at the original bonds on the small disc, Cauchy gives summable mixed derivatives in the largest gap. Restoring factors and counting $O(n/d)$ cells gives \eqref{eq:sorted}, truncating $l$ first if $n<l$. This also proves the extension asserted for $T$. In fact $T(y)$ is the derivative of $g_{H+ty}(v,v)$ at zero for each fixed $y\in\mathcal B$. Add the tail in increasing order after the truncation. For cutoff $N$ beyond the support of $v$, the derivative bound per slot just proved costs at most $C_v r\|y_r\|$ for $r>N$, independent of the truncation since the current range is at most $r$. Thus the divided difference error vanishes as $N\to\infty$. This fixed-direction argument gives no uniform small tail on the unit ball.
\end{proof}

\begin{lemma}\label{l:signed}
In open volume $n\ge r$ let $I$ be any $r$-site interval. Suppose the background has maximum span $r$, $K\to0$, and uniform onsite log tending modulo scalars to $H$. Then
\[
 \sup_{\substack{W=W^*\ {\rm on}\ I\\\|W\|\le1}}
 r^{-1}D^3\log Z_G[W,G_n(v),G_n(v)]\longrightarrow b
 \qquad(r\to\infty).
\]
The assertion includes existence of the limit defining $b$ and is uniform in the location of $I$. If $\sqrt r(K+\|\text{onsite error}\|)\to0$, the functionals themselves converge to the corresponding isolated product functionals in dual norm.
\end{lemma}
Appendix~\ref{a:signed} proves this including the upper bound for arbitrary sequences of tests. For tensor powers of qubit rotations at a fixed faithful nontracial base \cite[Theorem 1.1]{gk}, or the fixed finite-dimensional local model with strictly separated positive eigenvalues \cite[Theorem 4.3]{kg}, the two channels of quantum local asymptotic normality give a shorter reduction. Apply trace-norm contraction in both directions to a signed second difference at fixed bounded local parameters. Then shrink the step using uniform third derivative control. The changing Gibbs blocks need not be tensor powers of any fixed model. The passage of measurements to a limiting algebra is related to \cite[Theorem 2.4]{fy} under its extendibility hypotheses.

A product frequency means a log eigenvalue difference with nonzero limiting mass in the root derivative, as defined in Appendix~\ref{a:signed}. If all product frequencies are zero, $b=\kappa a$, $\kappa=\E|Z_0^2-1|=4/\sqrt{2\pi e}$ for a standard normal $Z_0$. For $H=hZ$, $v=X$ a transverse Pauli direction, Appendix~\ref{a:signed} gives $b/a\le(1+\sqrt3)\tanh(h/2)/h$, below $0.66$ at $h=4$. Thus at equal BKM speed rotations can give strictly less reward. In particular the isospectral endpoints $hZ\pm BX$ with free fields and $K\le B$ have squared distance $4aB^2-4bB^3+o(B^3)$ with these single-direction constants.

\begin{example}[A failure of uniform differentiation]\label{ex:third}
Even $x\mapsto g_x(Z,Z)$ has no Fr\'echet derivative at the trace in $\mathcal B$. Put $S_r=\sum_{i=1}^r Z_i$, $W_r=-\cos(S_r/\sqrt r)$, $V_r=W_r/r$ in slot $r$, and write
$F_r(h,u)=g_{hZ+u V_r}(Z,Z)$.
On a numerical neighborhood of zero, $|\partial_u^2 F_r|\le C$ uniformly. To see this, group starts in $r$-cells as in Lemma~\ref{l:sort}. Each of the two $V_r$ groups has norm at most one and the field groups are divided by $\sqrt r$. The same centered disc and doubled-trace estimate with four marks gives $Ce^{-cD}$ for a mixed derivative at diameter $D$ in cells, since a largest gap has size at least $D/3-O(1)$ and a split log omits some mark. The three relative offsets sum absolutely. Restoring $r$ and counting at most $n/r+1$ anchor cells gives the bound after dividing by $n$ and taking $n\to\infty$.

At $u=0$, $\partial_u F_r=r^{-1}\partial_h^2\E_h W_r$ in the product field. For $h=y/\sqrt r$,
\[
 \E_h W_r=-\tfrac12\sum_{\pm}
 \left(\cos(1/\sqrt r)\pm i\tanh(y/\sqrt r)\sin(1/\sqrt r)\right)^r
 \longrightarrow -e^{-1/2}\cos y
\]
locally uniformly also for complex $y$, by expanding the logarithm. Thus $\partial_u F_r(y/\sqrt r,0)\to e^{-1/2}\cos y$. Put $t=1/\sqrt r$. The difference $[F_r(t,t)-F_r(t,0)]/t$ tends to $e^{-1/2}\cos1$. A Fr\'echet derivative would make it $\partial_u F_r(0,0)+o(1)$ since $\|V_r\|_{\mathcal B}\le1$, giving a different limit.
\end{example}

\subsection{The energy identity and the escaping charge}
\begin{proof}[Proof of Theorem~\ref{t:cubic}]
At product $H$, if $g_H(k,W)=0$ for every finite test, sum the translates of $k$ meeting a given interval and take product expectation on the exterior. The sum converges by first moment. Its block BKM pairing with $W$ equals $g_H(k,W)$ by factorization at each modular time. Faithfulness makes the conditioned operator scalar. The internal sum differs by at most $2K(k)$, proving $k\in\mathcal D$ by stationary averaging.

Finite gauges are dense in $\mathcal D$. At the trace, expand in identity and orthonormal traceless letters, trim outer identities and collect all translates of a word. The squared seminorm is the sum of squared nonconstant collected coefficients by orthogonality and the half-moment bound. For slots longer than $m$ cut each interval by a grid of step $j$ at uniform random offset. Sum normalized partial traces onto the pieces at their own lengths and average, defining $E_j$. This contracts first moment by total length and multiplies each collected nonconstant word of hull $d$ by $(1-(d-1)/j)_+$. Apply $2E_{2m}-E_m$ to the long slots alone. The multiplier is one through hull $m$, and longer collected coefficients were already zero in those slots. Adding back the unchanged short slots gives a finite list with zero tracial seminorm, hence a gauge by the preceding product argument, within four times the first-moment tail. In particular $T$ annihilates gauges by continuity.

Let $X=H+Bz$, $e=\dot Y-Bv$, $K_B=\int\|e\|_{g_Y}^2$, $R_B=(g_Y(v,v)-a)/B$. Completing the square and integrating the cross term by the endpoint states gives
\begin{equation}\label{eq:square}
 E(Y)=2E(X)-B^2a-B^3\int R_B+K_B .
\end{equation}
For energy $O(B^2)$ we have $|y|_1=O(1)$, removing onsite scalars if fields are free. Indeed the onsite state remains within $O(B)$ of the base by \eqref{eq:trace}, deleting interactions costs $O(B)$ there by integrating the Hessian bound, and the faithful onsite Gibbs map has a smooth inverse modulo scalars. Thus $R_B$ is bounded by \eqref{eq:sorted}. If $E(Y)\le E(X)+O(B^3)$, $K_B=O(B^3)$. Testing $e$ on each fixed $W$ and integrating also along the ray to $Y$ gives uniformly
\[
 (p_Y-p_H)(W)/B=g_H(z,W)+o(1)=g_H(y,W)+o(1).
\]
Along times converging to $t$ extract a slot limit $y_*$ by compactness in each slot. Fatou bounds first moment and convergence holds in half moment. Thus $y_*-z(t)\in\mathcal D$.

Add slots in order. For any $\epsilon>0$, large fixed $N$ then small $B$, Lemma~\ref{l:signed} gives
\[
 R_B\le T(y_{\le N})+o_{B;N}(1)+(\beta+\epsilon)\mathcal C(y_{>N}).
\]
Indeed count starts before passing to pressure. Failure in the tail would give a violating sequence of single marks. Along a subsequence with total price tending to $c_*$ the limsup is at most $T(z)+\beta(c_*-\mathcal C(y_*))\le T(z)+\beta(1-\rho_*)$. Reverse Fatou and Taylor expansion of $E(X)$ in \eqref{eq:square} give the lower bound.

For recovery choose finite gauges at mesh nodes approximating quotient price, retaining the original lift if it costs less. Interpolate to get polygons $k\in\mathcal D$, $f\ge0$ vanishing at the ends with $\mathcal C(z+k)+f\le1$ and $\int f$ arbitrarily close to $s_*$. This uses convexity and continuity of quotient price. Pick $1/B\ll R\ll1/B^2$ within the ceiling. Add to $H+B(z+k)$ in slot $R$ the term
\[
 B f(t)\operatorname{sign}(\rho_{H,R}''(0))/w_R
\]
for the isolated normalized tilt. Now $B\sqrt R\to0$, so the stronger comparison in Lemma~\ref{l:signed} works along the entire ramp. Thus $R_B=T(z)+\beta f+o(1)$ and $K_B\le C B^2\int |f'|^2/R=o(B^3)$ for a fixed polygon. Improve the polygon last. With zero slack use the chord. Equality through cubic order forces $K_B=o(B^3)$ and $R_B\to T(z)+\beta(1-\rho_*)$ in $L^1$ since positive excess tends to zero by domination.

For necessity write $h_t=y(t)-z(t)$. Uniformly for competitive paths and $s\le t$,
\begin{equation}\label{eq:twotime}
 \frac{\|h_t-h_s\|_{g_H}}{\sqrt B}\le
 \int_s^t\frac{\|e\|_{g_Y}}{B^{3/2}}\,du+o(1).
\end{equation}
Freeze $h_s$, set $X_s=X+B h_s$, $\Delta=Y-X_s$ and $D_s=P(X_s)-P(Y)+p_Y(\Delta)$. For $Z$ between the two logs,
\[
 (g_Z-g_H)(\Delta,\Delta)=o(B^3),\qquad (g_Z-g_X)(v,\Delta)=o(B^2).
\]
Indeed along any subsequence extract limiting gauges for both $h_s,h_t$ and subtract them separately in these form evaluations. The residuals have bounded first and vanishing half moments. Apply \eqref{eq:sorted} from $H$ and from finite-range $X$ respectively. In the second estimate both the increment and the moving probe contain residuals, so one receives a small half moment. Taylor integration gives $2D_s=\|\Delta\|_{g_H}^2+o(B^3)$. Differentiating before any gauge extraction,
\[
 D_s'=g_Y(e,\Delta)+B\int_0^1(g_Y-g_{X_s+u\Delta})(v,\Delta)\,du .
\]
Divide by $B^3$ and integrate the derivative of $\sqrt{2D_s/B^3+\epsilon_B}$ with $\epsilon_B\downarrow0$ dominating the uniform errors. Since $D_s(s)=0$ this gives \eqref{eq:twotime}. Endpoint offsets are gauges by Lemma~\ref{l:detect}.

There is a finite list $V_M$ with $\|V_M\|_{g_H}\le C_v\sqrt M$ representing $T$ on slots through $M$ by $g_H(\cdot,V_M)$. For each ordered pair of probe translates of lengths $\le l$ take the mixed normalized product density derivative on their union and invert the Gibbs derivative there modulo scalars, choosing the centered representative. Norms are bounded since the union has at most $2l$ sites. Tensoring the exterior preserves the pairing. For disjoint supports the derivative is a tensor of first derivatives. For clarity, pair the representative with arbitrary tests on just one component. The first derivative on the other factor has trace zero. Thus the partial product average belongs to the single-component BKM kernel and is zero by centering. Each such average vanishes, so a mark missing one component pairs to zero. Collect offsets through $M+2l$. Omitted pairs cannot contribute on span $M$. Each widely separated pair can pair only with pairs hitting both components and conversely, hence has $O_l(1)$ partners. Bounded separations cost $O_l(1)$ per site. This proves the norm bound, and $|g_H(y_{>DM},V_M)|\le C|y|_1/\sqrt D$.

At cubic optimality \eqref{eq:twotime} gives $g_H(y,V_M)=T(z)+o(1)$ uniformly for $M\asymp B^{-1}$. Among $k$ successive annuli starting at $\lfloor A/B\rfloor$ of ratio $D>1$, one has integrated charge $\le1/k$. Use its left endpoint $M$. Pairing the annulus with $V_M$ costs $O(1/k)$ by the half moment, the farther tail $O(D^{-1/2})$. Thus $\int|T(y_{\le M})-T(z)|\le C(1/k+D^{-1/2})+o(1)$. Up to $M$ the actual response equals $T(y_{\le M})+o(1)$ by dual norm comparison since $B\sqrt M\to0$, and continuity on fixed slots. Beyond $M$ use the unrestricted signed bound. Comparing with the forced integral of $R_B$ gives the lower bound in \eqref{eq:escape} as $k,D\to\infty$. The reverse follows by slot extraction and Fatou since included price has liminf at least $\rho_*$ for any diverging cutoff. This proves necessity even with cancellations.
\end{proof}
\paragraph{The price of the field.}
For $H=0$, $u_0=-Z,u_1=Z$ the third term $T(z)$ vanishes by spin reversal. At full prices $w_r=r$ both endpoints are active and $\rho_*=|2t-1|$ by the two constant strings. Theorem~\ref{t:cubic} gives $4B^2-2\kappa B^3+o(B^3)$, with half the normalized price escaping on average. With a free field and $w_r=r-1$ the subtraction doubles. Activity at the endpoints alone gives no attainment conclusion.

\subsection{An active trade between field and bond}\label{s:trade}
For a smooth constant-speed reference $X$ put $V=\dot X$ and $\mathcal H_t(y)=g_y(V,V)+2p_y(\dot V)$. For the same endpoint states, integration by parts gives
\begin{equation}\label{eq:support}
 E(Y)-E(X)=\int g_Y(\dot Y-V,\dot Y-V)+\int[\mathcal H_t(X)-\mathcal H_t(Y)] .
\end{equation}
Thus a global pointwise maximum suffices. Conversely a minimizing finite-slot arc must satisfy $D\mathcal H_t(X)[y-X]\le0$ at interior times for every feasible finite $y$. Move toward it with a nonnegative interior bump. Convexity gives admissibility, and the square is second order.

Take $w_r=\theta+(1-\theta)(r-1)$ for $0<\theta\le1/2$. On the arc $x=(hZ,cZZ)$, $c=B-\theta h$, $0<h<B/\theta$, the quotient price is $B$. Half the difference of a constant-string mixture of magnetization $2\theta$ and the symmetric alternating mixture evaluates to $B$ and has slot norms $\theta,1,1,\ldots$ as a functional. Put
\[
 v=Z-\theta ZZ,\quad \alpha=3\theta/(1+\theta^2),\qquad
 \lambda=(2-4\theta^2)/(1+\theta^2).
\]
For fair independent signs define
\begin{align*}
 S_r&=\sum_{i=1}^r z_i-\theta\sum_{i<r}z_i z_{i+1},\\
 Q_r&=S_r^2-r-(r-1)\theta^2-2\theta(z_1+z_r)+2\alpha S_r,\qquad
 D_*=\sup_{r\ge3}\E|Q_r|/w_r .
\end{align*}
\begin{proposition}\label{t:trade}
At each fixed price and all sufficiently small $B>0$, if $\theta<1/2$ and $D_*<\lambda$, every monotone subarc minimizes, including at $\theta=3/20$. If $D_*>\lambda$, no nonconstant subarc minimizes, including at $\theta=1/2$.
\end{proposition}
\begin{proof}
Divide $\mathcal H_t$ by $\dot h^2$ to obtain $H_x(y)=g_y(v,v)+2\alpha_x p_y(v)$, with $\alpha_x=-D^3P_x[v,v,v]/(2g_x(v,v))$ by constant speed. Thus $DH_x(x)[v]=0$. From the transfer eigenvalue in Section~\ref{s:active},
\[
 P(h,-\theta h)=\log2+(1+\theta^2)h^2/2-\theta h^3+
 (-1/12+\theta^2-\theta^4/12)h^4+O(h^5).
\]
Hence $\alpha_0=\alpha$. The slot-$r$ derivative $DH_0(0)$ pairs with $Q_r$ by normalized trace. Indeed condition the full centered square on the marked interval. The only nonconstant exterior contractions are exterior singles with the incident crossing bonds. For $r=1,2$ the results are $\theta\lambda z_1$ and $\lambda[z_1z_2+\theta(z_1+z_2)]$. Therefore $DH_x(x)[x]/B\to\lambda$ uniformly, so any strict excess gives an improving direction toward $B\operatorname{sign}(Q_r)/w_r$.

Suppose the strict reverse bound holds. The limiting ratio is $\kappa(1+\theta^2)/(1-\theta)$ by Lemma~\ref{l:signed} at the trace, since the mean and boundary terms cost $O(\sqrt r)$ before pricing. On restoring slots $r\ge3$ in order, the increase of $H_x$ is at most $(\lambda-\epsilon)$ times their price. This follows for diverging spans by the same lemma at moving backgrounds and \eqref{eq:susc} for the mean derivative. On remaining fixed spans use continuity at zero. Failure of a uniform gap would give a sequence violating one of these two estimates.

Write $s_i=\|y_i\|$ for $i=1,2$, $h_1$ for the bare $Z$ coefficient and $d+u z_1+u'z_2+c'z_1z_2$ for the pair diagonal. Comparing equal and unequal entries gives $|u+u'|+|u-u'|\le2(s_2-c')$. The diagonal list reduces to $(h_1+u+u',c')$. Transverse first derivatives vanish there. Bounded second derivatives and normalized trace squares bound the cost of off-diagonals by $C\sum_{i=1}^2 s_i(s_i-a_i)$ with $(a_1,a_2)=(h_1,c')$. The diagonal partial derivatives are $(\theta\lambda,\lambda)+o(1)$ uniformly. Thus replacing by $(s_1,s_2)$ gains at least
\[
 (\theta\lambda-o(1))(s_1-h_1)+(\lambda(1-2\theta)-o(1))(s_2-c')
\]
on the diagonal, absorbing the transverse cost. Increasing the pair to $B-\theta s_1$ pays for discarded slots. On this face the second derivative along $v$ tends uniformly to
$-2+24\theta^2-2\theta^4-36\theta^2/(1+\theta^2)<0$
by the expansion. Thus $x$ is the global maximum and \eqref{eq:support} applies.

For the prices stated, at $1/2$ the eight sign strings give $\E|Q_3|/w_3=23/12>4/5$. At $3/20$ use orthogonality of sign products. Counting singles, adjacent and more distant pairs, triples (two decompositions for consecutive triples) and disjoint edge pairs gives
\begin{align*}
 \E Q_r^2={}&r(\lambda\theta)^2+(r-1)\lambda^2+(r-2)(2+2\theta^2)^2\\
 &+2(r-2)(r-3)+4\theta^2(r+1)(r-2)+2\theta^4(r-2)(r-3).
\end{align*}
The quadratic $\lambda^2 w_r^2-\E Q_r^2$ at 3 exceeds $0.18$ with first forward difference $>1.20$ and second difference $>0.86$. This gives a uniform strict gap by Cauchy--Schwarz.
\end{proof}

\subsection{A critical ceiling in the tracial binary case}
There is an intermediate problem when the available span just reaches order $1/B$. We solve it for $H=0$, $u_0=-Z$, $u_1=Z$, $w_r=r-1$ and $R=\lfloor L/B\rfloor$, $0<L<\infty$. Let
\[
 \mathcal H_L=\bigoplus_{j\ge2}L^2\{0<d_2<\cdots<d_j<L\}
\]
over the reals. For $0<x\le L$ take a real $|F|\le1$ of scalar white noise on $[0,x]$, with Wiener chaos kernels $f_j$ on ordered times in the isometric convention. Thus the constant kernel one at degree two represents $(W_x^2-x)/2$ for Brownian motion $W$. Define
\[
 (\mathcal A_x F)_j(d)=x^{-1}\int_0^{x-d_j}f_j(u,u+d_2,\ldots,u+d_j)\,du
 \quad(d_j<x),
 \qquad \ell(q)=8\int_0^L q_2(d)\,dd ,
\]
with zero extension. Let $\mathcal K_L$ be the closed convex hull of the images.

\begin{theorem}\label{t:ceiling}
For either unrestricted quantum or diagonal controls,
\[
 d_{B,R}^2=4B^2-B^3 S(L)+o(B^3),\qquad
 S(L)=\max_{\substack{q\in H^1_0([0,1];\mathcal H_L)\\q(t)\in\mathcal K_L}}
 \int_0^1(\ell(q)-\|q'\|^2)\,dt .
\]
The maximizer is unique. The saving is positive, $S(L)\sim4L/3$ at zero and $4\kappa-S(L)\asymp L^{-1/2}$ at infinity. At $L=1$ even signed mixtures of product-score signs at all spans are strictly suboptimal.
\end{theorem}
\begin{proof}
Cauchy gives $\|\mathcal A_x F\|\le\|F\|_2/\sqrt x$, and pairing the degree-two kernel with one gives $\sup\ell=4\kappa$, attained by $\operatorname{sign}(W_x^2-x)$. Existence follows by the endpoint Poincar\'e inequality, weak closedness and the bounded reward, uniqueness by strict convexity of the kinetic term. We detail the limit since the hull can be unbounded near span zero. For strong limits in discrete Wiener chaos compare Bender and Parczewski \cite[Theorem 29]{bp}. Here the upper bound needs control of arbitrary bounded marks after collecting translates.

At the trace collect words of at least two $Z$ letters, anchored at zero with subsequent offsets $1\le k_2<\cdots<k_j<R$. Denote this orthogonal projection by $Q$. Embed $q_B=Q(y-z)/\sqrt B$ isometrically by multiplying coefficients by $B^{-(j-1)/2}$ on cells $\prod_{a=2}^j[(k_a-1)B,k_aB)$, zero elsewhere. Dephasing contracts operator norm. Thus $q_B$ belongs to the convex hull of zero and projected diagonal marks $F_r/(r-1)$ scaled by $1/\sqrt B$, $2\le r\le R$, $|F_r|\le1$. At trace $T(y)=8\sum_k(Qy)_{2,k}=\ell(q_B)$ by squaring the centered field sum for $2Z$. Up to this ceiling $R_B=T(y)+o(1)$ uniformly by Lemma~\ref{l:signed}. Thus by \eqref{eq:square} the saving is $\int\ell(q_B)-K_B/B^3+o(1)$.

Equation \eqref{eq:twotime} bounds the projected norms for competitive paths with modulus $C\sqrt{|t-s|}+o(1)$ and zero endpoints. Extract pointwise weak limits with uniform convergence of every scalar pairing by separability. Sum squared increments divided by durations on each fixed partition using \eqref{eq:twotime} and Cauchy--Schwarz. Taking liminf then exhausting partitions gives $\int\|q'\|^2\le\liminf K_B/B^3$ by weak compactness of linear interpolants. The linear reward passes to the limit.

For $rB\to x>0$ an embedded mark on an offset cell is
\begin{equation}\label{eq:walsh}
 \frac{B^{-j/2}}{r-1}\sum_{i=1}^{r-k_j}\widehat F_r(i,i+k_2,\ldots,i+k_j),
 \qquad \widehat F_r(I)=\E F_r\prod_{i\in I}\xi_i
\end{equation}
in independent fair signs. Its squared norm is $\le r/[B(r-1)^2]$ by Walsh orthogonality and Cauchy. Pair with continuous $h$ of finitely many degrees. The pairing is expectation against $F_r$ of
\[
 \frac1{B(r-1)}\sum_{j\ge2}\sum_{i_1<\cdots<i_j\le r}
 B^{j/2}\bar h_{j,k}\prod_a\xi_{i_a},\qquad k_a=i_a-i_1,
\]
with cell averages $\bar h$. This converges in law with bounded second moments to $1/x$ times the sum of ordered Wiener integrals on $[0,x]$ of $h_j(t_2-t_1,\ldots,t_j-t_1)$. Indeed approximate by rectangles of disjoint increasing intervals, use the joint central limit theorem on disjoint sums, and control squared errors by Walsh orthogonality and integral isometry. Strips at equal times and moving boundaries have vanishing volume. Thus absolute first moments converge. Choosing the sign of the limit variable gives precisely the continuum support functional. Density extends the upper bound to every $h$ away from $x=0$. By separation and subsequence extraction of maximizing spans, weak limits over a compact positive scaled range of price tending to $\alpha$ lie in $\alpha\mathcal K_L$.

Conversely take smooth bounded functions of finitely many disjoint Brownian increments with bounded derivatives and values in $[-1,1]$. Replace increments by $\sqrt B$ times sign sums with $r=\lfloor x/B\rfloor$. Integrating out the selected signs is iterated central differencing, so $B^{-j/2}\widehat F_r$ tends to the expected corresponding partial derivative for each interval assignment by the central limit theorem. This is the ordered Gaussian kernel by integration by parts. Hence \eqref{eq:walsh} converges in each fixed degree in $L^2$ by Riemann summation. Total squared Walsh mass converges by the same limit for $F^2$, and each degree mass including zero and one converges by the kernel calculation. Applying the norm bound degreewise to the remaining mass proves strong convergence. Conditional expectation on finer increments and bounded smooth approximation give all bounded marks. Convex combinations recover each node.

For cancellation near zero fix a time and extract the limiting positive slot-price measure $\alpha$ on $[0,L]$. Extract simultaneous weak vector limits $q_{>\delta}$ and $q_{(\epsilon,\delta]}$ at decreasing positive continuity cutoffs. The remainder of $q$ is supported on $d_j\le\epsilon$. The multiplier $m_a(d)=(1-d_j/a)_+$ maps $\mathcal K_L$ into itself. Indeed cut $[0,x]$ by a randomly shifted grid of step $a$. Condition $F$ on each piece's noise, translate to the origin and weight by piece length divided by $x$. Independence restricts every chaos variable to that piece, first for rectangles then by isometry. Averaging retains a configuration with probability $m_a$. Now $M_\epsilon=2m_{2\epsilon}-m_\epsilon$ equals one through offset $\epsilon$ and vanishes beyond $2\epsilon$. Symmetry gives $(I-M_\epsilon)\mathcal K_L\subset4\mathcal K_L$. Hence
\[
 q_{>\delta}+(I-M_\epsilon)q_{(\epsilon,\delta]}
 =(I-M_\epsilon)q+M_\epsilon q_{>\delta}
 \in[1+3\alpha((0,\delta])]\mathcal K_L .
\]
For fixed $\delta$ the middle vector tends strongly to $q$ as $\epsilon\downarrow0$ by domination. Then $\alpha((0,\delta])\to0$, proving feasibility even with an atom at zero.

Interpolate the optimum on finer meshes. Convexity preserves feasibility, energy does not increase and reward converges. Recover each node by a fixed finite combination at positive scaled spans to arbitrary precision, using zero endpoint marks. Interpolate the lifts and add the given field chord. Remove degree zero and collected degree one of the added interactions by free fields. For a fixed polygon the normalized residual velocities are bounded in first moment and vanish in half moment, including the onsite corrections by Walsh Cauchy--Schwarz. Thus \eqref{eq:sorted} changes their squared norms by $o(B)$, so $K_B/B^3$ tends to the projected polygon energy. Improve precision last.

For $w=\ell(q)$ we have $|w|\le4\kappa$ and $\|q'\|^2\ge |w'|^2/(64L)$. Maximizing this scalar relaxation gives upper bounds $4L/3$ for $L\le\kappa$ and $4\kappa-8\kappa^{3/2}/(3\sqrt L)$ otherwise. The unconstrained parabola is $16Lt(1-t)$. When capped, join $4\kappa-16L(t_0-t)^2$ to the plateau at $t_0=\sqrt{\kappa/L}/2$ and reflect. Integration by parts verifies both. A small bump toward the sign at $x=L$ gives positivity. Ramps of duration $L^{-1/2}$ to that image of norm $\le1/\sqrt L$ give the matching large-$L$ order. Rescale offsets to $[0,1]$ multiplying degree $j$ by $L^{(j-1)/2}$. Brownian scaling maps $\mathcal K_L$ to $L^{-1/2}\mathcal K_1$. Writing the rescaled path as $\sqrt L\,p$ gives $S(L)/L$ the unit objective on $L^{-1}\mathcal K_1$. The free optimizer has just degree two constant in offset equal to $2t(1-t)$. Approximate the constant one by using the ordered kernel $\1_{v-u\le1-\epsilon}/(1-v+u)$ at $x=1$, then clipping the resulting variable at a large finite level. Each approximation lies in a finite multiple of $\mathcal K_1$, proving the small-$L$ limit.

Finally take $L=1$. For even $j\ge2$ the sign images $a_x=\mathcal A_x\operatorname{sign}(W_x^2-x)$ satisfy
\[
 (a_x)_j=\kappa\,{\rm He}_{j-1}(1)x^{-j/2}(1-d_j/x)_+ ,
\]
by Gaussian integration by parts at $\pm1$ with probabilists' Hermite polynomials. Odd terms vanish. Take a test $h_j$ polynomial in $d_j$ with coefficients in ascending powers given by the following rows divided by 100, zero elsewhere,
\[
 h_2:(100,-60,0,-3),\quad h_4:(-120,25,18),\quad
 h_6:(150,75),\quad h_8:(-612).
\]
Integrating $d_j^k$ against $a_x$ gives $\kappa\,{\rm He}_{j-1}(1)x^{k+j/2-1}/[(j-2)!(j+k-1)(j+k)]$. The positive powers cancel and $\langle h,a_x\rangle=\kappa/2$, $\|h\|^2=278139/400000$. Hence $\ell(q)=8\langle h,q\rangle$ for weak limits of signed mixtures of $\operatorname{sign}((\sum Z_i)^2-r)$ with total absolute normalized price $\le1$. Indeed extract a limiting signed price measure. Away from zero scaled span the signs converge strongly as above by smoothing the threshold, since the discontinuity strip including ties has vanishing probability. Test first away from $d_j=0$, where shorter marks vanish. Remove the cutoff for $h$ and the reward by $L^2$ convergence on the limit vector and domination on the signed measure, since absolute integral per degree is $O(x^{j/2-1})$. The unrestricted zero-endpoint parabola for this new functional saves at most $64\|h\|^2/48=92713/100000$. Instead use $-\cos(\sum Z_i/\sqrt R)$ with charge amplitude $4t(1-t)$ in the last slot. Its image has reward $4e^{-1/2}$ and squared norm $2e^{-1}(\sinh1-1)$ by summing $2e^{-1}/[(j+1)j!]$ over even degrees $j\ge2$. The saving is
$\tfrac83e^{-1/2}-\tfrac{32}3e^{-1}(\sinh1-1)>0.929$
by the exponential series through order 12 with at most twice the first omitted term error. This proves strict suboptimality.
\end{proof}

\section{Longitudinal control near saturation}\label{s:long}
Return to free onsite qubit fields and $K\le B$ on $\mathcal B$. The thermodynamic derivatives are taken for each list separately, before taking the joint limit. Write $n_i=(1-Z_i)/2$, $N=\sum n_i$, $f(t)=P(x+t n_1)$, $p=f'(0)$, $g=f''(0)$, $a_p=p(1-p)$. Hold every log fixed while differentiating. Only afterwards compare lists at the same mean. Put $S_B(1-2p)=\sup 4g$ under these restrictions.

\begin{theorem}\label{t:sat}
Jointly as $B,p\downarrow0$ through positive values,
\[
 S_B(1-2p)=4a_p\{1+(3/e)B+o(B)\}.
\]
The same holds after spin reversal. An asymptotically optimal interaction uses range nearest $1/p$ and has a diagonal sign negative exactly at defect counts one and two, positive elsewhere.
\end{theorem}
This gives a sharp instantaneous bound $q\ge|\dot m|/\sqrt{S_B(m)}$ by \eqref{eq:dual}, sharp to this order by a field displacement at the construction. At a tilted one-site log $a(\cos\theta\,Z+\sin\theta\,X)$ direct differentiation gives $4(g-a_p)=-\sin^2\theta(1-\tanh a/a)$. With $a=B^{-1},\theta=B^2$ one has $g=o(p)$. Thus replacing quantum spins by a diagonal product at the measured mean can lose even the main term.

Write the onsite log modulo scalars as $-h n_1+u|1\rangle\langle0|+\bar u|0\rangle\langle1|$. Subtract vacuum diagonals from the longer terms and denote all perturbations of $-hN$ by $V$. For nonempty patterns $T$ of defects with minimum zero write $\ell_T=1+\max T$, $k_T=|T|$. For $h>0$ define
\[
 c_T=\sum_{r\ge\ell_T}\sum_{a=0}^{r-\ell_T}\langle T+a|V_r|0^r\rangle,\quad
 D=\sum_T |c_T|^2/k_T,\quad d=D/h^2,\quad
 s=(1+e^h)^{-1},\quad \delta=s+d .
\]
The vectors $|T+a\rangle$ have defects at precisely the shifted sites, indexed from zero within a slot. The sum before squaring matters. For instance adding $\alpha X\otimes|0\rangle\langle0|$ to an onsite transverse term $-\alpha X$ leaves $-\alpha X_i n_{i+1}$ in the bulk, which kills the vacuum.

\begin{lemma}\label{l:rare}
If $h\to\infty$, $u\to0$, then
\[
 p=\delta+O(B\delta)+o(d),\qquad g=a_s+O(B\delta)+o(d).
\]
Here $o(d)$ denotes an error bounded by a vanishing factor times $d$, including at $d=0$. When $d=O(B\delta)$ put $L_0=\lceil1/\delta\rceil$, $b_r=(r-1)\|x_r\|$, $W_r=x_r/\|x_r\|$ for occupied slots, $k_>=\sum_{r>M L_0}b_r$. For some fixed large $M$ and $\xi>0$,
\begin{align}
 \frac{g-a_p}{a_s}
 &\le\sum_{2\le r\le M L_0} b_r L_r(s,W_r)+(3/e-\xi)k_>-d/a_s+o(B),\label{eq:rare}\\
 L_r(s,W)&=\frac{\E_s[ W_{\rm diag}\{(k-rs)^2-(1-2s)(k-rs)-r a_s\}]}{(r-1)a_s},\notag
\end{align}
where $k$ counts defects in $r$ independent Bernoulli trials. With signed $O(k_>)$ in place of the strict tail term this is an equality for every fixed large $M$.
\end{lemma}
We prove this uniform quantum estimate in Appendix~\ref{a:rare}. The scalar constant is classical. Binomial differentiation, as in \cite[(18)--(21)]{adell}, gives
\begin{equation}\label{eq:bin}
 C_r(s)=\max_{\|W\|\le1} L_r(s,W)=r a_s\|\Delta^2{\rm Bin}(r-2,s)\|_1 ,
\end{equation}
where $\Delta b_k=b_k-b_{k-1}$ with zero extension. Indeed $\partial_t^2-(1-2s)\partial_t=a_s^2\partial_s^2$ along the logistic tilt. This subtraction fixes the mean to first order. For $rs\to0$ use $C_r\le4rs$. For $rs\to\lambda\in(0,\infty)$ the limit is $\lambda\|\Delta^2\pi_\lambda\|_1$ for the Poisson law. Roos \cite[Lemma 3, (29) and (33) in the preprint]{roos} gives the sharp bound $3/e$.

We give a proof of the bound and strict isolation, since attaining the bound at one does not itself exclude other means. Put $i,j=\lfloor\lambda+1/2\mp\sqrt{\lambda+1/4}\rfloor$ respectively. Telescoping the negative band gives half the limiting norm times $\lambda$ as
\[
 (\lambda-i)\pi_\lambda(i)+(j-\lambda)\pi_\lambda(j).
\]
The second term is at most $1/\sqrt{2\pi e}$ by Stirling and $-\log(1-y)-y\ge y^2/2$. For $i\ge2$ the first, with $x=(\lambda-i)/\sqrt i$, is at most
$x\exp(-\int_0^x v/(1+v/\sqrt i)\,dv)/\sqrt{2\pi}\le4e^{-2}/\sqrt\pi$,
maximizing at $i=2,x=\sqrt2$. For $i=1$ maximize $\lambda(\lambda-1)e^{-\lambda}$ at $(3+\sqrt5)/2$, obtaining less than $0.3091$. Both sums are below $3/(2e)$. For $i=0$ one has $j=1,2,3$. For $1$ the separate maxima are at most $1/e$ and $0.1612$, for $3$ at most $0.3569$ and $0.1945$ since $\lambda\ge3-\sqrt3$. These bounds follow by evaluating the second term at $j+1/2-\sqrt{j+1/4}$ (the exponential series through order 16 suffices for the upper bounds). For $j=2$ the limiting norm times $\lambda$ (twice the displayed sum) is $\lambda e^{-\lambda}(2+2\lambda-\lambda^2)$, with unique maximum at one in the band. Its derivative is $e^{-\lambda}(\lambda-1)(\lambda^2-4\lambda-2)$. There the score $k^2-3k+1$ is negative exactly at 1 and 2.

\begin{proof}[Proof of Theorem~\ref{t:sat}]
Consider competitive sequences $g\ge a_p-o(Bp)$. The onsite mean estimate from \eqref{eq:trace} on the interaction deletion chord forces $h\to+\infty$ and angle $\theta\to0$ with $\tan\theta=2|u|/h$. If $|u|\ge c>0$ on a subsequence, rotate into the field axis of gap $h_*=\sqrt{h^2+4|u|^2}$. Lemma~\ref{l:rare} there gives axial defect density and curvature $O(e^{-h_*}+B^2/h_*^2)=o(\theta^2)$, using $\sqrt D\le2B$ in that frame by the column bound below. The transverse mean is at most twice the square root of the axial defect density by positivity, so $p\sim\theta^2/4$. Transverse Pauli curvature is $\le2/h_*+O(B)$ by \eqref{eq:stage}. The seminorm triangle inequality gives $g=o(p)$, impossible. Thus $u\to0$. The lemma now gives $p\sim\delta$ and
\[
 g-a_p=-(1-2s)d+O(B\delta)+o(d)+(p-s)^2 .
\]
Since $p-s=d+O(B\delta)+o(d)$ this forces $d=O(B\delta)$, $p=s+O(B\delta)$. Apply \eqref{eq:rare} and compactness on $rs\le M+o(1)$ with \eqref{eq:bin}. For the reverse direction take $r$ nearest $1/p$, $W_r^\circ=1-2\1_{\{k=1,2\}}$, $x_r=B W_r^\circ/(r-1)$ and a diagonal onsite field. Here $D=0$. The first estimate brackets the desired mean with $s=p(1\pm CB)$ for large fixed $C$. Tune by continuity. The equality version gives the required coefficient.
\end{proof}

\begin{corollary}\label{t:sign}
At the prescribed mean, optimality through $o(Bp)$ in $g$ is equivalent to $h\to\infty$, $u\to0$ and
\[
 d=o(Bp),\qquad \sum b_r/B\to1,\qquad
 \sum_{|rp-1|>\epsilon}b_r=o(B)\ (\epsilon>0),\qquad
 \sum b_r\Tr \rho_p^{\otimes r}(W_r-W_r^\circ)^2=o(B),
\]
where $\rho_p=\diag(1-p,p)$. For such lists, keeping them fixed under the field sweep $P_t=f'(t)$, uniformly on compact real intervals,
\[
 \frac{P_t'/a_{P_t}-1}{B}\to \lambda e^{-\lambda}(2+2\lambda-\lambda^2),
 \qquad
 \frac{\operatorname{logit}P_t-\operatorname{logit}p-t}{B}
 \to e^{-\lambda}(\lambda^2-2)+1/e,\quad \lambda=e^t.
\]
\end{corollary}
\begin{proof}
The strict gaps force the first three conditions by \eqref{eq:rare}. On bounded count sets near $rs=1$ the polynomial has no integer zero in the limit. The deficit controls $1-W_r^\circ(z)\langle z|W_r|z\rangle$ on strings $z$, which bounds half the diagonal squared error by contractivity. Truncate binomial tails and use $\|\rho_p^{\otimes r}-\rho_s^{\otimes r}\|_1\le2r|p-s|$. Conversely the crude comparison gives $p\sim\delta$ then $d=o(B\delta)$. The score has bounded second moment near $rs=1$, so Cauchy--Schwarz and the equality estimate give the gain. For the sweep replace $h$ by $h-t$. Then $d_t=o(Bp)$ and $s_t/p\to e^t$ uniformly. On bounded counts the product likelihood ratios stay bounded on the useful spans, and bounded higher moments control the rest. Thus the same sign is tested at Poisson mean $\lambda$, giving the first limit by summing counts 1 and 2. Integrate the logit derivative for the second.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.55cm,font=\small]
\draw[->] (0,-1.03)--(0,1.55) node[left] {$F$};
\draw[->] (0,0)--(5.6,0) node[right] {$\lambda$};
\foreach \i in {1,2}{\draw (\i,.04)--(\i,-.04) node[below=2pt] {\i};}
\foreach \i in {3,4,5}{\draw (\i,-.04)--(\i,.04) node[above=1pt] {\i};}
\draw[sea,very thick,domain=0:5.35,samples=140] plot (\x,{\x*exp(-\x)*(2+2*\x-\x*\x)});
\draw[ink,dashed] (0,{3/exp(1)}) node[left] {$3/e$} -- (1,{3/exp(1)}) -- (1,0);
\fill[ink] (1,{3/exp(1)}) circle (1.7pt);
\draw[clay,<-] ({1+sqrt(3)},.05)--({1+sqrt(3)},.87)--(3.15,.87) node[right] {$1+\sqrt3$};
\end{tikzpicture}
\caption{The limiting response coefficient $F(\lambda)=\lambda e^{-\lambda}(2+2\lambda-\lambda^2)$ of Corollary~\ref{t:sign} for the fixed count sign. For $\lambda>0$ the field shift is $\log\lambda$. The plotted value at zero is the continuous extension. Reoptimizing at each mean would change the experiment.}\label{fig:response}
\end{figure}
Figure~\ref{fig:response} shows why an interaction optimized at one mean can lower the response at another. The field experiment measures an equilibrium derivative, which for a noncommuting log can differ from an ordinary count variance.

\subsection{When pinching loses response}
Pinch each local log, including onsite, into its vacuum and orthogonal complement and retune only the longitudinal field to the same $p$. Keep the pinched terms even if their norms drop. Write $g_{\rm pin}$ for this response. Competitiveness means $g\ge a_p-o(Bp)$ as above.

\begin{theorem}\label{t:pin}
For competitive lists with $\sum_{rBp>\epsilon}b_r=o(B)$ for every $\epsilon>0$, $g-g_{\rm pin}=-d+o(Bp)$. For just one non-onsite slot at $rBp\to C\in(0,\infty)$ the largest limiting loss $(g-g_{\rm pin})/(B a_p)$ among competitive lists is
\[
 \mathcal L(C)=\max_{x\ge0}\{2\kappa\sqrt{1-e^{-Cx}}-x\}
 =2\kappa D_*+C^{-1}\log(1-D_*^2),\qquad
 D_*=\frac{2\kappa C}{1+\sqrt{1+4\kappa^2 C^2}} .
\]
The maximum is attained in the limit for any positive joint approach to zero and integers of the indicated scale.
\end{theorem}
\begin{proof}
Diagonals are preserved and the pinched $D$ vanishes. Bracket the retuned thermal probability $\hat s=p+O(Bp)$ by Lemma~\ref{l:rare}. Through a common large fixed multiple of $1/p$ use \eqref{eq:initial}. Diagonal gains after the mean adjustment agree up to $o(Bp)$ since $s-\hat s=O(Bp)$ and at bounded $rs$ the score numerator and its logit derivative are $O(rs)$ by counting moments. Use original prices and the corresponding pinched contractions. Retuning exists by the bracketing and continuity argument. If two fields give the same mean, convexity makes the pressure affine between them and $C^2$ continuity makes both endpoint curvatures zero.

Drop $o(B)$ price using the band bound of Appendix~\ref{a:rare}, leaving a slowly vanishing cutoff on $rBp$ by diagonal selection. At each remaining insertion with $\lambda=r\delta\gtrsim1$ cut away exterior fields as in the proof of the strict tail estimate there, using a common normalized tilt $z/\sqrt\lambda$. The exterior error is $o(1)$ in normalized derivatives also for bounded $\lambda$, by the same disc bounds and gap domination. At fixed small real $z$ cut the isolated interval into $L_0$-cells for each list, costing $O(B(1+\lambda))$ in trace norm. In each cell the normalized root differs from the thermal product root by $O(b+\eta)$ in Hilbert--Schmidt norm with the notation of Appendix~\ref{a:rare}. Indeed the rotated error is $O(b)$ by Cauchy on the half exponential at the shifted gap, and undoing the rotation on the product costs $O(\eta)$ by the bounds on $U-1$ and bounded count moments. For independent cells squared root errors add as an upper bound by multiplying overlaps in $[0,1]$. Trace norm is at most twice root distance. Since $b+\eta=O(\sqrt B)$ the total error is $O(B(1+\lambda)+\sqrt{B(1+\lambda)})=o(1)$. Replacing $s$ by $\hat s$ costs $O(B\sqrt\lambda)$ by product root speed. Product mark expectations now agree. Use bounded higher normalized derivatives and shrink real difference steps last. The first two normalized mark derivatives differ by $o(1)$. Restoring factors $\sqrt\lambda/(r-1)$ and $\lambda/(r-1)$ and integrating gives $o(Bp)$ overall. This proves the first assertion with the scalar loss from \eqref{eq:initial}.

For the single-slot case write $x_r=\beta B W/(r-1)$, $\beta\le1$, $\|W\|\le1$. Its creation amplitude norm is at most $\sqrt r\|x_r\|=O(B/\sqrt r)$, so $|u|/h=O(\sqrt{Bp})$ by competitiveness. Choose azimuth zero and pass to a subsequence with $\theta^2/(4Bp)\to x<\infty$ for onsite angle $\theta$. The eigenaxis gap differs from $h$ by $O(hBp)=o(B)$, $h\sim\log(1/p)$. Both minority eigenvalues and measured onsite means are $p+O(Bp)$.

Let $R_\theta,R_0$ denote the two onsite product states on $r$ sites with their respective fields tilted by $t=z/\sqrt{rp}$. For $j=1,2$ the difference of the physical $t$ derivative of pressure from its onsite value is
\begin{equation}\label{eq:oneslot}
 \frac{\beta B}{r-1}(rp)^{j/2}\partial_z^j\Tr W R_\varphi(z)|_0+
 O(B^2(rp)^{j/2}/r),\qquad \varphi=\theta,0 .
\end{equation}
Indeed both internal and bond logs on $r$-cells have norm $O(B)$. The two-level formula bounds product curvature by $O(p)$ for small real shifts, giving centered discs in $z$. Scale internal and bond pieces by $w/B$ and use the run expansion of Appendix~\ref{a:rare}, absorbing internal terms into cell perturbations. The remainder is $O(B^2)$ per cell through two normalized derivatives. The first term counts all starts. For the pinched log the diagonal product allows $W$ itself. Thus measured mean mismatches are $O(B\sqrt{p/r})=o(Bp)$ and
\[
 (g-g_{\rm pin})/(B a_p)=-x+\beta\Tr W(R_\theta''(0)-R_0''(0))+o(1)
\]
by the onsite formula.

Decompose the $r$ spins into spin $\ell/2$ sectors $\ell=r-2k$, $0\le k\le r/2$. The multiplicity $m_k=\binom rk-\binom r{k-1}$ follows by differencing adjacent weight multiplicities. Indeed the total raising and lowering matrices with total $Z/2$ obey the spin commutation relations. Starting from a highest weight $j$, lowering $a$ times gives successive squared ladder factors $a(2j-a+1)$ by the commutator, exhausting weights $j$ through $-j$. Repeat on the invariant orthogonal complement. The normalized ladder basis agrees with that on the symmetric $2j$-spin power, also for rotations. For minority eigenvalue $y$ the levels down from the top in the field axis have ratio $y/(1-y)$. The sector weight is
\[
 \binom rk y^k(1-y)^{r-k}\frac{r-2k+1}{r-k+1}
 \frac{1-(y/(1-y))^{\ell+1}}{1-y/(1-y)}
\]
by summing $m_k y^{k+i}(1-y)^{r-k-i}$. Replacing weights by binomial and spin states by top projectors costs $O(y)$ in trace norm, since $k/(r-k+1)\le2k/r$ and the omitted binomial tail is $\le2y$.

Write $\Pi_{k,\varphi}$ for the top projector at the unshifted axis and $p_z=\operatorname{logistic}(\operatorname{logit}p+z/\sqrt{rp})$. For fixed small real $z$ replace each product by
$\bigoplus_{k\le r/2}{\rm Bin}(r,p_z)_k\Pi_{k,\varphi}\otimes I/m_k$.
Indeed the eigenvalue logit error from $\sqrt{(h-t)^2+4|u|^2}$ is $O(B+\theta^2/\sqrt{rp})$, costing $O(B\sqrt{rp}+\theta^2)=o(1)$ by binomial root speed. The axis changes by $O(\theta/(h\sqrt{rp}))$, costing at most $\sqrt r$ times this angle by the symmetric tensor formula. Both product and replacement families have bounded trace norm third derivatives on smaller discs by the centered argument and fixed trace-nonincreasing preparation from the binomial law. Take symmetric differences then shrink the step to compare second derivatives.

The binomial second derivative $b_k''$ in $z$ at zero equals its mass times $((k-rp)^2-r a_p)/(rp)$. Thus $\sum|b_k''|\to\kappa$ by the central limit theorem and fourth moments, with negligible absolute weight away from $k/r=0$. Squared top overlap is $\cos^{2\ell}(\theta/2)$, so $D_k=\sqrt{1-\cos^{2\ell}(\theta/2)}$ tends in this weighted sense to $D_x=\sqrt{1-e^{-Cx}}$. The two nonzero eigenvalues of the projector difference are $\pm D_k$ when distinct. Thus the signed norm tends to $2\kappa D_x$.

For recovery take $\theta=2\sqrt{x Bp}$ and on each sector use
$W_k=\operatorname{sign}(b_k'')(\Pi_{k,\theta}-\Pi_{k,0})/D_k$,
zero at degeneracy, tensored with identity on multiplicities. Set $\beta=1$ and vary onsite length at this angle, bracketing the onsite measured probability by $p\pm C_1B\sqrt{p/r}$ with $C_1$ large by \eqref{eq:oneslot}. Keep the mark fixed during tuning. The two individual gains in $B a_p$ units tend to $\kappa D_x-x,-\kappa D_x$ by the opposite projector expectations. Maximize $2\kappa D+C^{-1}\log(1-D^2)$ on $[0,1)$ to obtain $D_*$. There $x<\kappa D_*$ by $-\log(1-y)<y/(1-y)$ at $y=D_*^2$ and $\kappa C=D_* /(1-D_*^2)$. This proves competitiveness and recovery.
\end{proof}

\paragraph{A separated readout.}
The failure of pinching can already be seen with disjoint sets of spins. Let $B^{-1}$ be integral, take onsite mean $p_0=B^2$, angle $\theta=B^2$, and radius $a$ with $\cos\theta\tanh a=1-2p_0$. On $l=B^{-5}$ of $r=B^{-6}$ sites use the sign of $\sum X_i-l\mu/2$, $\mu=(1-2p_0)\tan\theta$. Multiply by the sign of $(N-np_0)^2-na_{p_0}$ on the remaining $n=r-l$ sites, assigning ties positive sign. Use this contraction at full price. The expansion \eqref{eq:oneslot} holds with $p_0$ by the same normalized disc proof for $rp_0\to\infty$, $\theta^2=O(Bp_0)$. In particular the true mean differs by $O(B\sqrt{p_0/r})=o(Bp_0)$, also the precision needed to retune the pinched product. The onsite loss is $o(Bp_0)$.

The first sign tends to $+1$ in the original product since $l\mu^2\to\infty$ and to $-1$ in the diagonal product. Its normalized derivatives vanish by the disc bounds on its own sites and the factors $(l/r)^{j/2}$. Diagonal products have the same test means after pinching the test. Let $\pi(t)$ be the count probability and $v=\operatorname{logit}\pi$. The two-level formula with field components $a\cos\theta-t/2,a\sin\theta$ gives $v'(0)\to1$, $v''(0)=O(1)$, also true for the retuned logistic parameter. For $Y=(k-n\pi)/\sqrt{n a_\pi}$ the normalized second density ratio is
\[
 \frac{n a_\pi}{rp_0}v'(0)^2(Y^2-1)+\frac{\sqrt{n a_\pi}}{rp_0}v''(0)Y .
\]
The centering mismatch in standard deviations is $O(B)$. The central limit theorem and bounded fourth moments give count contribution $\kappa+o(1)$. Consequently the two gains over $a_p$, in units of $B a_p$, tend to $\kappa$ and $-\kappa$.

\begin{example}[Which measurement sees the reward?]\label{ex:collective}
For a Hermitian derivative $A=A_+-A_-$ with positive and negative parts, restricting a decision to a discrete measurement with effects $M_y$ costs exactly $2\sum_y\min(\Tr M_y A_+,\Tr M_y A_-)$ in the signed optimum. Indeed the best postprocessing takes the sign of each signed mass.

For the transverse example of Section~\ref{s:finite} put $\sigma(u)=e^{hZ+uX}/\Tr e^{hZ+uX}$, $a=\tanh h/h$, and take the second derivative at zero of $\sigma(t/\sqrt n)^{\otimes n}$. Repeat a single-spin measurement independently. Its first and second density ratios $S,T$ (derivatives divided by base probability) are centered and bounded uniformly over measurements by faithfulness. This follows also for continuous outcomes by using the trace measure. The second product ratio is
$(\sum S_i/\sqrt n)^2-\sum S_i^2/n+\sum T_i/n$.
Its absolute first moment tends to $\kappa\E S^2$ along subsequences with converging variance, by the bounded array central limit theorem and fourth moments. Since $\sigma'(0)=aX/2$ is the symmetrized product of $\sigma(0)$ with $aX$, Cauchy--Schwarz on each effect gives $\E S^2\le\Tr\sigma(0)(aX)^2=a^2$, attained by measuring $X$.

In the spin sectors above take $I-2\Pi_{k,0}$ instead. For fixed radius $h$ and angle $\vartheta$ the probability of the original top in sector $\ell=n-2k$ is
\[
 \frac{1-q}{1-q^{\ell+1}}
 (\cos^2(\vartheta/2)+q\sin^2(\vartheta/2))^\ell,\qquad q=e^{-2h},
\]
by the symmetric tensor binomial overlaps. Here $\vartheta=\arctan(t/(h\sqrt n))$. The change in radius to $\sqrt{h^2+t^2/n}$ costs $O(n^{-1/2})$ in the second derivative by the centered radial product score. The sector weights are bounded by a fixed multiple of the minority binomial masses, so $\ell/n\to\tanh h$ in probability. Differentiating the angle gives limiting pairing $(1-q)^2\tanh h/h^2=a^2(1-e^{-4h})>\kappa a^2$ at $h=4$. Thus a collective binary decision beats every independently repeated one-spin measurement in this example.
\end{example}

\section{Population changes and the cost of switching}\label{s:pop}
Take free fields and prices $w_r\asymp r$ for $r\ge2$, $w_r/r\to\gamma>0$. Use actual populations $p$ in a fixed basis and the sphere coordinate $2\sqrt p$ for the Fisher metric. Let $p^0(s)$ be a unit-speed great circle in the interior. In a short tube take $\phi(p)=2\arcsin(n\cdot\sqrt p)$ with $n$ the initial unit tangent in sphere coordinates and origin on the circle. Center its population gradient to get the diagonal field $F$. Thus $\E_p F=0$, $\E_p F^2=1$ and $(p^0)'=p^0 F$ componentwise. We take fixed arcs short enough that paths of length at most twice the reference length stay in a compact faithful one-site neighborhood within this chart, by \eqref{eq:trace} for small $B$.

For independent labels $\xi_i\sim p$ define
\[
 R_r=2\sum_{i<j\le r}F(\xi_i)F(\xi_j),\qquad
 \Lambda_p(U_r)=\E_p (U_r)_{\rm diag}R_r,\qquad C_r(p)=\E_p|R_r|/w_r .
\]
The fixed-log derivative at product pairs against $(\sum F_i)^2-r$. Subtracting the variance change at the actual populations pairs away $\sum(F_i^2-1)$, leaving exactly $\Lambda_p$, also for quantum insertions. Sum it over slots. The bounded-score central limit theorem and fourth moments give $C_r\to\beta_0=\kappa/\gamma$ locally uniformly.

For an arc of length $h$ on time $[0,h]$ the energy square against $F$ is
\begin{equation}\label{eq:pop}
 E_h=h-\int_0^h(g_X(F,F)-1)\,ds+K_h,\qquad K_h=\int_0^h\|\dot X-F\|_{g_X}^2\,ds ,
\end{equation}
by integrating $d\phi$, and $d_B^2=h\inf E_h$. For each fixed diagonal local test $W$ put
\[
 y_W=p_X(W)-\E_p W,\qquad V_W=W-\nabla_p\E_p W
\]
subtracting the gradient as a field. Then $dy_W=g_X(V_W,dX)$. The observation vanishes on every onsite product including coherent ones. Indeed diagonal tests depend only on the diagonal one-site probabilities in this case. Differentiation along any uniform onsite field therefore also gives zero. Hence $|y_W|+|g_X(V_W,F)|\le C_W B$ by \eqref{eq:susc} and \eqref{eq:sorted} (the population and its polynomial gradient change by $O(B)$). At a diagonal product the Gram matrix is that of collected words after removing constants and all one-site components, by independence. Denote this projection by $Q_p$, using products of centered orthonormal letters in $L^2(p)$ and identity. The diagonal field modulo constants at prescribed populations and small diagonal interactions $J$ can be solved locally by the implicit function theorem. Indeed its covariance matrix $\chi$ is uniformly invertible on the quotient near the diagonal product by \eqref{eq:sorted}. For the projected second Gibbs coefficient compare Plefka \cite[(17)--(22)]{plefka}. The Schur complement gives exact squared speed
\begin{equation}\label{eq:schur}
 \dot p^{\,T}\chi^{-1}\dot p+
 \|\dot J\|^2_{g_X\ {\rm projected\ off\ diagonal\ fields}} .
\end{equation}
Writing $H$ here for the diagonal field, completing the square in its velocity uses $\dot p=\chi\dot H+g_X(\,\cdot\,,\dot J)|_{\rm fields}$. The remaining form is the Schur complement in the interaction variables. The first term on the reference is $1-(g_X(F,F)-1)+O(B^2)$ by matrix inversion at the actual populations.

\subsection{Product endpoints at intermediate separation}
Let $p_*=p^0(0)$, $Q=Q_{p_*}$, $\mathcal K=Q\{J\text{ diagonal},\ J_1=0,\ \mathcal C(J)\le1\}$,
$c(q)=\min_{QJ=q}\mathcal C(J)$ on these lifts and
$\mathcal R(q)=\Lambda_{p_*}(J)+\beta_0(1-c(q))$.
Here $\Lambda$ is twice the sum of collected $F,F$ coefficients, absolutely convergent since the absolute pair sum per slot is at most $\sqrt{\binom r2}\|J_r\|$. The image is compact in coefficient $\ell^2$ by slot extraction and the $O(N^{-1/2})$ half-moment tail bound. Fatou gives the minimum. The reward is concave and upper semicontinuous since any price lost in a slot limit can contribute at most $\beta_0$ per unit by the tail limit.

\begin{theorem}\label{t:inter}
For specified diagonal product endpoints at $0,h$, $h/\sqrt B\to\lambda\in(0,\infty)$,
\[
 \lim\frac{d_B^2-h^2}{B^2}=
 \min_{\substack{q\in H^1_0([0,1];\ell^2)\\q(t)\in\mathcal K}}
 \int_0^1(\|q'\|^2-\lambda^2\mathcal R(q))\,dt .
\]
If $C_{\max}=\sup_r C_r(p_*)>\beta_0$ the value lies strictly between $-\lambda^2 C_{\max}$ and $-\lambda^2\beta_0$.
\end{theorem}
\begin{proof}
Compactness, the energy bound and upper semicontinuity yield existence, strict convexity gives uniqueness. Use \eqref{eq:pop} on unit time with field $hF$, replacing the first term by $h^2$ and multiplying the response integral by $h^2$. Here and below a competitive path for the lower bound can be taken within $o(B^2)$ in squared length of the infimum, with energy within $o(B^2)$ of that squared length in unit time. The product reference is feasible for this comparison. For competitive paths the one-site state stays $O(h)$ from the initial state. The product BKM bound by actual diagonal variance and \eqref{eq:sorted} give $g_X(F,F)\le1+O(B)$, hence the residual square is $O(B^2)$. Test $y_W/B$ on each centered basis word of degree at least two. The derivative from $hF$ is $O_W(h)$, the residual is bounded in $L^2$. Extract uniform limits for each finite collection. The limiting Gram matrix is identity, so duality against vector test functions then exhaustion bounds the liminf of the residual square divided by $B^2$ below by $\int\|q'\|^2$. Product endpoints give zero traces.

At a fixed time extract a slot limit $J$ of normalized non-onsite interactions. Integrating $dy_W$ from the onsite product shows $q=Q J_{\rm diag}$ since spans above $N$ cost $O_W(N^{-1/2})$ in $y_W/B$. For the response freeze $F$ and subtract the classical variance at the actual populations. The initial product contribution is nonpositive. On fixed spans Taylor at the limiting diagonal product gives $\Lambda$ through $o(B)$ after that subtraction. On diverging spans Lemma~\ref{l:signed} gives gain at most $\beta_0+o(1)$ per price, since the population change costs $O(1/\sqrt r)$ per price and the product frequency is zero. Varying $F$ by $o(1)$ costs $o(1)$ per price by the mixed derivative bound. Thus the limsup of $(g_X(F,F)-1)/B$ is at most $\Lambda_{p_*}(J_{\rm diag})+\beta_0(1-\mathcal C(J))\le\mathcal R(q)$. Apply reverse Fatou. Equality forces total normalized price tending to one and slot limit price $c(q)$ almost everywhere along a further subsequence, since the positive excess over the bound vanishes in $L^1$ and integrals agree. This last conclusion uses asymptotic equality in the energy bound. Thus the integrated normalized price beyond a fixed cutoff, then cutoff to infinity, tends in both iterated bounds to $\int(1-c(q))$. Indeed fixed partial prices have limsup at most $c(q)$, and along any diverging cutoff the included liminf is at least $c(q)$ by extraction.

For recovery take mesh spacing $1/m$ with uniform random shift and include endpoints. Linear interpolation reduces kinetic energy by Jensen, and the trapezoidal reward lower bound by concavity loses $O(1/m)$ in expectation since the reward is bounded. Fix a good shift. Truncate minimizing node lifts and interpolate. The projected kinetic term converges for this mesh and rewards converge by absolute summability. Spend node slack (zero at endpoints) on a common initial product sign in a slot $1\ll r\ll B^{-1}$. Since $h\sqrt r\to0$, the dual norm part of Lemma~\ref{l:signed} and negligible population correction give its full reward. Its normalized velocity seminorm is $O_m(r^{-1/2})$. Solve fields by \eqref{eq:schur}, now multiplying its first term by $h^2$, and improve the mesh last. In these recovery paths the added long-slot score is the sign of the isolated product second density derivative divided by its slot price, with the appropriate fraction of slack. A small bump toward any better finite slot beats the constant tail reward linearly against quadratic cost. Equality with the pointwise maximum would force zero velocity and hence the zero path, proving strictness.
\end{proof}

\subsection{Simple changes of the maximizing span}
For the rest of the switching argument $h$ is fixed as $B\downarrow0$. Assume $F$ has distinct entries locally, a strict gap above the tail, and one or two leading finite slots locally separated from all others, with no zero scores on their strings. Suppose ties are finitely many separated simple interior crossings, none at endpoints. Let $U_i=\operatorname{sign}(R_i)/w_i$ in the leading slot $i$, $C_0=\max C_i$. At a crossing from $-$ to $+$ use
\[
 D=U_+-U_-,\quad \sigma^2=\|Q_{p_c}D\|^2>0,\quad
 A=(C_+-C_-)'(s_c)/2>0,\quad J=\sigma^2/2,\quad l=(3J/A)^{1/3}.
\]
The derivative is along $p^0$. Prescribe endpoint states on the respective winning lists $BU_i$ with fields solving the populations.

\begin{theorem}\label{t:switch}
Under these hypotheses,
\[
 d_B=h-\frac B2\int_0^h C_0(p^0(s))\,ds+
 B^{5/3}\sum_c 3A_c l_c^2/10+o(B^{5/3}).
\]
For binary populations the result holds on any compact interior arc with these crossing conditions, also for endpoints specified only by their means.
\end{theorem}
\begin{proof}
We first give the local response estimate. Write $u$ for the Hilbert--Schmidt norm of the off-diagonal onsite log, $b_i=w_i\|X_i\|$ for selected slots, and $d_i=\sum_z(\|X_i\|-\operatorname{sign}(R_i(z))(X_i)_{zz})$. Fill any missing charge into a best selected slot to give proportions $\theta_i$. Then
\begin{equation}\label{eq:stability}
 g_X(F,F)\le 1+B\sum_i\theta_i C_i(p)+O(B^2)
 -c\big[u^2+B-\sum_i b_i+\sum_i d_i\big] .
\end{equation}
This display is local on compact faithful one-site neighborhoods, with $\theta_i\ge b_i/B$ and $\sum\theta_i=1$. If spectra need not stay in a compact faithful set, the assertion below uses $\min(u^2,1)$ instead. Here is the justification including the tail uniformity. At product the arithmetic minus logarithmic mean bounds $c\|[\log\rho,F]\|_2^2$ in the variance difference on compact faithful spectra, by dividing the weights by squared log differences and taking the positive limit. Distinct entries control $u^2$. For static competitors approaching equality, compactness of density matrices and continuity of the logarithmic mean down to zero imply every limit commutes with $F$, hence is the prescribed faithful diagonal. Deleting interactions changes curvature and populations by $O(B)$ uniformly. Outside a sufficiently small neighborhood this fixed deficit suffices on compact sets.

Delete slots above a fixed high cutoff. On restoring them in order, the gain in susceptibility less classical variance at actual populations, with $F$ frozen, is strictly below either selected score per actual tail price. Otherwise shrinking neighborhoods of diagonal products, increasing cutoffs and decreasing budgets would give a sequence contradicting Lemma~\ref{l:signed} at zero frequency. Population shift costs $O(1/\sqrt r)$ per price. Shrink tie neighborhoods so both selected scores beat discarded slots. In retained slots solve diagonal fields at truncated populations. On diagonal lists the corrected response and its population derivative are $O(B)$ since both vanish at the diagonal product. Moving truncated populations back costs $O(B)$ times deleted charge. At fixed populations the diagonal word derivatives tend to those of $\Lambda_p$. Replacing selected diagonals by their signs at the same norm thus gains $\ge c\sum d_i$, while other finite slots lose a strict amount per price compared with filling a selected slot. All first off-diagonal derivatives vanish on diagonal logs by trace pairing, also with the field solved. Negative onsite Hessian and completing squares bound the correction by $-c'u^2+C\sum_{r\ge2,\ {\rm retained}}\|(X_r)_{\rm off}\|_2^2$. In each selected row the off-diagonal squared sum is at most $2\|X_i\|(\|X_i\|-\operatorname{sign}(R_i(z))(X_i)_{zz})$ by squaring the row. Other retained slots cost $O(B)$ times rejected price. Absorb these errors after fixing the cutoff. This compares with an actual diagonal mixture before the finite Taylor expansion giving \eqref{eq:stability}. For this last conclusion use the comparison before Taylor expansion. The filled diagonal list with the prescribed populations has response at least that of the original list, with a strict gain for any positive missing price, sign deficit or transverse error. Thus the local static maximum reduces exactly to the selected simplex for small budgets. The $O(B^2)$ error in \eqref{eq:stability} alone would be insufficient for this conclusion.

By \eqref{eq:pop} and smooth product response the population velocity differs from $pF(p)$ by $O(B+u+\|\dot X-F\|_{g_X})$. Thus $\|p-p^0\|_\infty\le C(B+\|u\|_2+\sqrt{K_h})$ by Gr\"onwall. Transferring the Lipschitz finite maximum to the reference costs $O(B^2+B\sqrt{K_h}+B\|u\|_2)$ in the integral. Absorb by squares and use the recovery below. Then
\[
 K_h+\int_0^h (u^2+B-\sum b_i+\sum d_i)\,ds=O(B^{5/3}).
\]
The transfer error is now $o(B^{5/3})$ and deflection $O(B^{5/6})$.

Put $\delta=B^{1/3}$, $z=(s-s_c)/\delta$ and
$U_B=(y_D/B-\langle Q_{p_c}D,Q_{p_c}U_-\rangle)/\sigma^2$.
This is locally bounded in $H^1$ since $\delta K_h/B^2=O(1)$ and the rescaled drift is $O(\delta)$. On bounded windows the normalized missing charge and sign deficits vanish in $L^1(dz)$ since $B^{5/3}/(B\delta)\to0$. Pass to almost everywhere convergence also for $u\to0$. The row bounds give $o(B)$ matrix errors there. Integrating $dy_D$ from the onsite product gives $U_B-\theta_+\to0$ there by fixed-slot convergence and the vanishing missing charge. Thus its locally uniform limit lies in $[0,1]$. The witness squared norm converges almost everywhere to $\sigma^2$ and is bounded. Testing the rescaled derivative against compactly supported functions in the dual formula for squared norm gives the kinetic liminf $J\int |U'|^2$ for $K_h/(2B^{5/3})$ on the window. Fatou on the nonnegative score loss gives the potential term since deflection is $o(\delta)$. Exhaust disjoint windows. Conversion from energy to length costs a factor $1/2$ and $O(B^2)$, giving per crossing the minimum over $0\le U\le1$ of
\[
 \int_\R J|U'|^2+A\big[(-z)_+U+z_+(1-U)\big]\,dz .
\]
The preference changes sign at zero and the penalty is linear in the losing share. For a different regime of moving wells with a sharp interface limit see \cite[Theorem 1.4]{cg}. The minimizer here equals $1/2+3z/(4l)-z^3/(4l^3)$ on $[-l,l]$, extended by zero and one. It satisfies $2JU''=-Az$ inside with zero joining slopes. Integration by parts leaves a squared derivative difference and nonnegative exterior term. Integration gives $3Al^2/10$. Conversely prescribe $p^0$, use $B(U_-+UD)$ in each layer and pure signs elsewhere, solving fields by \eqref{eq:schur}. Uniform finite-dimensional inversion gives the same linear reward, and the projected kinetic cost tends after scaling to $J\int|U'|^2$ with the length factor. This gives recovery including the asserted preliminary bound.

For binary means use $s(m)=\arcsin m-\arcsin m_-$ clipped to the interval, $F=Z/\sqrt{1-m^2}$ inside and zero outside and at its ends, ignoring constants. The chain rule holds also on level sets almost everywhere. Globally $g=g_X(F,F)\le1+CB$ by product variance and \eqref{eq:stage}. Inside use \eqref{eq:stability} with $u^2$ truncated at one by static localization, outside $g=0$ gives a fixed deficit. The square and $E_h\le h+O(B)$ imply $\int |g-1|=O(B)$ and
$\sup_t|s(m(t))-t|\le\int|g-1|+\int|g_X(F,\dot X-F)|=O(B+\sqrt{K_h})$.
The score loss outside the interval can be charged against the fixed deficit since the clipped reference has bounded scores. The same absorption works with the clipped reference. Each interior crossing window is inside the actual interval for small $B$. The witness drift is uniformly $O(B)$ there by product cancellation and \eqref{eq:sorted}, even for large fields. The bounded deficit controls bad fields in measure, enough for the Gram and proportion limits. This proves the binary assertion.
\end{proof}

If product states replace the prescribed winning states on a fixed short arc with unique endpoint leaders, the excess over the first two terms is instead $\Theta(B^{3/2})$. Ramp the interactions over lengths $\sqrt B$ at both ends to get the upper bound by \eqref{eq:schur}. If the excess were $o(B^{3/2})$ along a sequence, the preceding absorption makes $K_h$ and integrated deficits $o(B^{3/2})$. On the first $\sqrt B$ window the initial winner $W$ has full proportion and negligible relative defects almost everywhere in rescaled time along a subsequence. Thus $y_W/B\to\|Q_{p^0(0)}W\|^2>0$ there since the reward sees only pairs. Yet $y_W(0)=0$ and drift plus Cauchy gives $\sup|y_W|/B\le C(\sqrt B+B^{1/4}\sqrt{K_h}/B)=o(1)$, a contradiction.

\subsection{The binary phase table}
For $w_r=r-1$ and $p=(1-m)/2\in(0,1/2]$ write $q=1-p$ and
\[
 H_r=rpq^{r-3}[2+2(r-4)p-r(r-3)p^2].
\]
Let $p_*$ be the root of $18p^3-40p^2+24p-3=0$ in $(1/6,0.17)$ and $p_r$ the root of $H_{r+1}=H_r$ in $(1/(r+1),1/r)$ for $r\ge6$.

\begin{proposition}\label{t:binary}
The maximum $C(p)=\max_{r\ge2} C_r(p)$ over the coefficients in \eqref{eq:bin} is given below, with both choices at shared endpoints. Uniformly on compact interior intervals $S_B(m)=(1-m^2)(1+B C(p))+O(B^2)$. As $m$ increases from zero, the first tie between optimal finite slots for small positive $B$ is at $m=5/9+(1322/2187)B+O(B^2)$.
\end{proposition}
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Defect probability & Span & Negative counts & Score\\\midrule
$[2/9,1/2]$ & 2 & 1 & $8pq$\\
$[p_*,2/9]$ & 3 & 1 & $6pq(2-3p)$\\
$[p_6,p_*]$ & 6 & 1, 2 & $H_6$\\
$[p_r,p_{r-1}]$, $r\ge7$ & $r$ & 1, 2 & $H_r$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Write $n=r-1$, $t=np$, $w=tq$, $b_k={\rm Bin}(n,p)_k$. The roots of the score polynomial have floors $i,j=\lfloor t+1/2\mp\sqrt{w+1/4}\rfloor$. Telescoping with $\Delta{\rm Bin}(n-1,p)_k=(t-k)b_k/(npq)$ gives
\begin{equation}\label{eq:edges}
 C_r=2(1+1/n)[(t-i)b_i+(j-t)b_j].
\end{equation}
We give an analytic exclusion of the other edge pairs. In the polynomial inequalities below we specify coefficient bounds to make the algebra reproducible. On an interval put $u$ equal to the affine coordinate running from zero to one. For $P=\sum a_k u^k$ of degree $d$, use the identity
\[
 P=\sum_{j=0}^d B_j\binom dj u^j(1-u)^{d-j},\qquad
 B_j=\sum_{k\le j} a_k\binom jk/\binom dk .
\]
It follows by expanding $u^k(u+1-u)^{d-k}$. In two variables apply it in each variable. A lower bound on the coefficients bounds the polynomial everywhere on the rectangle.

Set $T=1103/1000$. There is a feasible score exceeding $T/(1-p/2)$. For $p\ge1/5$ use $8pq$ and minimize the log concave product $8pq(1-p/2)$ at the ends. For $p\le1/5$ take the sign negative on 1 and 2 at $r=\lceil1/p\rceil$. Its score $H_r$ is log concave in real $r\in[1/p,1/p+1]$ by the positive concave bracket. At the two ends set $A=H_r/q^{r-3}$ and $y=1-(r-3)(p+p^2/(2q))$. The pairs $(A,2qy)$ are
\[
 (3-5p,5p-3p^2),\qquad (3-2p-3p^2+2p^3,3p-2p^2).
\]
Since $\log q\ge-p-p^2/(2q)$ we have $e q^{r-3}\ge1+y+y^2/2$. In the two cases the polynomials
$q^2[(1-p/2)A(1+y+y^2/2)-3]/p$
on $[0,1/5]$ have degrees 5 and 7 and minimum coefficients $249/1250$ and $47559/156250$ by the identity above. This proves the benchmark since $3/e>T$.

First let $i\ge1$, $n\ge3$, so $x=rp\ge2$ by testing the score at one. We use two bounds on binomial edges. For any $1\le k<t$, $z=t-k$, $m=n-k$, the binomial to Poisson ratio at mean $t$ satisfies
\[
 b_k/\pi_t(k)\le\sqrt{1+k/m}\,e^{-z^2/(2m)} .
\]
Indeed at $t=k$ its log is
$\sum_{a=0}^{k-1}\log(1-a/n)+m\log(1-k/n)+k$.
The trapezoid underestimate of the integral of $\log(1-u/n)$ bounds this by $-\tfrac12\log(1-k/n)$. From there the log ratio changes by $z+m\log(1-z/m)\le-z^2/(2m)$.
If $z^2\ge k$ the ratio bound is at most one. Otherwise maximize it over $1/m\ge0$, giving
\[
 z b_k\le\sqrt k\,\pi_{k+z}(k)\exp((z^2/k-1)/2).
\]
The right side increases to $\sqrt k\,\pi_{k+\sqrt k}(k)$ by log derivative $z/k-z/(k+z)$. In both cases $z b_k$ is bounded by the Poisson lower-edge maximum, below $0.3091$ by the estimates following \eqref{eq:bin}. For $t<k\le n/2$ Stirling gives
\[
 b_k\le(2\pi u)^{-1/2}\exp[-nD_{\rm KL}(k/n\Vert p)],\qquad u=k(1-k/n).
\]
The factorial correction in the numerator is smaller than that for $k!$ alone. The divergence in the exponent has second derivative $1/[v(1-v/n)]\ge1/u$ in count $v$ from $t$ to $k$. Hence $(k-t)b_k\le1/\sqrt{2\pi e}<0.242$.

If $j\le n/2$, \eqref{eq:edges} is therefore strictly below $T(1+1/n)\le T/(1-p/2)$. If $j>n/2$, then $p\ge1/2-\sqrt{n+1}/(2n)$. For $n\ge5$ we have $j<n$ from the same root formula. Reflecting the upper edge and using the lower-edge estimate gives
\[
 C_r\le4(0.3091)(1+1/n)<2-2(n+1)/n^2\le8pq.
\]
For $n=4$ use $j<4$, $p\ge2/5$ and the same reflected bound. For $n=3$ only $p=1/2$ occurs and substitution gives $C_4=1$.

It remains to consider $i=0$, $n\ge3$. Now $x<2$ and $j\in\{1,2,3\}$. The pair $(0,2)$ gives $H_r$. For $j=3$ we have $1\le x<2$ and
\[
 C_r=2x q^{r-4}G,\qquad G=q^3+(3-x+p)(x-2p)(x-3p)/6 .
\]
By the binomial series $q^{-r}\ge\sum_{k=0}^6\prod_{a=0}^{k-1}(x+ap)/k!$. On $[1,2]\times[0,1/2]$ the polynomial
\[
 Tq^4\sum_{k=0}^6\frac{\prod_{a=0}^{k-1}(x+ap)}{k!}-2x(1-p/2)G
\]
has bidegree $(6,9)$. Substituting $x=1+u$, $p=v/2$ in the coefficient identity gives lower bounds for the seven rows, in order of increasing $u$ index, of
$(78,157,140,136,216,195,163)/1000$.
Thus this case loses to the benchmark as well.

For $j=1$ we have $C_r=2x(2-x)q^{r-2}$. At fixed $x$, $(1-p/2)q^{x/p-2}$ increases with $p$, since its log derivative is at least $(2-x/2)/q-1/(2-p)>0$ by the series for $\log q$. For $r\ge5$ put $p=x/5$ in this upper bound. The degree-six polynomial
$T-2x(2-x)(1-x/5)^3(1-x/10)$
has minimum coefficients $2567/40000$, $2891/160000$, $19393/512000$ on the three successive intervals with endpoints $0,1/2,3/4,2$. For $r=4$ put $D=8pq^2(2-4p)$. On $[0,1/8]$ the minimum coefficient of $T-(1-p/2)D$ is $6743/256000$. On $[1/8,1/6]$ that of $H_7-D$ is $275/17496$. Above $1/6$ the difference from the three-site one-count score is $2pq(2-15p+16p^2)<0$.

For $n=1,2$ direct substitution gives the first two sign choices and $H_3=6pq$ where applicable. Compare all feasible $H_r$. $H_4=8pq(1-2p^2)$ loses to span two. The difference of $H_5$ from the three-site one-count score divided by $2pq$ is $25p^3-30p^2+9p-1<0$ by its stationary points. For $r\ge6$ the sign of $H_{r+1}-H_r$ is that of
\[
 2+2(r-4)p+(-5r^2+7r+8)p^2+(r^3-3r-2)p^3 .
\]
It is positive at $1/(r+1)$ and negative at $1/r$, with at most two positive roots by sign variations. At the positive zero of the old bracket the next is negative by its increment $2p[1-(r-1)p]$ since the old bracket is positive at $1/(r-1)$. Later brackets stay negative. Thus only the first simple root matters. Comparing $H_6$ to the three-site score gives the stated cubic times $-6p^2q$. Its sign changes just once on the relevant interval, with $p_6<1/6<p_*$. Comparing two and three gives $2/9$. The winning scores have no zero strings by substituting in the two roots (for $r\ge7$, $(r-1)/(r+1)<t<1$, $q\ge5/6$). The larger winning block has nonzero full centered coefficient. Up to a nonzero factor the alternating binomial sum over its negative counts is $-r$ for one count and $r(r-3)/2$ for two. No shorter term has that collected component. This verifies the projected gap at switches.

Apply the static reduction in \eqref{eq:stability} and finite covers to obtain the uniform expansion. Near the first switch use share $z$ of the three-site term, $U=(1-z)W_2+zW_3/2$ in separate slots with the indicated signs. For the field Legendre potential $\Psi=P-h_Zm$, $\Psi_{mm}=-1/\chi$. By the Schur complement its expansion is $\Psi_0+B\E_m U+B^2Q_m/2+O(B^3)$ in fixed finite coordinates. With $v=1-m^2$, $w=(1+3m)/8$, centering $W_3/2$ gives pair coefficient $w$, triple coefficient $3/8$. Collecting the two nearest pairs gives
\[
 Q_m=v^2[(1-z+2wz)^2+(wz)^2]+v^3(3z/8)^2 .
\]
At $m=5/9$ its second $m$ derivative is $137z^2/81-1072z/243-8/27$. Its endpoint difference is $-661/243$, while the linear-in-$B$ difference in $\Psi_{mm}$ is $(9m-5)/4$. Smooth fixed-slot pressure here follows also from the finite positive transfer matrix. Strict convexity in share for small positive $B$ forces a pure endpoint and the implicit tie gives the claimed shift.
\end{proof}

\begin{example}[Three prescribed populations]\label{ex:three}
At $(p,q/2,q/2)$, $p=2/9$, $q=7/9$, take unit score
\[
 F=c(-\sqrt{q/p},\sqrt{p/q},\sqrt{p/q})
 +\epsilon(0,1/\sqrt q,-1/\sqrt q),\qquad
 \epsilon=1/100,\quad c=\sqrt{1-\epsilon^2}.
\]
Use the great circle $\sqrt{p_i^0(s)}=\sqrt{p_i^0(0)}(\cos(s/2)+F_i\sin(s/2))$ with short fixed distances on both sides. For spans two and three substitution gives negative scores exactly at one rare label. At $\epsilon=0$ the largest score for $r\ge4$ is $77420/59049$ at 5. Indeed $4,5,6,7$ give $H_r$ with values $8176/6561,77420/59049,2744/2187,5311012/4782969$ respectively. Span 8 has edges $(0,3)$. At $n=r-1\ge8$ we have $i\ge1$ and $j\le n/2$ since $2n/9+(1+\sqrt{n+1})/2<n/2$. Both exclusions give $C_r<T/(1-p/2)$ with $T=1103/1000$. Pair orthogonality and unit-score inner product $c$ bound the score change by $2\epsilon\sqrt{r/(r-1)}$ for all $r\ge4$. Both leaders give $(112/81)c^2$, hence have a strict gap. Along the arc write $p=p_1^0(s)$, $c(s)=-p'/\sqrt{pq}$. Conditioning on rare versus common makes leader rewards $8pq c(s)^2$ and $6pq(2-3p)c(s)^2$. Thus $A=9(pq)^{3/2}c^3$. For $D=W_3/2-W_2$, summing its product covariance at lag zero and twice lags one and two, then subtracting $\Cov(D,\#\text{rare})^2/(pq)$ on the three sites gives $\sigma^2=9016/59049$. The other one-site contrast is orthogonal. The common-label ratio changes, although the winning signs factor through the binary partition.
\end{example}

\section{What slow driving costs}\label{s:bath}
We now specify dynamics. The common relaxation time in \cite[(3)--(5)]{rol} and the inverse-generator tensor in \cite[(14)--(15)]{sp} lead to different predictions when relaxation depends on the control. Work in finite dimension. On observables centered at $\rho=e^G/Z$ put
\[
 (u,v)_K=\Tr\sqrt\rho\,u^*\sqrt\rho\,v,\quad
 T v=\sqrt\rho\,v\rho^{-1/2},\quad F=f(T),\qquad
 f(z)=\tfrac12\int_{-1}^1 z^\nu\,d\nu .
\]
Here the subscript denotes the KMS product. $T$ is positive self-adjoint in it, $F\ge I$, and inserting $F$ gives BKM. Let $-A$ generate a primitive unital quantum Markov semigroup stationary for $\rho$, self-adjoint in this product. Then $A$ is positive definite on centered observables. For centered log velocity $x$ and centered version $s$ of fixed Hermitian $S$ set
\[
 b=(x,Fx)_K,\quad z=\Re(A^{-1}x,Fx)_K,\quad
 D=(s,As)_K,\quad U=\tfrac18\Tr\rho[S,[-G,S]] .
\]
\begin{theorem}\label{t:bath}
Without modular covariance one has
\begin{align}
 z&\ge (2/\pi)(x,A^{-1}x)_K,\label{eq:inverse}\\
 |\partial\langle S\rangle|&\le\sqrt{\pi Dz/2}+\sqrt{Ub},\label{eq:current}\\
 \Delta_n=\frac{|\langle S\rangle_1-\langle S\rangle_0|}n
 &\le\sqrt{\tfrac\pi2\sup D/n}\ L_{\rm bath,n}+\sqrt{\sup U/n}\ L_{\rm eq,n},\label{eq:bath}
\end{align}
where the lengths integrate $\sqrt{z/n}$ and $\sqrt{b/n}$ respectively and suprema run over the path.
\end{theorem}
\begin{proof}
In the norm from $(u,v)_A=(u,Av)_K$, $T$ is accretive (compare \cite[Theorem 5.6]{vw}). Indeed Schwarz for $P_t=e^{-tA}$ gives
$(P_t y,T P_t y)_K=\Tr\rho(P_t y)(P_t y)^*\le\Tr\rho yy^*$.
Differentiate at zero to get $\Re(Ay,Ty)_K\ge0$. Thus $C=(T-I)(T+I)^{-1}$ is a contraction in the $A$ norm with spectrum strictly in the disc. For $z=e^{a+ib}$, $|b|<\pi/2$,
$\Re f(z)=\int_0^1\cosh(as)\cos(bs)\,ds\ge2/\pi$.
Apply the positive-real-part property of $g(w)=f((1+w)/(1-w))-2/\pi$ to $C$. Indeed for $g(rw)$, $r<1$, the analytic Poisson formula integrates $(1+e^{-it}w)/(1-e^{-it}w)$ against $\Re g(re^{it})dt/(2\pi)$ up to an imaginary constant. Each integrand at $C$ has nonnegative real part by contraction. Use diagonalizability and let $r\uparrow1$. Hence $\Re(Ay,Fy)_K\ge(2/\pi)(Ay,y)_K$. Take $y=A^{-1}x$ and use self-adjointness of $F$.

Duhamel gives $\rho'=\sqrt\rho(Fx)\sqrt\rho$. Split $(s,Fx)_K$ into the identity and $F-I$ terms. Use inverse Cauchy--Schwarz and \eqref{eq:inverse} on the first, positivity on the second. In an eigenbasis $(s,(F-I)s)_K\le\Var_\rho S-(s,s)_K\le U$ by $4(\sqrt p-\sqrt q)^2\le(p-q)\log(p/q)$. This gives \eqref{eq:current} and integration gives \eqref{eq:bath}. When $[x,\rho]=0$, $Fx=x$ and direct Cauchy--Schwarz gives $\sqrt{Dz}$ alone.
\end{proof}

The exact complete-jump range in the transverse-field Ising model \cite[Theorem 1]{jump} concerns supports of Lindblad operators. To bound $D$ we need a quantitative estimate on the action of individual generator terms.

For a fixed local Hermitian contraction $c$ on $\ell$ sites take $S=\sum c_i$ over complete translates. Assume one generator term $\mathcal L_j$ per site with bounded multiplicity absorbed into $B_m$, each KMS symmetric and annihilating identity, and
$\|\mathcal L_j c_i\|\le B_m(1+|i-j|/R_m)^{-5}$, $R_m\ge\ell$.
By symmetry each pair contribution to $D$ is bounded by the smaller of its two tails, with $O(1+r)$ pairs at maximum distance $r$ from $j$. Thus $D/n\le C B_mR_m^2$ (compare \cite[Lemma 4.2]{ars}). Counting nested overlaps gives $U/n\le C J(m+\ell)^2$ for range $m$ and density norm $\le J$. With fixed path and range, $\Delta_n\to\Delta$ and $L_{\rm eq,n}\to L$ by Section~\ref{s:labels}. Consequently
\[
 \liminf_n L_{\rm bath,n}^2\ge
 \frac{(\Delta-C\sqrt J(m+\ell)L)_+^2}{C B_m R_m^2}.
\]
For exponentially short static paths with a fixed separating test, polynomial activity and locality scales still give an inverse polynomial obstruction. At a point maximizing probe susceptibility, which is at least $(\Delta/L)^2$ by \eqref{eq:dual}, Rayleigh and $(s,s)_K\ge g_G(S,S)-U$ give also
$\limsup_n\operatorname{gap} A_n\le C B_mR_m^2/((\Delta/L)^2-CJ(m+\ell)^2)$
when the denominator is positive. Here $\Delta$ is the absolute change of the limiting expectation of the chosen local $c$, which can be taken to be the trace-norm separator of \eqref{eq:trace}. These bounds use a specified decomposition with its rates included once. A gap bound alone gives no lower bound on the component of the drive exciting a slow mode. Inequality \eqref{eq:bath} addresses the drive directly.

\paragraph{A bath with these tails.}
Following the Gaussian filter construction of \cite[Section 3, (3.3)--(3.7), Proposition 20]{dll}, take a spanning Hermitian norm-one seed basis $M$ at every site. Average each term over $u$ uniform on $[-1,1]$. In a $G$ eigenbasis put
\[\begin{gathered}
 f_u(w)=e^{-w^2/8+w/4+iuw},\quad V_{ij}=f_u(g_i-g_j)M_{ij},\\
 D_0=(1+T)^{-1}(V^*V),\quad
 \mathcal L_{M,u}Y=V^*YV-D_0Y-YD_0^* .
\end{gathered}\]
Then $V=TV^*$, $D_0^*=TD_0$ and $D_0+D_0^*=V^*V$ give KMS symmetry by cyclicity and unital Lindblad form including the skew drift. For fixed $Y$ in the generator kernel take stationary expectation of $\mathcal L(Y^*Y)-\mathcal L(Y^*)Y-Y^*\mathcal L(Y)$. The averaged commutator squares vanish, so faithfulness and continuity give commutation with all $V$. Independence of the finitely many distinct frequency exponentials in $u$ gives commutation with all seed components. Only scalars remain. This proves primitivity. For instance the one-qubit seeds $I,Z,X,(X+Y)/\sqrt2$ at log gap $g_1-g_2=1$ give coefficient $(1+i)e^{-1/4}\sin(2)/2$ from $e_{12}$ to $e_{21}$ after averaging. Indeed the two transverse seeds contribute $1$ and $i$ times the same filter factor, and their drift matrices are diagonal. This mixes two distinct $T$ eigenvalues. Both $f_u$ and the two-frequency multiplier $\overline{f_u(-v)}f_u(w)/(1+e^{(v+w)/2})$ for $D_0$ are uniformly Schwartz. Fourier inversion represents the terms by time-evolved seeds and their products. Block $m$ sites. At $h$ blocks the Duhamel estimate in Appendix~\ref{a:window} before time integration gives error $C\min(1,e^{C(1+mJ)|t|-h})$ since bonds cost at most $mJ$. Split time at $h/[2C(1+mJ)]$. Truncating both matrices with the same restricted log preserves unitality, so the restricted term vanishes on disjoint probes. Fourier tails thus give $B_m=O_d(1)$, $R_m=C(\ell+m(1+mJ))$.

\paragraph{Order of limits.}
For a continuous piecewise $C^2$ Gibbs schedule and piecewise $C^1$ primitive generators with smooth one-sided extensions and strict decay on both sides of joins, start in equilibrium. We assume the stated stationarity and KMS symmetry throughout, using one-sided data at any join. Use schedule variable $u\in[0,1]$, duration $\tau$, and $M_u=\mathcal L_{u,*}$ restricted to traceless matrices. Subtract $\rho+\eta/\tau$, $\eta=M_u^{-1}\rho'$, from the solution of $\sigma'=\tau\mathcal L_{u,*}\sigma$. The residual solves the homogeneous fast equation with forcing $-\eta'/\tau$, initial and corner errors $O(\tau^{-1})$. The propagator costs $Ce^{-c\tau(u-v)}$ for large $\tau$. Indeed the positive matrix $\int_0^\infty e^{tM^*}e^{tM}dt$ solves the Lyapunov equation with right side $-I$, is $C^1$ on each piece by invertibility, and uniformly equivalent to identity by compactness. Differentiate the moving squared norm and multiply the finitely many join factors. Integrated residual is $O(\tau^{-2})$. By duality $-\Tr\eta x=z$, hence dimensionless excess work $-\int\Tr(\sigma-\rho)G'\,du$ is $\tau^{-1}\int z\,du+O(\tau^{-2})$. The coefficient per site is at least $L_{\rm bath,n}^2$. Take the slow limit first at fixed volume and range, then volume, then vary range. There is no uniform remainder or finite-duration saving asserted.

Two qubit checks delimit the comparison. A unit reset to the Gibbs state with log gap $2a$, $S=x=X$ transverse, gives squared derivative divided by $Dz$ equal to $\sinh(a)/a$, unbounded if the correction is dropped. A tracial unit reset with a Hamiltonian rotation of frequency $\omega$ gives $F=I$, real Dirichlet cost one and $z=1/(1+\omega^2)$ for the same tangent. It preserves the state but lacks the requisite symmetry.

\subsection{A fixed classical bath with the same controls}
For comparison with graph friction for regular slow protocols see Sawchuk and Sivak \cite[(13)--(16)]{ss}. Here an entropy argument also allows paths depending on the duration. Use strongly absolutely continuous diagonal controls in Theorem~\ref{t:ceiling}, with exact endpoint logs $-BZ,+BZ$ and no other endpoint slots. Its improving polygons satisfy these conditions. At fixed small $B$ the static squared length improves on the field-only value $4\arcsin^2(\tanh B)=4B^2+O(B^4)$.

Fix a different objective on precisely these controls. At rate one per site redraw just that site from its instantaneous Gibbs conditional given the exterior. Start in the initial product. With the excess work convention above including the terminal relative entropy, or with exact final product imposed,
\begin{equation}\label{eq:refresh}
 \lim_{\tau\to\infty}\inf \tau W_{\rm excess}/n=4\arcsin^2(\tanh B)
\end{equation}
for each finite $n$. Here the infimum is over schedules, with the bath fixed.

Indeed in physical time write $P$ for the law, $\pi$ for the current equilibrium and $\mathcal J(p,q)=D(p\Vert q)+D(q\Vert p)$. Differentiating $D(P\Vert\pi)$ gives work as the terminal divergence plus the integral of $\dot P\cdot\log(\pi/P)$. Each write leaves its exterior unchanged, so its entropy production is the actual exterior average of $\mathcal J$ of the two conditionals. The average target conditional at site $i$ is $P_i+\dot P_i$. Joint convexity, averaging over sites and the product target entropy bound give, with $z$ the average marginal and $Q$ its target,
\[
 W_{\rm excess}/n\ge\int_0^\tau\mathcal J(z,z+\dot z)\,dt+D(z(\tau)\Vert Q).
\]
Rescale to $s=t/\tau$. Bounded rescaled work bounds $z'$ in $L^2$ by Pinsker and forces the correct terminal limit. Extract uniform and weak derivative limits. For bounded vector tests $f$, the entropy variational inequality at $f/\tau$ bounds $\tau^2D(z+z'/\tau\Vert z)$ below by
$z'\cdot f-\sum z_i f_i^2/2+O_f(1/\tau)$
using $\log u\le u-1$. In the reverse term test $-f/\tau$, replacing the weights by $z+z'/\tau$ with the same integrated limit. Optimize by truncation to get $\int\sum(z_i')^2/z_i$ with the lower semicontinuous convention at zero. In mean $m$ this is $\int(m')^2/(1-m^2)$, bounded below by the squared arcsine difference by clipping inside the interval and passing to the limit.

Conversely take a smooth interior product marginal path $z(s)$ with zero endpoint slopes and Fisher energy arbitrarily close to the constant-speed value, by easing at both ends. Set the instantaneous Gibbs marginal to $z+z'/\tau$, feasible by the free field for large $\tau$. Independent refreshes track the prescribed product exactly by the forward equation. Taylor expansion gives \eqref{eq:refresh}. This is a slow coefficient for a specified classical rule. No conclusion for finite-duration quantum preparation follows.

\section{Growing memory and stationary variations}\label{s:memory}
Use a finite full shift with at least two symbols or the reduced-letter shift of a free group of rank at least two, requiring inversion-invariant laws throughout in the latter. Positive rows assign positive probabilities on every legal extension. Use the Fisher rate $v^2=\sum\pi[wa](\partial\log p(a|w))^2$ for order $m$ and its version divided by conditional entropy. These are the stationary edge coordinates of \cite[Section 4, (10), Theorem 7, (21)]{nag}. The pressure identification follows by twice differentiating the normalized row identity. Indeed the first and second row derivatives give conditional means zero for the score and minus the mean square score for the log acceleration. Pressure of the normalized kernel is identically zero, so its Hessian on the velocity is the negative stationary mean of this acceleration. Compare the transfer calculus of \cite[Theorems D and 5.1]{gklm}. For the distinction between the two metrics see \cite[Definition 2.5]{kao}.

\begin{theorem}\label{t:memory}
For distinct fixed positive finite-order endpoints $P,Q$, let $a(P)$ be the largest cycle mean of negative log transition probability and $a_*=\min(a(P),a(Q))$. For either length over piecewise $C^1$ paths of order at most $m$, for large $m$,
\[
 c m^{-1}e^{-ma_*/2}\le d_m\le C m^2 e^{-ma_*/2}.
\]
For the full shift on $k$ letters, if both endpoints and every path row obey the same transition floor $0<\alpha<1/k$, $q=1-(k-1)\alpha$, the constrained distances still tend to zero but
$\limsup -m^{-1}\log d_m^{(\alpha)}\le(a_*+\log q)/2$.
\end{theorem}
\begin{proof}
Cycle deletion bounds every $m$-step cost by $ma(P)+O(1)$, and repeating a maximizing orbit achieves this up to bounded error. Use the supremum norm over legal log rows on the common $m$-context graph. Until first exit from the $1/m$ log-row ball about $P$, all edge masses are $\ge ce^{-ma(P)}$ by multiplying transition probabilities from any past. In the reduced shift insert one compatible bridging letter first and use stationarity. Integrate the exiting coordinate with this weight and reverse at $Q$. Entropy is bounded above.

Given stationary laws $U,V$, take rows $M[wa]/M[w]$ of the mixture $M=(1-t)U+tV$. Stationarity realizes its $m$ and $m+1$ marginals. Longer cylinders are products of the latter divided by intervening $m$-marginals, preserving inversion. Conditioning makes score increments orthogonal, hence squared speed is $I_{m+1}-I_m$ with $I_j=\sum(V-U)^2/M$ on $j$-words. These increase to a limit bounded by $1/[t(1-t)]$ by conditioning the coin score. This proves collapse even under the floor by dominated convergence, since mixture rows retain it. In fact Minkowski gives $\sum_m L_m^2\le\pi^2$ for these unscaled paths. The residual from the coin information at $m$ equals $\sum UV/M$ divided by $t(1-t)$. If the support of $V$ at length $m$ has $U$-mass $u$, the numerator is $\le\min(1,u/t)$ by concavity of $xy/((1-t)x+ty)$ and the support bound. Splitting at $u$ and $1/2$ gives unscaled length $O(\sqrt u(1+|\log u|))$. Disjoint supports give zero middle speed.

For each endpoint take $L=m+O(1)$ a multiple of the maximizing period. Use two length-$L$ loops at the same letter, one periodic and one replacing a fixed final stretch by another legal path of equal length with the same ends, possible by primitivity and positive entropy. Concatenate independent fair loops, randomize the offset uniformly and include the inverse with equal weight when required. Entropy rate is $\log2/L$ by recovering full choices given offset and orientation. Each $m$-window meets at most two loops and differs from its periodic phase in boundedly many sites. Only boundedly many fixed-memory costs change. Hence $O(m)$ possible words have total endpoint mass $u\le C m e^{-ma(P)}$. Inversion preserves the costs. Use one common auxiliary if the maximizing orbits agree up to inversion. Otherwise the finite set of phase pairs has positive minimum mismatch density, giving disjoint supports eventually. Smooth both auxiliaries with a common positive symmetric stationary law and let smoothing vanish at fixed $m$. The three mixture paths join exactly. Conditional entropy by concavity dominates the component rate average, hence is $\ge c/m$. At common zeros the Fisher summands vanish in the limit by bounding by a $t$-dependent multiple of the two masses. The majorant $C\sqrt m/\sqrt{t(1-t)}$ proves convergence of lengths. This yields the upper estimate.

For the floor bound at a chain $R$ with context transition $T$ and stationary vector $\pi$, put $f=\|R_{\rm row}-P_{\rm row}\|_2^2$, $V=\pi f$, $E=\{f>m^{-4}\}$. From common initial past $\pi$, relative entropy of the next $m$ steps of $R$ against $P$ is $\le CmV$ by the floor. Testing the entropy inequality on $-\1_E$ gives $(1-e^{-1})P(E)\le\pi(E)+CmV$ for the terminal context. Thus $|E|\le Cm^4e^{ma(P)}V$. Until $V=m^{-8}e^{-m(a(P)+\log q)}$, the probability of $E$ after any $j\ge m$ steps from any past is $\le |E|q^m=O(m^{-4})$. Starting at time $m$ couple the next $2m$ steps with the fixed primitive $P$ chain. Failure costs $O(m^{-1})$ by the union bound and $O(m^{-2})$ row error off $E$. Its last $m$ symbols forget the start uniformly by fixed-memory mixing. Thus $T^{3m}$ contracts total variation by a factor at most $1/2$ for large $m$.

Differentiate stationarity. In $\pi' f=\sum_{j\ge0}\pi\dot T T^j(f-V)$ the oscillations decrease geometrically per $3m$ steps and stationary mean absolute values are $\le2V$. Therefore the $L^2(\pi)$ norms sum to $O(m\sqrt V)$ by interpolation. Edge Cauchy--Schwarz, including the direct row derivative, gives $|\dot V|\le Cm v\sqrt V$. The threshold tends to zero since $a(P)\ge\log k$ by counting words, and $Q$ exceeds it eventually. Integrate to it and reverse at $Q$.
\end{proof}

For the reduced shift this gives actual metric paths. Take a common $H$ dominating row costs along each compact path. For a reduced word of length $n$ set
\[
 R(w)=H\min(n,m)+\sum_{i=m+1}^n-\log p(w_i|w_{i-m:i-1}),\qquad
 d(w)=\tfrac12(R(w)+R(w^{-1})).
\]
Extension at either end is monotone, and at a reduced join new costs replace initial charges of at least their size. Trim cancellations first for the triangle inequality. Positivity gives bilipschitz bounds. Cut loss is $O(mH)$. The chain rule and inversion give bounded difference from $-\log\pi[w]$ with bounded derivatives at fixed $m$, so growth is one and normalized squared speed is $v^2/h_\pi$ for entropy rate $h_\pi$. On a tree quartet with central segment longer than $2m+2$, no crossing window sees both ends and the two long sums agree. This gives strong hyperbolicity by the criterion in Section~\ref{s:group}. The lower rate above concerns paths staying in the specified memory family.

\subsection{A finite-lag variation}
\begin{theorem}\label{t:holder}
On the full manifold of normalized H\"older log kernels of a mixing one-sided finite-type shift, every energy-stationary strong $W^{1,2}_{\rm loc}$ curve is constant. This holds also after division by positive entropy.
\end{theorem}
\begin{proof}
Fix the H\"older exponent and write $U=L_A$ for the transfer operator, $U1=1$, $\mu U=\mu$, $T$ for the shift, $v=\dot A$. Use the H\"older spectral gap, analytic normalization $\Pi$ and response of \cite[Theorems A--D, 4.2 and 5.1]{gklm}. In particular $Uv=0$, $E=\int\mu(v^2)\,dt$, and
$H_F=(I-U)^{-1}(F-\mu F)$ on centered functions gives $D\mu[\eta](F)=\mu(\eta H_F)$ for $U\eta=0$ by differentiating invariance. The inverse varies regularly by using $I-U+1\otimes\mu$ on the whole space. Fix H\"older $f$, put $M=\mu f$ and $w=H_f-(UH_f)\circ T$. Then $Uw=0$, $\mu(vw)=M'$, and $w,M$ are locally $W^{1,2}$. For a nonnegative smooth interior cutoff $\psi$ take
\[
 \eta_j=\psi w(f\circ T^j-M),\qquad A_s=A+\log(1+s\eta_j),\qquad j\ge1 .
\]
The future factor pulls through $U$, hence $U\eta_j=0$. For each fixed $j$ this gives positive exactly normalized kernels of the required regularity with fixed endpoints. Differentiating at fixed $j$ gives
\[
 \delta E_j=\int\{\mu(\eta_j H_{v^2})+2\mu(v\dot\eta_j)\}\,dt
 \longrightarrow -2\int\psi(M')^2\,dt .
\]
Indeed all terms with the centered future factor vanish by mixing applied to the unshifted factor. Sup norms of $\eta_j,\dot\eta_j$ are bounded by $C,C(1+\|v\|_{\rm Hol})$, while $\|H_{v^2}\|_{\rm Hol}\le C\|v\|_{\rm Hol}^2$ on the compact time interval. This justifies domination without uniform spatial H\"older bounds in $j$. The variation of $-\mu A$ is $-\mu\eta_j-\mu(\eta_j H_A)\to0$, so entropy division weights the limiting square by its reciprocal. Distinct measures are separated by a cylinder, and equal measures determine equal normalized continuous kernels by full support and conditioning. Some finite lag gives a strictly negative variation for any nonconstant curve.
\end{proof}

Here smoothness and the variation class matter. For a fixed lag the derivative in the H\"older norm can be large, but the allowed interval in the perturbation parameter may shrink with that lag. No assertion follows for stationarity tested only in a fixed memory family.

This conflicts with the smooth geodesic conclusions in the binary application of Lopes and Ruggiero \cite[Theorems 1.2, 3.11 and Lemma 3.6]{lr}, for the stated variance metric with all H\"older tangents. A smooth geodesic for a metric-compatible torsion-free connection is stationary by integration by parts. There is also a direct initial-value test. At $A=-\log2$ use independent fair signs $X_i$. The functions $X_0\prod_{j\in F}X_j$ for finite future $F$ give the required bounded orthonormal basis in the Hilbert completion of $\ker U$ by cylinder density. In the chart $u\mapsto\Pi(A+u)$ on this kernel the metric is the pressure Hessian on constant coordinate directions because normalization adds only coboundaries and constants. For $e=X_0$, $z_j=X_0 X_j$,
$DP_{A+te}(z_j)=\tanh^2 t$, so $D^3P_A(e,e,z_j)=2$. The Euler equation for a smooth geodesic launched at $e$ would require $g_A(u''(0),z_j)=-1$ at every lag, violating Bessel. The product $e z_j=X_j$ leaves the tangent kernel. In particular a tangent differentiation rule applied to this product in the calculation of \cite[Lemma 3.5]{lr} misses a measure derivative of one. More precisely, the computation on p.~14 replaces the contribution from differentiating the measure by the integral against the tangent score. For the product $e z_j$ that integral in direction $e$ is zero, while the measure derivative of $X_j$ is one since its mean is $\tanh t$. We interpret the basis hypothesis of Theorem~1.2 in the Hilbert completion, as in the binary application there. Theorem~3.11 states the connecting assertion without this hypothesis. Our comparison concerns the indicated preprint version. The compactness argument in its Section 3.6 controls a fixed regularity family. The following approximation allows that family to change.

For a common positive spatial H\"older bound on logs the closure is compact in a smaller exponent, so the resolvent there is uniformly bounded. Then $|M'|\le\|H_f\|_\infty\sqrt{\mu(v^2)}$ separates fixed endpoints. Without such a bound even H\"older endpoints on the full shift have zero infimal length. Their cylinder conditional averages approximate their kernels exponentially in sup norm with a common positive floor. Straight kernel interpolation costs that order by the row formula, and mixture paths between the approximants have lengths tending to zero by the coin argument applied to the original marginals. For analytic time competitors stop at joins and approximate the $C^1$ kernel path by Bernstein polynomials in time. They preserve endpoints, positivity and normalization and converge with first derivative in the fixed H\"older space by the first-difference formula. Taking logs preserves length convergence.

\section{Pressure in the defect norm}\label{s:defect}
For a primitive finite directed graph take legal words in its edge shift. A real score $F$ has norm
\[
 \|F\|_*=\max_{\text{letters}}|F|+B_F,\qquad
 B_F=\sup_{uv\ {\rm legal}}|F(uv)-F(u)-F(v)|.
\]
Put $F(\varnothing)=0$. This is a Banach space by coordinatewise limits. Write $Z_n=\sum_{|w|=n}e^{F(w)}$, $P(F)=\lim n^{-1}\log Z_n$. A positive quasi-Bernoulli reference on the full alphabet is incorporated by adding its log cylinder score.

\begin{theorem}\label{t:defect}
$P$ is Fr\'echet $C^2$ in this norm. For the stationary Gibbs law $\mu_F$,
\[
 DP_F(f)=\lambda_F(f)=\lim_n n^{-1}\E_F f_n,\qquad
 D^2P_F(f,g)=Q_F(f,g)=\lim_n n^{-1}\Cov_F(f_n,g_n).
\]
Here subscripts $n$ denote evaluation on the initial word. The covariance limit is in operator norm uniformly on compact sets of bases. The kernel consists exactly of $f(w)=a|w|+O(1)$. Pressure descends to the quotient by bounded scores.
\end{theorem}

For almost-additive cylinder potentials on a full shift the first derivatives already follow from Barral and Feng \cite[Theorems 1.2--1.3]{baf}, taking an identity factor and weights $(1,0)$. The logarithmic defect gives almost additivity and cylinder oscillation is zero. Gladden and Astra 6.3 \cite[Theorem A, p.~2]{base} established pointwise scalar curvature on the full alphabet, including its variance interpretation. We use the finite comparison of \cite[Theorem 2.1, p.~5 and Section 3]{join} and the amplification argument of \cite[Section 5.2, p.~12]{base}. See also \cite[Theorem 2.1]{arrays} for finite stationary rows. The uniform separation in \cite[(8), p.~3]{branch} is a hypothesis for varying laws. We derive it below for compact families of tilted potentials. The distinction from a pointwise derivative is important for paths in a quotient. In particular, forbidden adjacent pairs prevent direct use of a lower adjacent product bound. We give details of the comparison to specify which constants are uniform.

\paragraph{A full-shift reduction for scalar curvature.}
Choose a bridge length $b$ for which every vertex pair $u,v$ has $m_{uv}>0$ paths of length $b$. Let $T$ be a common multiple of those counts. On the full alphabet $(u,i)$ with $1\le i\le T$, let adjacent letters $(u,i),(v,j)$ prescribe the bridge indexed by $i$ modulo $m_{uv}$. On $k+1$ letters set $\widetilde F$ equal to $F$ of the concatenated path plus $\sum\log(m_{uv}/T)$ over its bridges. A join adds one bridge and two old cut errors, so this has bounded defect, with a bounded linear lift of directions. Each length-$bk$ path occurs $T\prod(T/m_{uv})$ times including the last unused tag. Hence
\[
 Z_{k+1}(\widetilde F)=T Z_{bk}(F),\qquad P_{\rm full}(\widetilde F)=bP(F).
\]
With the full-shift Gibbs law of $\widetilde F$ as reference, cylinder comparison identifies lifted log moment rates with pressure differences. Thus \cite[Theorem A]{base} already gives pointwise second line derivatives on the graph. A linear-plus-bounded criterion transfers back by bounded end extensions to multiples of $b$. The direct proof below identifies the covariance under the original graph law and gives continuity in bilinear norm.

\begin{proof}
Fix $b\ge1$ vacant letters sufficient to link any two words. Splitting and linking give
$Z_{m+n}\lesssim Z_m Z_n\lesssim Z_{m+n+b}\lesssim Z_{m+n}Z_b$
with log losses $O(1+\|F\|_*)$ on this fixed graph. Iteration gives $\log Z_n=nP+O(1+\|F\|_*)$. In a long weighted word split on both sides of a prescribed word, reserving $b$ exterior letters per link for the lower estimate. Shift averaging yields a stationary law with
\begin{equation}\label{eq:gibbs}
 |\log\mu_F[w]-F(w)+|w|P|\le C(1+\|F\|_*).
\end{equation}
The same estimates give upper adjacent and two-sided gap-$b$ comparison to product within $K\le e^{C(1+\|F\|_*)}$, also for arbitrary stretch events by summing. Larger gaps follow by marginalization. Approximate complementary invariant events by cylinders and separate them to get ergodicity, also for the independent square. Comparable ergodic Gibbs laws coincide, and subsequences give cylinder continuity. Bounded changes preserve the law.

\paragraph{Uniform separation on compact sets.}
Let $D_F(g)$ be the optimal symmetric product factor across gaps $\ge g$. The pointwise limit $D_F(g)\to1$ also follows from Bradley \cite[Theorem 4.1(2)]{brad}. On the stationary two-sided extension the finite-block comparisons pass to half-lines by approximation, giving a finite upper and a strictly positive lower ratio at separation $b+1$. For a direct proof, at exact gap $b$ take the infimum $m>0$ and supremum $M<\infty$ of joint-to-product event ratios. Place a fixed inner pair $I,J$ at gap $b$ in all positions of a long gap between arbitrary $U,V$ of positive marginal mass. Average the joint probability divided by $\mu U\mu V$. This gives the outer ratio times $\mu(I,J)+o(1)$ uniformly, since the gap law conditional on both exteriors is dominated by $K^3$ times its stationary law by two upper cuts and a lower comparison. Use the mean ergodic theorem in the gap. Split across the inner gap instead. The corresponding average of products divided by $\mu U\mu V$ tends uniformly to $\mu I\mu J$ by mean ergodicity on independent gaps conditioned on one exterior each, with domination $K^2$. The two averages compare within $[m,M]$. Taking inner ratios near $M$ for the upper and $m$ for the lower bound forces $D_F(g)\downarrow1$.

Reweight one long $\mu_F$ window by $e^{H(w)}$. A left-end subsequential limit has prefix laws dominated by a fixed multiple of $\mu_{F+H}$ by the Gibbs and one-link bounds. Shift this limit inward. Mixing and cylinder approximation of its bounded density yield $\mu_{F+H}$ locally. Diagonalization gives individual reweighted windows converging locally with both margins growing. Delete a gap of $g\ge b$ sites from $H$ at log cost $2B_H+g\|H\|_*$. Apply $D_F(g)$ to the two weighted exteriors. In the cross ratio for $(U,V),(1,1),(U,1),(1,V)$ the separate integrals cancel. Passing to the limit,
\[
 \log D_{F+H}(g)\le4\{\log D_F(g)+(2+g)\|H\|_*\}.
\]
Choose $g$ before choosing the neighborhood, then take a finite cover on a compact set. This does not assert uniform mixing on an entire norm ball.

\paragraph{Finite comparison.}
For a centered stationary row of real variables of variance $V$ with two-sided adjacent factor $c$ for entire stretches, the variance of a sum of $k$ lies between $kV L(c)$ and $kV U(c)$, where
\[
 L(c)=\max(0,(2/c-c)c^{-4}),\qquad U(c)=(2c-1/c)c^4 .
\]
Here is the counting argument of \cite[Section 2]{join} with the weaker lower constant sufficient here. Write $M,R$ for the maxima of the forward partial sums and of the reversed negated walk, including zero. Their running rises $\alpha_i,\beta_i$ have equal means $a_i$ by stationarity and centering. Put $D=\E\sum(\alpha_i^2+\beta_i^2)$ and $T=\sum_{i,j\ge1,\ i+j\le k}a_i a_j$. Rank vertices by height then index. Delete in increasing rank those having higher ranks on both sides. At deletion the nearest higher vertices are adjacent since all intervening lower ones were enclosed. Squared edge energy drops by twice the product of the two height differences. Survivors are weak forward and strict reverse records meeting at the last maximum. Their expected energy is $D$.

Let $h_u,g_v$ be expected first ascent heights times the indicators of first ascent at $u,v$, weak forward and strict dual. Each cut with these durations has $k-u-v+1$ placements. Hence $kV-D$ compares within $c$ to $2\sum_{u+v\le k}(k-u-v+1)h_u g_v$. If $A_i,B_j$ are terminal record probabilities in these conventions, including one at zero, $\sum_{i+j=l}A_iB_j$ compares to one within $c$ by partitioning at the last maximum. Splitting at the preceding record gives $a_i$ within $c$ of $\sum_{p<i} A_p h_{i-p}$ and likewise for the dual. Summing the convolution over residual lengths $0,\ldots,k-u-v$ recovers exactly the placement count. Thus $kV-D$ compares to $2T$ within $c^4$. Positive rises restart subsequent rises and opposite positive rises require disjoint stretches. Therefore $\E(M^2+R^2)-D$ and $\E MR$ compare to $4T,T$ respectively within $c$. For example on $\{\alpha_i>0\}$ the rise at $i+j$ is the $j$th rise of a walk restarted at $i$, and $\alpha_i\beta_j>0$ requires $i+j\le k$ by the position of the maximum. Consequently $\E(M-R)^2-D$ lies between $(4/c-2c)T$ and $(4c-2/c)T$. Use the comparison for $kV-D$ when the respective coefficient is positive, and nonnegativity of variance otherwise.

\paragraph{From rows to the bilinear form.}
Work uniformly for $\|f\|_*\le1$ and bases in a compact set. Color adjacent disjoint blocks modulo $b+1$. The upper row estimate gives $L^2$ norm of a sum of $k$ identical centered block functions at most $C\sqrt k$ times its single-block norm. Pair $k$ blocks of length $p$ successively by doubling. At level $j$ centered join errors are functions on disjoint blocks with standard deviation $\le B_f$, costing $O(B_f\sqrt{k/2^j})$. Remaining binary joins cost $O(B_f\log(2k))$. Thus centered $f_{kp}$ differs from the sum of centered $f_p$ by $O(B_f\sqrt k)$ in $L^2$, giving $V_n=\Var f_n=O(n)$ at $p=1$.

Put $p=l+g$, $l,g\ge b$, discarding the last $g$ letters per block at centered cost $O((1+\sqrt g)\sqrt k)$ including joins. The retained row has factor $D_F(g)$ across whole stretches. Thus with $\eta(c)=\max(\sqrt{U(c)}-1,1-\sqrt{L(c)})$,
\[
 \left|\sqrt{V_{kp}/(kp)}-\sqrt{V_l/p}\right|
 \le\eta(D_F(g))\sqrt{V_l/p}+C(1+\sqrt g)/\sqrt p .
\]
A final fragment costs $O(1+\sqrt p)$ before normalization. Take $g=\lfloor\sqrt l\rfloor$ and then $l$ large for the uniform Cauchy criterion. Polarization gives operator convergence. Finite-length forms are continuous finite rank, so $Q$ is compact as an operator to the dual and continuous in the base by applying compact uniformity on convergent sequences. Iterating expectations gives $|\E f_n-n\lambda(f)|\le B_f$ and dual continuity.

If $Q(f,f)=0$, fix $g$ making $\eta<1/2$, let $k\to\infty$ and multiply by $\sqrt p$. Thus $X_n=f_n-n\lambda(f)$ has uniformly bounded second moment. For a fixed legal $w$, average $\E(X_n\mid w\text{ at }i)$ over all positions. By the $L^2$ ergodic theorem for word frequency this is $\E X_n+o_w(1)$. The adjacent exterior centered scores have bounded conditional absolute first moments independently of $w$ by upper comparison. Split twice and take $n\to\infty$ first to bound $|f(w)-|w|\lambda(f)|$ uniformly. The converse follows by dividing variance by $n$. Bounded scores form a closed subspace since on each cycle the homogenization $\lim_j f(w^j)/j$ is continuous and within $B_f$ of $f(w)$ by iteration. Vanishing on all cycles suffices by closing with a bounded connector.

\paragraph{Differentiation.}
For fixed unit $f$, $\E X_n^2=O(n)$. At a first crossing of $H\sqrt n$ in absolute value, the conditional second moment of the fresh remaining score is $O(n)$ by upper comparison. For large $H$ at least half retain half the threshold at the end, allowing a bounded join. Terminal Chebyshev thus bounds crossing probability by $O(H^{-2})$. Restart with fresh pieces, choosing $H$ so the conditional chance of another crossing is below $1/2$ by the same comparison. Overshoots and joins are bounded. This gives an exponential tail on scale $\sqrt n$. Any larger fixed exponential moment follows by splitting into a fixed sufficiently large number of nearly equal pieces, paying a fixed product factor and bounded joins.

Retain $k$ nearly equal pieces separated by $\lfloor\sqrt n\rfloor$ letters at fixed $k$. Discarded centered scores cost $o(\sqrt n)$ in $L^2$. Separation factors characteristic functions up to $o(1)$. At argument $z/\sqrt n$ each gives $1-z^2 Q(f,f)/(2k)+O_z(k^{-3/2})+o_n(1)$ by the third moment bound and bounded mean error. Let $n$ then $k$ tend to infinity for the normal limit with all fixed exponential moments. With $n=\lfloor h^{-2}\rfloor$ the Gibbs and partition estimates give
\[
 \left|n[P(F+hf)-P(F)-h\lambda(f)]-k^{-1}\log\E e^{hX_{kn}}\right|\le C/k.
\]
Take $h\to0$ first and then $k\to\infty$, obtaining coefficient $Q(f,f)/2$. Convex secants at $h$ of width $\epsilon|h|$ followed by $\epsilon\downarrow0$ give the classical second line derivative. On every plane integrate by parts along lines and polarize. The distributional Hessian is the continuous $Q$, hence classical by mollification. Integrate drift and then the Hessian on segments in the plane of an increment $H$ and any test direction to get
\[
 \|\lambda_{F+H}-\lambda_F-Q_F(H,\cdot)\|_{*'}\le
 \|H\|_*\sup_{0\le t\le1}\|Q_{F+tH}-Q_F\|_{\rm op}.
\]
This gives the asserted Fr\'echet calculus. On the quotient lift increments within twice their quotient norm.
\end{proof}

One application to the full shift is immediate. Under a common adjacent two-sided cylinder factor $C$, color translates of an $\ell$-word contraction by residues modulo $\ell$. The finite comparison gives $Q(F_f,F_f)\le\ell U(C)$ for its internal window sum $F_f$. By \eqref{eq:dual}, $2\TV(P_\ell,Q_\ell)\le\sqrt{\ell U(C)}\,L$ in unscaled length. The restriction differs from a mere transition floor.

\section{Marked hyperbolic metrics}\label{s:group}
Fix a nonelementary word-hyperbolic group $\Gamma$ with word metric $W$, $|g|=W(e,g)$. Use genuine symmetric left-invariant hyperbolic metrics quasi-isometric by the identity to $W$. These are bilipschitz by treating the finite short ball separately. Normalize by multiplying by growth exponent $h$, the abscissa of $\sum_g e^{-s d(g)}$, then identify bounded differences. The cap $\delta$ means the largest two of the three four-point pair sums differ by at most $2\delta$ \emph{after} normalization. We call a metric strongly hyperbolic in the sense of \cite[Definition 4.1, Lemma 6.2]{ns}. Equivalently when a pair sum exceeds another by $R$ large, the first and the remaining sum differ by at most $Ce^{-cR}$.

For symmetric scores $a(e)=0$, $a(x,y)=a(x^{-1}y)$ use the norm
\[
 \max_{|g|=1}|a(g)|+
 \sup_{x,y,z}\frac{|a(x,z)+a(z,y)-a(x,y)|}{1+(x|y)^W_z},
 \quad 2(x|y)^W_z=W(x,z)+W(z,y)-W(x,y).
\]
Paths are continuous piecewise $C^1$ in this norm or its bounded-difference quotient, after growth normalization. In particular, small changes of stable length ratios alone are not the path regularity hypothesis. Word cuts bound $|a(g)|$ by the norm times $|g|$. Moving one endpoint one edge costs at most a constant times the norm by expanding at that endpoint. Conversely bounded word cut loss and endpoint Lipschitz control suffice, by splitting sides near a coarse triangle center at distance $(x|y)^W_z+O(1)$ from $z$. Equivalent word markings give equivalent norms by the Morse lemma. For a metric in scope word geodesics are quasigeodesics in its geodesic injective hull, hence have bounded cut loss by Morse. Completeness follows by coordinatewise limits.

\paragraph{A common pressure.}
Use a rooted geodesic bijective automatic structure \cite[Definition 4.1 and following paragraph]{ct} and one word-maximal component. Evaluation from a fixed vertex is injective by prefixing a path from the root. By \cite[Lemma 2.16]{cant} the component covers the group up to finite left and right multipliers. For period $p$ take $p$-edge symbols from one cyclic class, padding both ends to that class by fewer than $p$ edges each. This gives a primitive shift with bounded multiplicity and the same coverage property. Closing by bounded connectors gives for every $g$ a cycle evaluating to $ugv$ for $u,v$ in fixed finite sets, of word length $|g|+O(1)$. Its repetitions are geodesic. No conjugacy or torsion-free assumption is used.

Evaluation maps scores boundedly to the defect space. Finite end changes cost bounded amounts, so group and coded series have identical convergence domains. By \eqref{eq:gibbs} and linear lower growth, $P(-h(a)a)=0$ also locally for signed perturbations of positive lower slope. When $h(A)=1$,
\begin{equation}\label{eq:sphere}
 \sum_{|g|=j}e^{-A(g)}\le C,\qquad
 \sum_{1\le |g|\le N}e^{-A(g)}\asymp N .
\end{equation}
Indeed use boundedly many neighboring coded lengths for the first and all full coded lengths through $N/p$ for the lower estimate. Cycle homogenizations detect bounded scores by closing. Thus the quotient is Banach. For metrics put $\ell_a(g)=\lim_n a(g^n)/n$ and
\[
 \operatorname{Dil}(a,b)=\sup_{\ell_W(g)>0}\ell_a(g)/\ell_b(g),\quad
 \Delta(a,b)=\log(\operatorname{Dil}(a,b)\operatorname{Dil}(b,a)).
\]
The suprema equal the cycle suprema since any cycle inequality transfers up to bounded error to all $g$, then to powers. Zero stable word lengths give zero on both sides. Each normalized dilation is at least one by growth. Thus $\Delta$ separates classes and is continuous along these paths, since cycle rates change by at most quotient norm times stable word length. See also the extremal metric treatments \cite[Theorem 1.2]{cr} and \cite[Theorem 6.20]{cccr}.

By Theorem~\ref{t:defect} the implicit root is $C^2$. At growth one let $\lambda=\lambda_{-a}$, $Q=Q_{-a}$. Differentiation gives $Dh(f)=-\lambda(f)/\lambda(a)$. On tangents $\lambda(f)=0$,
\[
 G_a(f,f)=D^2h(f,f)=Q(f,f)/\lambda(a).
\]
Indeed a null tangent restricts to a coded score $c|w|+O(1)$ with zero drift, so $c=0$ and coverage makes the original score bounded. This positive form on quotient tangents is intrinsic by the group series. We use its length. This is the entropy-divided convention of Section~\ref{s:memory}. Compare the entropy metric for finite graphs in \cite[Definition 3.10 and Proposition 3.12]{acr}, where admissible paths are graph length assignments. Growth-normalized chord paths have a useful identity. For $L_t=(1-t)A+tB$, $p=1/h(L_t)$, $a_t=L_t/p$, differentiating $p a_t=L_t$ and $P(-a_t)=0$ gives
\begin{equation}\label{eq:geomchord}
 G(\dot a,\dot a)=-p''/p,\qquad p'(0)=\lambda_{-A}(B)/\lambda_{-A}(A)-1 ,
\end{equation}
with $-p'(1)$ given by reversal. Thus $p\ge1$ by concavity. Both excesses are bounded by corresponding dilation excesses by closing and averaging. If both are $\le\epsilon$ the length is $\le\sqrt{2\epsilon}$. With one such bound and the other bounded it is $O(\sqrt{\epsilon\log(1/\epsilon)})$ by the proof of \eqref{eq:chord} applied to $-p$.

\begin{theorem}\label{t:cap}
For fixed distinct normalized classes $A,B$ the capped length infimum satisfies
\[
 e^{-C(1+\delta)}\le d_\delta(A,B),\qquad
 d_\delta(A,B)\le C'e^{-\delta/2}\quad\text{for sufficiently large }\delta .
\]
This holds separately in the full space, the strongly hyperbolic subspace and the Green subspace of symmetric generating finite-support laws, with both endpoints in the specified space. Thus all three uncapped distances vanish. The lower estimate requires only pointwise existence of capped representatives, even pseudometrics, and allows infinite distance. Upper paths cap the actual representatives with common bilipschitz bounds, and can start and end at the prescribed metrics or Green laws. Each Green path uses a finite union of supports which may grow between paths.
\end{theorem}

\subsection{Localization and the lower bound}
Stop at first exit from the $\Delta$ ball of radius $r=\Delta(A,B)/2$ around $A$. Until exit stable lengths compare to stable word length with constants depending on $A,r,W$. Set $m=\lceil1+\delta\rceil$. At each point separately identify zero distances of a capped representative and take the geodesic injective hull with extended action. Lang \cite[Proposition 1.3 and (1.3)]{lang} preserves hyperbolicity with the convention of full gap $2\delta$. Apply Breuillard and Fujiwara \cite[Theorem 5.6]{bf} to the finite set $S$ of isometries from the \emph{whole} word ball of radius $m$. The infimal maximum displacement is bounded by
\[
 \max_{j=1,2}\max_{g\in S^j}\ell(g)/j+O(\delta)=O(m)
\]
with absolute error coefficient independent of cardinality. Take a point within one of the infimum. Its orbit pseudometric $d$ differs boundedly from the original by the triangle inequality. Splitting into $m$-pieces gives $d(g)\le C|g|+Cm$. Apply this to both end multipliers in cycle closure. Stable comparison on the cycle gives $d(g)\ge c|g|-Cm$. Thus word segments, rounded to vertices, are quasigeodesics with fixed multiplicative and $O(m)$ additive constants. The quantitative Morse lemma \cite[Theorem 1.1]{gs} gives Hausdorff error $O(m)$ (their bound is $92\lambda^2(C_{\rm add}+\delta_{\rm hull})$). Word cut loss and the coded norm are $O(m)$. In particular
\[
 |\log\mu_{-d}[w]+d({\rm ev}\,w)|\le Cm,\qquad K\le e^{Cm}
\]
for the Gibbs comparison factor. No control on distance between the old and new hull basepoints is needed.

For the entire $l$-word law $\pi$ and a test $f$ on these words take its internal window sum $F_f$. It has bounded defect and $\lambda(F_f)=\pi f$. Differentiate using the original path to obtain $(\pi f)'=-Q(\dot d,F_f)$, independent of bounded changes. Color starts modulo $l+b$ and use the finite row comparison. Thus
\[
 Q(F_f,F_f)\le(l+b)U(K)\Var_\pi f,\qquad
 4\|(\sqrt\pi)'\|_2^2\le(l+b)U(K)\log|\mathcal A|\,G(\dot d,\dot d).
\]
For the second use $f=\dot\pi/\pi$ at that instant and $\lambda(d)=h_{\mu_{-d}}\le\log|\mathcal A|$ by \eqref{eq:gibbs} on the coded alphabet $\mathcal A$. Such a test need not represent a group direction.

At exit some cycle realizes a ratio $>e^{r/3}$ in one orientation. Its stable discrepancy has one sign and size at least $\gamma>0$ per symbol by stable comparison. Repeat to arbitrarily long multiples of $l=\lceil Lm\rceil$ and split into $l$-blocks. Charging $O(m)$ per cut leaves some block with signed discrepancy at least $\gamma l/2-Cm$. For large fixed $L$ the two Gibbs masses differ by a factor at least two and each is $\ge e^{-C_L m}$ by the upper linear bound. Hence square-root vectors are separated by $c e^{-C_Lm/2}$. Integrate the preceding estimate with $U(K)\le2K^5$ to get the lower bound. It is uniform for exits at fixed radius from a fixed center.

Here the coded alphabet, component and blocking were fixed throughout the path. The recentered orbit pseudometric was used only for pointwise estimates on the same Gibbs law, so no differentiable choice of hull basepoints was made.

A common automorphism preserves growth, cap and length by relabeling. If finitely many free changes of marking are allowed, unfold them successively to end at a translate of $B$. By metric properness of the outer action \cite[Theorem 1.6]{or}, distinct orbits have positive infimal $\Delta$ gap. The same stopping proof works with half this gap. Points on the same orbit are then identified.

\paragraph{A short route to uncapped collapse for general metrics.}
Use the union of the radius-$R$ balls of $A$ and $B$ as a generating set for large $R$ and denote its word metric by $D_R$. Each ball has $O(e^R)$ elements. Indeed on each coded ray an endpoint cost can visit any unit band only a bounded number of times, by the cut bound and linear lower growth of intervening segments. Sum cylinder masses in the band using \eqref{eq:gibbs}, then sum the resulting geometric bounds and use coverage. Thus $h(D_R)\le R+O(1)$. Greedily cut a word geodesic just before the first step exceeding cost $R$ for $A$. Each nonterminal piece costs $R-O(1)$, including the bounded cut error. Hence $D_R\le A/(R-O(1))+1$, and likewise for $B$. This also gives $h(D_R)\ge R-O(1)$ by series comparison. The normalized midpoint $h(D_R)D_R$ has dilation over each endpoint at most $1+O(1/R)$ and bounded reverse dilation since each generator has word length $O(R)$. The two normalized chords are admissible by their linear bounds and bounded word cut losses, which imply hyperbolicity by the quartet argument below. Equation~\eqref{eq:geomchord} gives collapse. This proof gives no prescribed Green interpolation or quantitative cap of the strength in Theorem~\ref{t:cap}.

\section{Short Green paths under an actual cap}\label{s:green}
Gou\"ezel, Math\'eus and Maucourant \cite[Theorem 1.4]{gmm} give asymptotic equality of entropy over drift with growth for uniform ball laws. Cantrell, Mart\'inez-Granado and Reyes \cite[Theorem 8.1]{cmr} obtain density of Green classes in $\Delta$ by thick shells. Density alone does not give a path in the required topology. For example in $F_2$ count occurrences of $a^k b^k$ and its inverse in reduced words. They cannot overlap. Adding the count and $\1_{g\ne e}$ to word length defines a metric by trimming cancellation and paying for at most one new occurrence. Its reduced cut loss is bounded, hence it is hyperbolic by the tree prefix inequality. After normalization it converges in $\Delta$ to $(\log3)W$ by the length bounds. Yet the functional $\ell(a^kb^k)-\ell(a^k)-\ell(b^k)$ tends to $\log3$ instead of zero. Its norm on these scores modulo bounded errors is at most four by one cut and three homogenizations. Green approximation within $k^{-2}$ in $\Delta$ changes this value by $O(1/k)$.

\subsection{Green normalization, smoothness and speed}
For a symmetric generating finite-support walk $\mu$ let $U=\sum_{j\ge0}\mu^{*j}$, $d_\mu=-\log(U/U(e))$. First visits give the triangle inequality. The convolution norm $q$ is strictly below one. Otherwise self-adjointness and replacing approximate extremizers by their absolute values give unit vectors with Rayleigh quotients tending to one. The mean squared change under a step tends to zero, so the vectors are asymptotically invariant under every generator and hence every fixed word. But the uniform law on a ball of radius $r$ has operator norm at most $C(1+r)^2/\sqrt{\# B_r}$ by rapid decay \cite[(Hs), p.~1]{nica}, tending to zero by exponential growth. Since $\|\mu^{*j}\|_\infty\le q^j$, $\|\mu^{*j}\|_{1+s}\le q^{js/(1+s)}$ for $s>0$. Thus $U$ belongs to every such space but has infinite mass, proving growth one. The metric is strongly hyperbolic by \cite[Theorem 6.1]{ns}. Uniform positive spellings of generators and $\|T_{e^{u|\cdot|}\mu}\|\le q<1$ for convolution $T$, $u>0$, imply common bilipschitz bounds. Indeed $U(g)\le e^{-u|g|}/(1-q)$ and $U(e)-U(g)\ge1/(1+q)$ for $g\ne e$ by testing the resolvent on $\delta_e-\delta_g$.

For a smooth compact arc of generating laws on a fixed finite support union the map to the stated norm is $C^2$, one-sided at endpoints. We give details at vanishing label weights. Gou\"ezel \cite[opening of Section 4 and Proposition 4.2]{gou} allows a reference support properly contained in the finite set. Enlarge word hyperbolicity to at least one. Poles $y$ and its neighbor are in the terminal region of a long $x$--$y$ geodesic, their Green functions positive harmonic off that region and dominated by themselves. The initial region contains $x$ and its neighbor. Explicitly the two functions in that proposition are $U(\cdot,y)$ and $U(\cdot,y')$ with $|y^{-1}y'|=1$, writing $U(a,b)=U(a^{-1}b)$. The resolvent identity gives harmonicity off each pole. Both poles belong to $I^+(\gamma)$ and both initial points to $I^-(\gamma)$ by the defining product inequalities there. The ratio estimate after taking logs and a finite cover gives mixed neighbor differences $O(e^{-cn})$ at separation $n$.

For orders through four, absolute step derivatives are bounded by $C\sum_{j\le R}\mu^{*j}$ using locally positive spellings and a finite cover. Differentiating the operator resolvent inserts at most $j$ such kernels at order $j$. Counting compositions bounds the coefficients by $C_j\sum_l(1+l)^j\mu^{*l}(g)$. Split at $L(1+n)$, beyond which the spectral tail beats the spelling lower bound for $U$ when $L$ is large. Log derivatives are thus $O_j((1+n)^j)$. One-sided differences of spacing $e^{-cn/(2j)}$ transfer mixed neighbor decay to derivatives $j=1,2,3$, with polynomial times spacing Taylor error. For endpoint control telescope the opposite endpoint down the geodesic to the near end, leaving a single edge. For cut control telescope both endpoints away from the cut. Along a geodesic $(x_i)_{i=-l}^m$, put $D(i,j)=\partial_t^k d(x_{-i},x_j)$, $0\le k\le3$. Then
\[
 D(l,m)-D(l,0)-D(0,m)
 =\sum_{i=1}^l\sum_{j=1}^m
 [D(i,j)-D(i-1,j)-D(i,j-1)+D(i-1,j-1)] .
\]
The summands cost $Ce^{-c'(i+j)}$, including short separations by enlarging $C$. The coarse center estimate then bounds the norm of the derivatives. Coordinate Taylor applied also to the divided triangle defects proves the asserted norm regularity. Constants here can depend on the fixed arc. This argument supplies no uniform differentiability over changing supports.

For a finite mixture $\mu_p=\sum p_j\sigma_j$ of fixed step laws let $H_p=\lim H(\mu_p^{*k})/k$ be walk Shannon entropy rate and $L_p(b)=\lim\E_{\mu_p^{*k}}b/k$ for a metric. Both exist by subadditivity, and $H_p>0$ by the spectral bound. For $c=d_p+t b$, $d_p=d_{\mu_p}$, use linearity of the expectation limit for either small sign. Entropy comparison with normalized $e^{-sc}$ for $s>h(c)$ gives $H_p\le h(c)L_p(c)$. Equality holds at $t=0$ since $d_p(g)\le-\log\mu_p^{*k}(g)+\log U_p(e)$. Differentiate the supporting inequality. Using the pointwise bound for $d_q$ under $p$ and contracting relative entropy of $k$ independent labels through common conditional jumps and the group product gives
\[
 0\le\frac{\lambda_{-d_p}(d_q)}{\lambda_{-d_p}(d_p)}-1
 =\frac{L_p(d_q)}{H_p}-1\le D_{\rm KL}(p\Vert q)/H_p .
\]
The lower inequality follows by growth one. In the middle equality use the derivative at zero of $h(d_p+t d_q)L_p(d_p+t d_q)$, which has its minimum there. Move only $q$ along an interior arc through $p$, with the active label set fixed. Since $Q(\dot d,\dot d)=\lambda(\ddot d)$ on the slice, twice differentiating gives
\begin{equation}\label{eq:fish}
 G(\dot d,\dot d)\le I(p)/H_p,\quad I(p)=\sum_j\dot p_j^2/p_j,\qquad
 H_p\ge\sum_j p_j(-\log\|T_{\sigma_j}\|).
\end{equation}
For the last statement condition on all labels. The largest conditional atom is at most the product of the convolution norms by operator multiplication. Use entropy concavity. A coarser labeling can be used for this lower bound while retaining finer Fisher information. All these derivatives use a fixed finite set of possible steps. At the ends of an open arc take lengths by integration from the interior, using the one-sided metric regularity just proved.

\subsection{Two families of laws}
For prescribed Green endpoints first lazify to $\nu_i=(\delta_e+\mu_i)/2$ by varying holding probability, leaving hitting metrics fixed. For entropy under randomized observation times see \cite[Theorem 2.6 and Example 2.7]{forg}. Observing a lazy walk at independent renewal intervals supported in $[1,N]$ also preserves its class. Indeed the new Green kernel sums $\nu_i^{*j}$ with renewal visit coefficients at most one and with sum at least one in every $N+1$ consecutive positions. Laziness bounds each earlier probability by $2^N$ times any of the next $N+1$ including itself. Summation compares the kernels within $(N+1)2^N$. Thus these observation legs have zero quotient length. Simply interpolating the two $N$-step laws costs at most $\pi/\sqrt{N\beta}$ by \eqref{eq:fish} if $\|T_{\nu_i}\|\le e^{-\beta}$. Cap control requires more structure.

Put $b_l=\1_{l=1}+1/N$ for $1\le l\le N$. Normalize raw weights $b_l t^{2(l-1)}$ on $\nu_0^{*l}$ for $0\le t\le1$. Next hold weights $b_l$ on type zero and add $b_l t^{2l}$ on $\nu_1^{*l}$. Reverse with types exchanged, then undo laziness. The joins agree as laws. The initial length-one mass is at least half on the observation arc and the held side keeps a fixed short mass on moving arcs. Exponentially weighting microsteps preserves a gap for a small exponent by continuity and hence also for these block laws by domination. On moving arcs $H_p\ge\beta N/8$ by the held labels.

For general endpoints $A_0,A_1$ put
\[
 w_i(g)=N^{-1}e^{-A_i(g)}\1_{1\le|g|\le N},\qquad
 E_i=d_{(r\nu+w_i)/Z_i}
\]
for fixed symmetric generating nearest-neighbor law $\nu$ without holds and $Z_i$ the mass of the numerator. Normalize $r\nu+w_0+t^{2|g|}w_1$ then return with types exchanged. By \eqref{eq:sphere} normalizers are bounded above and away from zero independently of small $0<r\le1$. For $A_i\ge b W$, $0<2a<b$, rapid decay \cite[(Hs), p.~1]{nica} with exponent 2 bounds convolution by $e^{a|\cdot|-A_i}$ uniformly on finite truncations, since the squared weighted sum is $O(\sum_j(1+j)^4 e^{-(b-2a)j})$. Weighted $w_i$ thus cost $O(1/N)$, leaving a uniform gap and common bilipschitz bounds after fixing $r$ small. The held tail $|g|\ge\alpha N$ has fixed positive mass by \eqref{eq:sphere} for small fixed $\alpha>0$ and conditional norm $\le C e^{-a\alpha N}$ by positivity. Thus $H_p\ge cN$.

Label moving jumps by type and length. Within a sphere or a microstep list length the conditional law is fixed. Empty labels may be omitted. Normalizing raw weights subtracts a squared mean in Fisher information. The moving sphere masses in the second family are $\le Ct^{2l}/N$ before normalization by \eqref{eq:sphere}, with logarithmic derivative $2l/t$. In both families
\[
 I\le C(1+N^{-1}\min(N^3,(1-t)^{-3}))
\]
by summing $l^2t^{2l-2}$. On the final interval of width $1/N$, $\sqrt I=O(N)$. On the remainder the singular contribution is at most $C N^{-1/2}\int_0^{1-1/N}(1-t)^{-3/2}\,dt=O(1)$. Thus $\int\sqrt I=O(1)$. All moving Green legs cost $O(N^{-1/2})$.

\subsection{Counting two marked positions}
For a fixed generating law of finite support, the Green distance comparison via Floyd distance in \cite[Theorems 1.1--1.2]{ggpy} provides a related detour estimate. We need the dependence on the growing support. Expand every labeled block, keeping all microsteps including holds in the observation family and one predetermined word geodesic per jump in the ball family. Expanded lengths are positive with edge sizes $\le R_0$ fixed. The whole-block kernel weighted by $e^{a l}$ in expanded length has norm uniformly below one, by $a<\beta$ in the observation family and the preceding rapid decay estimate in the other. Its Green operator is bounded.

For fixed vertices $u,v$ count paths $x$ to $y$ with two marked indices in order, possibly equal, separated by at least $L$ expanded steps. Keep outside paths from $x$ to $u$ and $v$ to $y$ as ordinary labeled paths. The middle stores boundary or interior flags and whether both interior marks are in one block. Table~\ref{tab:split} gives bounds on original weight divided by outside weights and unchanged whole middle block weights.
\begin{table}[ht]
\centering\small
\caption{Costs of cuts for the estimate \eqref{eq:mark}. Here $P(h)$ is the product of microstep probabilities of the released list and $h$ in the ball column is the released group element of type $i$.}\label{tab:split}
\begin{tabular}{@{}lll@{}}
\toprule
Location & Observation & Ball\\\midrule
Boundary marks only & $1$ & $1$\\
One interior cut & $P(h)$ & $C e^{-A_i(h)}$\\
Two different cut blocks & product of two such bounds & product of two such bounds\\
Two interior marks in one block & $4N P(h)$ & $CN e^{-A_i(h)}$\\
\bottomrule
\end{tabular}
\end{table}

Observation label masses are nonincreasing in length within each type. For outside lengths $i,k>0$ and middle length $j$ in one block the ratio $p_{\alpha,i+j+k}/(p_{\alpha,i}p_{\alpha,k})$ costs one normalizer at most four and a $b$ ratio at most $N$. Extra powers of $t$ are $2j$, $2(j+1)$ or zero. Count only positive paths. For ball jumps use one or two geodesic cut bounds on the original spelling. In the same block with group pieces $u_1,h,u_2$, the ratio is bounded by
\[
 NZ\exp\{A_i(u_1)+A_i(u_2)-A_i(u_1hu_2)\}
 \le CN e^{-A_i(h)}
\]
before the extra power of $t$, where $Z$ denotes the bounded normalizer. For different blocks each original $1/(NZ)$ cancels a single outside factor. These are the two cases in Figure~\ref{fig:cuts}. Lengths add so powers cannot enlarge the ratio. A single uncanceled $N$ remains only in the same-block case. Nearest-neighbor labels have no interior cut.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \h/\lab in {1.28/{One block},0/{Different blocks}}{
\node[anchor=east] at (-.15,\h) {\lab};
\foreach \x/\z in {0/2,7/9}
  \draw[fill=ink!9,draw=ink] (\x,\h-.23) rectangle (\z,\h+.23);
\foreach \x/\z in {1/{left},8/{right}} \node[ink] at (\x,\h) {\z};
\foreach \x/\z in {2/u,7/v}{
 \draw[clay,very thick] (\x,\h-.33)--(\x,\h+.33);
 \node[above,text=clay] at (\x,\h+.27) {$\z$};}}
\draw[draw=sea,fill=sea!9] (2,1.05) rectangle (7,1.51);
\node[sea] at (4.5,1.28) {one fragment};
\foreach \a/\b in {2/3.6,5.4/7}{
 \draw[draw=sea,fill=sea!9] (\a,-.23) rectangle (\b,.23);
 \node[sea] at ({(\a+\b)/2},0) {fragment};}
\draw[ink,dashed] (3.6,-.23) rectangle (5.4,.23);
\node at (4.5,0) {$0,1,\ldots$};
\foreach \x in {2,7}\foreach \y in {0,1.28}
 \draw[clay,very thick] (\x,\y-.33)--(\x,\y+.33);
\end{tikzpicture}
\caption{Two interior marks in the proof of \eqref{eq:mark}. The left and right pieces become ordinary outside blocks. In the first row a single original label pays for both pieces, leaving one factor $N$. In the second row each has its own label. The dashed box allows any number of whole blocks, including zero. Positions are schematic.}\label{fig:cuts}
\end{figure}

Keep the last outside block on the left and first on the right identifiable with types. Store each released fragment separately even with no intervening whole blocks. For one block merge left tail, single middle fragment and right head. Otherwise merge each cut side separately. Time lists and label agreement recover observation blocks even for repeated vertices. For balls multiply ordered pieces to recover the original jump and consult its predetermined geodesic. Offsets are the subgeodesic lengths. Reject mismatches. A retained element's new spelling need not be its old subpath. Coincident interior marks have one empty fragment, coincident boundary marks simply split a path. Hence boundedly many merge patterns suffice, each with at most one preimage.

Weighted free fragment norms are bounded by $\sum_{\alpha,j\ge0}e^{(a-\beta)j}$ or by rapid decay above. Use up to two around the whole-block Green operator, or a single fragment in the same-block case. For example, if $K_a$ denotes the weighted whole-block convolution, the sum of the intervening products has norm at most $(1-\|K_a\|)^{-1}$, including the identity. Multiplying by either fragment kernel on its respective side incurs only its bounded norm. Bounding the middle coefficient by operator norm and removing the weight proves
\begin{equation}\label{eq:mark}
 \text{total original marked weight}\le CN\,U(x,u)U(v,y)e^{-aL}.
\end{equation}
Paying a normalization factor independently at both marks would lose the desired cap coefficient.

For $z$ on a word geodesic $x$ to $y$ let $D(u,v)=e^{-\tau(u|v)^W_z}$ with $\tau$ small enough that the quasi-ultrametric factor $J$ has $J^2\le2$. On a nonempty chain split at the edge containing half the total $D$-sum. Two maximum inequalities and induction on the half sums bound endpoint $D$ by $J^2$ times the sum. Since $D(x,y)=1$, some sphere of radius $r$ about $z$ has $\ge c e^{\tau r/2}$ departures. Otherwise summing $e^{\tau R_0-\tau r}$ per departure contradicts the bound for small $c$. Mark the first and last departures. Their gap is $\ge c e^{\tau r/2}-1$. The outside product in \eqref{eq:mark} is $\le U(x,z)U(z,y)e^{2Hr}$ by the metric triangle inequality with common upper Lipschitz constant $H$. The number of pairs grows at most exponentially. Thus the remaining series is bounded by a constant times $\sum_{r\ge0}\exp(Cr-ac e^{\tau r/2})$, independently of the support size. A path may qualify on multiple spheres. Summing this nonnegative overcount is legitimate since every nonempty path qualifies at least once. Including the empty path and using bounded $U(e)$ gives
\[
 U(x,y)\le CN U(x,z)U(z,y),\qquad
 d(x,z)+d(z,y)-d(x,y)\le\log N+O(1).
\]

At a coarse word center of three quartet vertices the pairwise products of those three are bounded. The fourth has bounded product with at least two by hyperbolicity. In two pairings both geodesics thus pass within bounded word distance of the center. For cut loss $E$, both sums are within $2E+O(H)$ below the radial sum and all three are at most that sum. Thus $\delta\le E+O(H)$, giving the actual cap $\log N+O(1)$.

\subsection{Connecting the prescribed representatives}
For general endpoints take $s=1-D/N\ge1/2$, $\Phi=e^{-sA}$ for either endpoint. At a coarse center $z$ of $e,x,g$ on the fixed word geodesic to $g$, two lower radial estimates and a triangle upper bound give
\[
 e^{-A(x)}\Phi(x^{-1}g)/\Phi(g)\le
 C e^{-(1-s)A(z)-(1+s)A(z,x)} .
\]
Sum $x$ at each $z$ by \eqref{eq:sphere} and then sum along the geodesic to get $C/(1-s)$. After division by $N$ this is $C/D$. The short part costs $O(r)$ by the triangle inequality. Choose $r$ small then $D$ large using the independent normalizer lower bound. Thus $\mu*\Phi\le\Phi$ for the endpoint walk. Stop $\Phi(X_n^{-1}g)$ at first hit or $n$ to obtain $E_i(g)\ge s A(g)$.

Conversely follow a fixed word geodesic of length $n>0$. While more than $N$ remains choose any length in $[\lceil N/2\rceil,N]$, then jump the positive remainder. Lists are prefix-free distinct ordered jump cylinders since word lengths recover them. Each $k$-jump list has probability $\ge(c/N)^k e^{-A(g)}$ after charging bounded cut losses. Relative to uniform nonterminal choices this is at least $(c/N)(c/2)^{k-1}e^{-A(g)}$, $k-1\le2n/N$, $c\le1$. Sum over lists. Hence $E_i\le(1+C/N)A+\log N+C$. Both stable dilation excesses are $O(1/N)$. By \eqref{eq:geomchord} endpoint chords cost $O(N^{-1/2})$, with $1\le p\le1+O(1/N)$ preserving the cut and bilipschitz bounds.

For strong endpoints we justify strong chords. Choose the short word pairing $12,34$ of a quartet and mark depths $(2|3)_1,(1|4)_3$ from the respective ends of $13$. The separation on that segment is half the excess of the word sum $23,14$ over $12,34$. Thin triangles put the two short sides near the respective marks. The other two triple centers are within bounded distance of these marks by bounded difference of the two long word sums and thin triangles. Thus both crossings pass near both marks in order, allowing coalescence at bounded separation. Cutting there shows that for each contributing metric both crossing sums exceed the short sum by $2d(u,v)+O_d(1)$ for these marks $u,v$. A large ordered excess in a positive combination therefore forces the same ordered excess at least a positive multiple minus a constant in each contributor by bilipschitz comparison. Apply the exponential cross-difference criterion \cite[Lemma 6.2]{ns} to each and add. Strong hyperbolicity holds pointwise. Chords are unnecessary between prescribed Green laws. Taking $N=\lfloor e^{\delta-C_*}\rfloor$ with $C_*$ sufficiently large includes the fixed lazification legs and completes Theorem~\ref{t:cap}.

\section{Two limits of geometric regularity}
\subsection{An entropy floor does not localize the cap}
\begin{theorem}\label{t:floor}
For each $0<\eta<\log3$ there is a single finite cap on marked $F(a,b)$ allowing smooth finite-support Green paths whose lengths tend to zero, with reduced-letter entropy $H=\lambda_{-d}(d)\ge\eta$, endpoint $\Delta\ge\log(3/2)$ and a fixed positive change in the probability of an $a$ letter of either orientation. The endpoints vary. In fact $H Q(F_f,F_f)$ is unbounded there for this indicator $f$.
\end{theorem}
\begin{proof}
Here $H$ uses the unblocked reduced-letter coding. It is entropy per letter, whereas $H_p$ in \eqref{eq:fish} is entropy per random walk step. Use $F_2=\Z*\Z$. For symmetric killed laws $k_i$ of mass below one on the two lines, supported off zero and positive at one, let $U_i=\sum_{l\ge0}k_i^{*l}$, $F_i=U_i/U_i(0)$, $h_i=1/U_i(0)$ and $S_i=\sum_{n\ne0}F_i(n)$. Then $(I-k_i*)F_i=h_i\1_0$ and $1-\|k_i\|_1=h_i/(1+S_i)$. Given the first factor choose $F_b(n)=r^{|n|}$ with $r=(1+2S_a)^{-1}$, realized by $k_b(\pm1)=r/(1+r^2)$. Thus $S_a S_b=1$. Put
\[
 h_*=(h_a^{-1}+h_b^{-1}-1)^{-1},\qquad \mu|_i=(h_*/h_i)k_i .
\]
The masses sum to one since $\sum(1+S_i)^{-1}=1$. The product of $F_i$ on successive signed runs gives the hitting probability of identity. Indeed at a word ending in factor $i$, convolution with $k_i$ reproduces the product, including exact cancellation. Convolution with the other factor $k_j$ multiplies it by $1-h_j$. This gives harmonicity off identity. The product is one at the identity and tends to zero at infinity since each factor vanishes at infinity with off-zero supremum strictly below one by killed first visits. Stop at identity or exit of a finite ball and exhaust. Generation ensures almost sure exit or stopping. Symmetry gives additivity of distances along runs. Compare the forward formulas in \cite[Section 7, (7.3)--(7.4)]{dyw}.

Take $R=2^J$, $K=R^2$, small fixed $\epsilon>0$, $1\le t\le2$, and prescribe
\begin{equation}\label{eq:runs}
 F_{a,t}(n)=e^{-t|n|/K}B_K(|n|),\qquad
 B_K(x)=\frac{3^{-x}+\epsilon\sum_{j=1}^J2^{-4j}e^{-x/2^j}+\epsilon K^{-2}}{Z_K},
 \quad B_K(0)=1 .
\end{equation}
This is a convex mixture of $\rho^{|n|}$, $0<\rho<1$. Its Laurent series in $z$ equals $A(x)=\sum c_\rho/(s_\rho-x)$, $x=z+z^{-1}$, $s_\rho=\rho+\rho^{-1}>2$, $c_\rho>0$. The reciprocal equals $b-cx-\sum_\tau d_\tau/(\tau-x)$ with $c,d_\tau>0$. Indeed the zeros strictly interlace by $A'>0$ and degree count, and the residues in variable $x-\tau$ are positive. Thus the constant Laurent coefficient $b_0$ of $1/A$ is positive by averaging on the unit circle. All other coefficients are nonpositive and strictly negative at $\pm1$ by geometric expansion. Write $1/A=b_0(1-\widehat k)$, $k(0)=0$. Evaluation at $z=1$ gives $\|k\|_1<1$ and normalizing its resolvent recovers \eqref{eq:runs}.

Truncate $k$ at $|n|\le M$ without rescaling, normalize its new resolvent $F_{a,t,M}$ and recompute the other factor and walk. For fixed $K$ there exist slopes $\lambda_M(t)\to t/K$ in $C^1$ with
\begin{equation}\label{eq:slopes}
 \sup_{n\ge0}\|e^{\lambda_M(t)n}F_{a,t,M}(n)-B_K(n)\|_{C^1([1,2])}\to0 .
\end{equation}
Locally in $t$ choose a circle of radius $D>e^{t/K}$ inside the first outer pole of $1/A$. On $1\le |z|\le D$ the Laurent truncations of $1-\widehat k$ converge geometrically with first parameter derivatives. The limit has just one simple zero there, $e^{t/K}$. By the argument principle and implicit differentiation the nearby zero $e^{\lambda_M}$ is unique, real positive and converges with derivative. Normalize the reciprocal by its constant coefficient, converging with derivative on the unit circle. Move the integral for coefficient $n\ge0$ to $D$. The pole gives $c_M(t)e^{-\lambda_M n}$ with $c_M$ converging in $C^1$. The outer integral and its derivative are $O_K(D^{-n})$. After multiplication by $e^{\lambda_M n}$ this still has uniformly geometric tail up to a factor $1+n$. Use finite-$n$ convergence and a finite cover to prove \eqref{eq:slopes}. Since $\inf B_K\ge\epsilon K^{-2}/Z_K$ for fixed $K$, the slope-corrected log error can be made $\le1$ everywhere with arbitrarily small first derivative error. This yields smooth laws of fixed finite support for each $K$.

Uniformly in $K$, $B_K(n)\asymp_\epsilon(1+\min(n,R))^{-4}$ by using the dyadic scale just above $n$ and summing both tails up to $R$, then monotonicity and the constant term. The first line cost is thus within $O_\epsilon(1)$ of $\phi(x)=\lambda_M x+4\log(1+\min(x,R))$, $0<\lambda_M\le3/K$. For four ordered positions with gaps $u,w,v$, concavity and monotonicity make $\phi(u+w)+\phi(v+w)$ a largest sum. If $w\ge R$ it equals $\phi(u+v+w)+\phi(w)$. If $w<R$ and $w\le\min(u,v)$ its excess over $\phi(u)+\phi(v)$ is at most $2\lambda_M R+8\log2$. Otherwise its excess over $\phi(u+v+w)+\phi(w)$ is at most $4\log2$ by using the smaller side. Thus both lines have one common cap. Coset lines are glued at points in a tree pattern. A one-point union preserves the maximum cap since a three-one split reduces to the gluing point and a two-two split has equal largest crossing sums. Every quartet uses only a finite subtree.

For the prescribed or truncated weights let $X,Y$ denote absolute lengths of independent signed runs of laws $F_i(n)/S_i$ on nonzero integers. Put $L=\E(X+Y)$, $p=\E X/L$, $D_i(n)=-\log F_i(n)$. For the even run scores below, pressure $P(-d+s g)=q(s)$ solves
$\E\exp\{s(g_a(X)+g_b(Y))-q(s)(X+Y)\}=1$
near zero. Indeed each score has a linear part and bounded remainder for fixed $K,M$, and at most one run merges. The alternating-run series is geometric in this expectation with individual sums convergent near zero. Differentiate twice. The first derivative is $\E(g_a+g_b)/L$, the second $\E(g_a+g_b-q'(0)(X+Y))^2/L$. The tangent has zero drift since $S_a S_b=1$. Thus
\[
 \mu f=p,\quad H=\frac{\E(D_a+D_b)}L,\quad
 Q(F_f,F_f)=\frac{\Var((1-p)X-pY)}L,\quad
 G(\dot d,\dot d)=\frac{\Var(\dot D_a+\dot D_b)}{LH}.
\]
For fixed $K$ these expressions converge uniformly from finite laws by \eqref{eq:slopes} and exponential tails.

In \eqref{eq:runs}, $S_a\to S_\infty>0$ uniformly, independent of $t$, as the constant contributes $O(\epsilon/K)$ to its sum. Summing $n e^{-tn/K}$ gives
\[
 \E X\to m_\epsilon+2\epsilon/(Z_\infty S_\infty t^2),\qquad
 \E Y\to1+1/(2S_\infty),
\]
where $m_\epsilon$ is the limiting contribution of the first two terms and $Z_\infty=\lim Z_K$. The dyadic first moments sum to $O(\epsilon\sum 2^{-2j})$. Thus $p(1)-p(2)$ has positive limit. The $n^2$ sum gives $\Var X\asymp_\epsilon K$ and $Y$ has bounded second moment. As $K$ grows then $\epsilon\downarrow0$, both means approach $3/2$ uniformly and fixed nonzero run weights approach $3^{-|n|}$. Restrict the nonnegative entropy numerator to finitely many terms first to get lower limit $\log3$. Choose $\epsilon$ to leave slack above $\eta$. Finally $\dot D_a(n)=n/K$ for $n>0$ and $|\dot D_b(n)|=O(n/K)$ since $\dot S_a=-S_a\E X/K$. Thus $Q(F_f,F_f)\asymp_\epsilon K$ and $G=O_\epsilon(1/K)$. Choose $M$ large for each $K$ preserving these estimates with $\lambda_M(2)/\lambda_M(1)>3/2$. This compares stable lengths of $a$, proving the claimed $\Delta$ gap.
\end{proof}

\subsection{The analyticity question}
For two metrics in the full marked space the Manhattan graph $\theta(t)$ is the convergence boundary in $s$ of $\sum_g e^{-t d_1(g)-s d_2(g)}$. The common code gives $P(-t d_1-\theta d_2)=0$. Its slope denominator $\lambda(d_2)$ is positive. Already pointwise curvature along the affine tangent and continuity of the first derivatives yield a quadratic Peano expansion of the graph. Indeed after a horizontal increment $u$ the residual pressure on this tangent is $Q(d_1+\theta' d_2,d_1+\theta' d_2)u^2/2+o(u^2)$, and a vertical mean value divides it by $\lambda(d_2)+o(1)$. Theorem~\ref{t:defect} gives $C^2$, with $\theta''=Q(d_1+\theta'd_2,d_1+\theta'd_2)/\lambda(d_2)$. This extends the first-order result of \cite[Theorems 1.1--1.2]{ct}. For strong pairs and word pairs see the analytic results of \cite[Theorems 5.4--5.5]{ct2}.

\begin{theorem}\label{t:sharp}
The answer to Cantrell and Reyes \cite[Question 8.4, p.~56]{cr} on real analyticity for general pairs is negative. For every positive $\rho(s)\to0$ as $s\downarrow0$ there is one pair on $F_2$ with no one-sided cubic Peano expansion at any finite tilt on either side. At every such tilt the absolute change in $\theta''$, and also in graph curvature, divided by $\rho$ of the absolute increment has infinite limsup on both sides. The same holds for every positive power modulus.
\end{theorem}
The two metrics constructed below are genuine hyperbolic distances quasi-isometric to the word metric by the identity. They therefore also belong to the larger convention allowing pseudometrics. Multiplying the two inputs by positive constants rescales the two graph coordinates and cannot restore real analyticity. This question is distinct from Cantrell, Reyes and Sert \cite[Question 8.4]{crs} concerning a derivative image and the boundary of a joint spectrum.

\begin{proof}
For a reduced word of length $m+1$ record $X_i=+$ for staying at a letter and $-$ for switching. Inversion reverses the record and there are $4\prod M(X_i)$ lifts with $M(+)=1,M(-)=2$. Start with $A=m+\alpha\sum X_i$, $B=m$, $0<\alpha<1/16$, interpreting signs numerically. At stage $j$ add to $(A,B)$
\[
 \frac{c_j}{N_j}\sum_{\text{internal }N_j\text{-windows}}(\cos\phi,\sin\phi),
 \qquad \phi=\sqrt{N_j}\,A_{{\rm old},N_j}/B_{{\rm old},N_j}.
\]
Use increasing $N_j$ and $0<c_j<\alpha2^{-j-4}$. Put $\beta=\alpha+\sum c_j$. Reversal persists by induction on the window rule and both scores lie between $(1\pm\beta)m$. A sign change costs at most $2\beta$ since at most $N_j$ translates see it. The raw lengths $1+A,1+B$ away from identity, zero there, have reduced cut defect $\le\beta$. Indeed the base error is at most $\alpha$ at the seam sign, and at scale $j$ at most $N_j$ windows contain that sign. The constant one in each raw length compensates for the extra sign in a reduced join. For maximal cancellation $p$, three reduced cuts give $L(uv)\le L(u)+L(v)-2L(p)+3\beta$. Add $3\beta$ off identity to get genuine bilipschitz metrics. Products differ by bounded errors from raw common-prefix lengths by splitting at the prefix. These lengths are nondecreasing up to bounded error, so the tree prefix inequality gives hyperbolicity. Stay and switch periodic ratios remain separated by the choice of amplitudes.

The scores are in the defect space on signs since at most $N_j-1$ windows straddle a sign cut at scale $j$. The exact root is $P(\sum\log M-tA-sB)=0$ since the omitted prefactor $4e^{-(1+3\beta)(t+s)}$ does not change convergence. At each finite stage a primitive finite transfer matrix gives an analytic graph $\Theta(t)$. Under this old law put $r=\lambda(B)$, $x=\lambda(A)/r=-\Theta'$, $v=\Theta''>0$ by the variance kernel and distinct periodic ratios. Uniformly on a fixed enlarged compact interval,
\[
 \E_t e^{i\phi}=e^{i\sqrt N x(t)}(e^{-v/(2r)}+o(1)).
\]
Indeed $(A_N-xB_N)/\sqrt N$ tends to a centered Gaussian of variance $rv$ and $B_N/N\to r$. The block proof in Theorem~\ref{t:defect} applies along convergent parameters by compact uniformity, or use the isolated finite Perron root.

The new root displacement $u$ is $O(c/N)$ by the per-letter change and clock lower slope. With $N$ fixed the old-law log moment per letter of
\[
 Y=-u B_m-(c/N)\sum_{\rm windows}(t,\Theta+u)\cdot(\cos\phi,\sin\phi)
\]
tends to zero by the Gibbs bounds and the two root equations. Coordinate oscillation is $O(c/\sqrt N)$ by the sign-change bound and denominator lower bound. Revealing signs gives Doob differences of range $O_{\rm old}(c/\sqrt N)$ since conditional futures from any compatible histories couple with bounded expected mismatches by a common positive power of the old finite transition matrix. Conditional Hoeffding bounds $\log\E e^Y-\E Y$ between zero and $C_{\rm old}mc^2/N$. Dividing by $m$ gives
\[
 u=-\frac cN\Re\{z(t)e^{i\sqrt N x(t)}\}
       +O_{\rm old}(c^2/N)+o_{\rm old}(c/N),\qquad
 z=(t-i\Theta)e^{-v/(2r)}/r .
\]
The amplitude has positive minimum on the compact interval since pressure at the origin is $\log3$. This estimate involves only old mixing constants.

At stage $j$ target $[-j,j]$ enlarged by one for estimates. For each sign $\sigma$ set $h=1/(v(t)\sqrt N)$ and take fourth differences at $t+\sigma(a+k)h$, $0\le k\le4$, $a=0,1$. The old term is $O_{\rm old}(N^{-2})$. Linearizing $x'=-v$ gives the two real projections of $z e^{i\sqrt N x}(1-e^{-i\sigma})^4$ rotated by $e^{-i\sigma a}$. The determinant has absolute value $|\sin1|$, so their maximum absolute size has a uniform lower bound $d_j>0$ for either sign. Choose $c$ first so quadratic errors cost at most $d_j c/(4N)$ after differencing, then $N$ so remaining errors cost as little. Future graph changes are bounded by $C_j\sum_{\ell>j} c_\ell/N_\ell$ by the clock slope. Require $16C_j c_\ell/N_\ell\le2^{-\ell}d_j c_j/(4N_j)$ at each later stage for each earlier $j$.

The final maximum difference is at least $d_j c_j/(4N_j)\ge b_jh^2$, $b_j=d_j c_j\min v^2/4$ on the target interval. In choosing $N_j$ also impose $5\sup h<1/j$ and $\omega(5\sup h)\le b_j/j$ for $\omega(u)=\sup_{0<s\le u}(\rho(s)+1/\log(e/s))$ near zero. Only finitely many conditions enter at any stage. A one-sided cubic expansion would give $o(h^3)$, impossible since $h=o(\omega(5h))$. Subtracting the quadratic Taylor polynomial, the stencil norm 16 and maximum displacement $5h$ force an absolute change of $\theta''$ of at least $b_j/200$ somewhere on that side. The positive locally Lipschitz factor $(1+\theta'^2)^{-3/2}$ preserves this divergent limsup relative to $\omega$, hence also to $\rho$ and every positive power.
\end{proof}

\begin{corollary}[Information on a binary alphabet]\label{t:info}
For any positive $\rho(t)\to0$ there is a stationary full-support binary law with adjacent comparison factor as close to one as desired for which
\[
 I(s)=\lim_n n^{-1}\log\sum_{|w|=n}\mu[w]^{1+s}
\]
has second Taylor polynomial $Q$ at zero, yet $|I(\pm t)-Q(\pm t)|/(t^2\rho(t))$ has infinite limsup on each side. There is no one-sided cubic Peano expansion.
\end{corollary}
\begin{proof}
Here the clock is word length. Start on independent binary coordinates with score $F=\alpha\sum X_i$ and successively add
$(c/N)\sum_{\rm windows}\cos(F_{{\rm old},N}/\sqrt N)$.
Use $\sum c<\alpha/4$. The defect is at most $\sum c$, and the one-sided potential assigning each term to its first site has summable variations, bounded in sum by $2\sum c$. For the Gibbs law of the final score, cutting twice in the full shift compares the probability of an internal word with $e^{F(w)}/Z_{|w|}$ within $e^{4B_F}$. Since $|\log Z_n-nP(F)|\le B_F$, the adjacent factor is at most $e^{16 B_F}$. Hence $I(s)=P((1+s)F)-(1+s)P(F)$ and Theorem~\ref{t:defect} applies.

For precision, at any finite stage write $P_o(t)=P(tF_{\rm old})$, $x=P_o'$, $v=P_o''>0$ by the two constant sequences. On $[1/2,3/2]$ the change of $P_o(t)$ is
\[
 (c/N)t e^{-v(t)/2}\cos(\sqrt N x(t))
      +O_{\rm old}(c^2/N)+o_{\rm old}(c/N).
\]
Indeed the old-law log moment now has just the insertion $tc/N$ times the cosine sum. Each coordinate has oscillation $O(c/\sqrt N)$ there, so the same conditional Hoeffding argument gives the quadratic error. The old block normal limit gives the displayed mean. At $t=1$ use the two fourth differences on each side with $h=1/(v(1)\sqrt N)$. The phase steps have opposite signs to those in Theorem~\ref{t:sharp}, leaving the same determinant in absolute value. The same choices of $c,N$ work with future tails bounded by $2\sum_{\ell>j}c_\ell/N_\ell$. The fourth difference kills both the linear normalization and $Q$, so at one of the nonzero offsets at most $5h$ the remainder has size at least $b_j h^2/16$. The condition on $\omega$ gives both assertions.
\end{proof}

\paragraph{Limits of the comparisons.}
For the chain, the logarithmic price in Theorem~\ref{t:price} leaves the optimal exponential constant open. The slack variation uses arbitrarily long finite slots. The active example does not classify minima on other closed faces. For marked metrics, the two exponents in Theorem~\ref{t:cap} need not agree by our estimates. The entropy example prevents removing the dependence on the center in the lower bound. In both problems the pointwise second derivative defines the speed, while controlling a distance also requires estimates along the permitted paths.

\appendix
\section{A susceptibility estimate without a longest span}\label{a:scale}
We prove Theorem~\ref{t:susc}. Write $R_i=2^i$ for $i\ge0$ and put cut spans $d=r-1\in(R_i/2,R_i]$ in band $i$. Define
\[
 k_i=\sum_{d\in i}d j_{d+1},\quad b_i=\sum_{t\le i}2^{-(i-t)/4}k_t,\quad
 z_i=C_0 b_i+(z_{i-1}-\delta)_+,\quad z_{-1}=0,\quad\delta=\tfrac12\log2 .
\]
Thus $\sum b_i\le CK$. We fix $C_0$ last.
\begin{lemma}\label{l:mix}
Suppose the terms crossing any of $n$ consecutive cuts obey the envelope through band $I$ and no longer term crosses them. All terms wholly exterior on either side are arbitrary. For Hermitian contractions on opposite sides,
\[
 |\Cov(U,V)|\le C\exp[-cn/(R_I e^{z_I})].
\]
\end{lemma}

\subsection{Real time in a weighted chain}
Give selected cuts a mass $a_l/R_l$ of level $l$, at most once per level per cut, $a_l=\epsilon/(1+b_l)^2$, $0<\epsilon\le1$ fixed. At such a cut all crossing terms must obey the envelope and have band $\le l$. Doubling all terms is allowed. Write $\lambda_j$ for total mass at cut $j$ and $x_j=\sum_{v\le j}\lambda_v$, with site $j$ at $x_{j-1}$ and $x_0=0$. Every term of band $t$ has diameter at most $\sum_{l\ge t}\epsilon R_t/R_l=2\epsilon$. Uncontrolled terms have diameter zero.

For two states evolving under the same real-time dynamics write $g_j$ for the trace distance in norm on sites $j+1,\ldots,N$ and $u_j=g_j^2$, including $j=0$. These are nonincreasing in $j$. At a differentiability time a fixed maximizing Hermitian contraction touches the supremum from below. Suffix rotations alone have zero slope there. For a term $h$ crossing $j$ from start $s$, rotate the test by this term alone. Its value starts at $g_j$, is bounded above by $g_{s-1}$ and has second derivative bounded by $4\|h\|^2g_{s-1}$. Optimizing Taylor's bound in both directions bounds the slope by $C\|h\|\sqrt{g_{s-1}^2-g_j^2}$. Hence almost everywhere
\[
 |\dot u_j|\le C\sum_{h:s\le j<s+d}\|h\|\sqrt{u_j(u_{s-1}-u_j)}.
\]
For $E=u_0+\sum_{j=1}^{N-1}\lambda_j e^{x_j}u_j$, split by level and apply Cauchy--Schwarz in this inequality with multiplier $q_{lt}=2^{-(l-t)/4}/(1+b_l)$ in the square containing $u_j$. That square sum is at most $CE$ by $\sum_{t\le l}q_{lt}k_t\le1$. In the other, telescope $u_{s-1}-u_j$ at cuts $v=s,\ldots,j$ and use $e^{x_j}\le e^2 e^{x_v}$. At fixed $v$ the residual coefficient is
\[
 \sum_{h\text{ crossing }v}\|h\|
 \sum_{j=v}^{s+d-1}\sum_{l\text{ present at }j}\frac{a_l}{R_l q_{lt}} .
\]
If the rightward intervals contain masses let $w$ be the smallest level there. Among terms crossing $v$, choose the one with rightmost end. Every mass used in this coefficient lies between $v$ and that end, regardless of which term supplied it. The farthest-reaching interval therefore crosses the level-$w$ mass, so the common maximum reach is $\le R_w$ even for unmarked $v$. At level $l$ count only terms reaching a mass of that level. The contribution is bounded by
\[
 C a_l(1+b_l)\sum_{t\le l} k_t 2^{(l-t)/4}\min(2^{t-l},2^{w-l})
 \le C a_l(1+b_l)b_l\,2^{-(l-w)/2},
\]
splitting at $t=w$. This sums to a constant. Since $e^{x_v}-e^{x_{v-1}}\le\lambda_v e^{x_v}$ and the first jump is bounded, summation by parts gives $\sum_v e^{x_v}(u_{v-1}-u_v)\le CE$. Thus $|\dot E|\le CE$.

When the states agree to the right of $p$, $E(0)\le Ce^{x_{p-1}}$ by bounded increments, while $E(t)\ge e^{x_j}u_j(t)$ by monotonicity. Apply this with an arbitrary state and its conjugate by a unitary on the left. Taking the supremum controls the operator-norm change of a time-evolved right test under this conjugation. Reflection is allowed since at fixed span ends and starts correspond bijectively. Haar average the two exterior unitary groups in turn. The normalized partial trace projection of an evolved $A$ to an interval therefore has error
\begin{equation}\label{eq:lr}
 C\|A\|\min(1,e^{C|t|-cD})
\end{equation}
when omitted sides are at mass distance at least $D$ from its support.

\subsection{Deletion conditional on all previous filters}
Double the sites, set $T=(U_1-U_2)V_1/2$ and let $D$ initially be the doubled log weight. Its mean of $T$ is half the covariance. Carry a product $F$ of strictly positive filters on disjoint intervals missing the tests, initially $I$. Each is invariant under exchanging its two copies. Put
\[
 Z_F=\Tr e^D F,\quad \sigma=F^{1/2}e^DF^{1/2}/Z_F,\quad R(D,F)=\Tr\sigma T.
\]
All deletions are matched across copies. In particular the swap symmetry here is simultaneous exchange on the whole support of each filter. No product structure between the copies is required of a filter. If a separating cut crosses neither a remaining term nor a filter interval, exchanging prefix copies shows $R=0$.

Enter level $I$ with $\lfloor n/R_I\rfloor$ consecutive cells of $R_I$ cuts. At any level $i$ give every cut of each entering cell fresh level-$i$ mass. Keep these masses permanently. Retire end guards as specified below. Call the other cells live until discarded, including spacers and successes. Only live successes descend to the next level, each as two half cells. A trial deletes on success precisely the \emph{remaining} doubled band-$i$ terms crossing any cut of the trial cell. Call their sum $W$. There are at most $R_i+d$ starts per span, so $\|W\|\le Ck_i$. Failure leaves $D$ unchanged. A successful deletion persists even if its cell later dies. Recompute $W$ in each branch. On descent every still present term crossing a retained cut has smaller band, because all previous successful deletions there persist. These rules preserve the mass hypothesis above, also along $D-\theta W$ for $0\le\theta\le1$. Since finer masses have yet to be assigned, the trial cell and $W$ lie within a numerical radius of its central cut ($\le3R_i+1$ sites and mass $\le2\epsilon/R_i$ per cut).

Keep the following invariant. No live cut divides a filter interval. On a segment from any live cut to any site, count each encountered filter's full $\log\cond$ at first contact. The sum is at most $\eta$ times the \emph{spent} mass along that segment, a subset of permanent mass. Count the starting cut in either direction. Live cells have spent none of their fresh mass. Here $\eta>0$ is a small numerical constant. More precisely a segment from cut $j$ to site $s\le j$ uses cuts $s,\ldots,j$, and to $s>j$ uses $j,\ldots,s-1$. Radii below use this convention, so that the two ways of measuring from a cut or a neighboring site differ by at most a bounded jump.

For $k=k_i>0$ use the transport of \cite[Proposition 15(a), (6)--(7)]{capel},
\[\begin{gathered}
 e^{D-W}=Q e^D Q^*,\quad Q=Q_1,\quad Q_0=I,\quad Q'_\theta=B_\theta Q_\theta,\\
 B_\theta=-\tfrac12\int_\R f(t)e^{it(D-\theta W)}W e^{-it(D-\theta W)}\,dt ,
\end{gathered}\]
where $f(t)=(2/\pi)\log[(e^{\pi|t|}+1)/(e^{\pi|t|}-1)]$. This positive probability density has exponential tails. Expanding in odd exponentials and using the partial fractions of $\tanh$ gives transform $2\tanh(\omega/2)/\omega$. In an eigenbasis the anticommutator with $B_\theta$ therefore gives the divided-difference derivative of the exponential, proving the identity. Empty deletions may succeed deterministically.

Project $B_\theta$ to the interval of full mass radius $h+H_0$ around the central cut, $h=0,1,\ldots$, clipping at the ends. Choose numerical $H_0$ to include $W$ with room to spare. By \eqref{eq:lr}, splitting the time integral at small constant times $h$, the error is $\le Cke^{-ch}$. For an operator in this interval conjugation by $F^{1/2}$ costs at most $e^{C\eta(h+1)}$ by the invariant in both directions. Apply that estimate to successive projected \emph{differences} of generators. Summing with $\eta$ sufficiently small gives conjugated norm $\le Ck$ and error $\le Cke^{-ch}$ with decreased $c$. For $P=F^{1/2}QF^{-1/2}$ and $P_h$ obtained from the projected equation by the same conjugation, variation of constants yields
\[
 \|P^{\pm1}\|,\ \|P_h^{\pm1}\|\le e^{Ck},\qquad
 \|P-P_h\|\le Cke^{Ck-ch}.
\]
The supports of $P_h$ are contained in the nested intervals enlarged by all filter intervals touched. The estimates persist for $M=P^*P$, $M_h=P_h^*P_h$, changing constants.

With $s=e^{-Ak}$ split
\[
 I=sM+J_0+\sum_{h\ge1}J_h,\quad
 J_0=I-sM_0-\sum_{h\ge1}\gamma_h I,\quad
 J_h=\gamma_h I-s(M_h-M_{h-1}).
\]
Choose $\gamma_h=C_1 k e^{-(A-C_2)k-ch}$ dominating twice the subtracted norm, $\|M_0^{\pm1}\|\le e^{C_2 k}$. Fix $C_1,C_2,c$ then $A$ so $\sum\gamma_h\le(1-e^{-(A-C_2)k})/4$ by $x\le e^x-1$. For $h>0$ the spectrum of $J_h$ lies in $[\gamma_h/2,3\gamma_h/2]$. For $J_0$ it lies between $3(1-e^{-(A-C_2)k})/4$ and $1-e^{-(A+C_2)k}$. All condition numbers are bounded even as $k\to0$.

Take probabilities $q=s\Tr\sigma M=s Z_F(D-W)/Z_F(D)\ge e^{-Ck}$ and $q_h=\Tr\sigma J_h$. They sum to one, with total failure probability $\le Ck$ and $q_h\le C\min(k,1)e^{-ch}$ for $h>0$. Call a shell safe when its enlargement misses both tests. Exactly,
\begin{align}
 R(D,F)={}&qR(D-W,F)+\sum_{h\ {\rm safe}}q_h R(D,F^{1/2}J_h F^{1/2})\notag\\
 &+s\Tr\sigma P^*[P,T]+\sum_{h\ {\rm unsafe}}\Tr\sigma J_h T .\label{eq:rec}
\end{align}
Indeed the success numerator uses $P^*TP$, and safe sandwiches commute with the tests. Disjointness from $W$ alone would not allow moving $T$ through $Q$.

\begin{example}[A deletion error]\label{ex:delete}
On four spins take $G=aX_1 X_2+bZ_1Z_2+d Z_3Z_4+w Z_2 Z_3$ with $a,b,d>0$. Delete the last bond by the single-copy transport. The new mean of $Z_1 Z_4$ is zero. Yet the old mean of $Q^*Q Z_1 Z_4$ has nonzero cubic term in $w$.

Indeed fix $s=Z_1Z_2,y=Z_3,z=Z_4$ and use logical $X=X_1X_2,Z=Z_2$. The nonscalar log is $aX+tZ$, $t=wy$, and the test is $szZ$. With $r=\sqrt{a^2+t^2},f=\tanh(r)/r$ the inverse transport satisfies
\[
 Q'(t)=-Q(t)[fZ+(1-f)t(aX+tZ)/r^2]/2
\]
by resolving the forward generator parallel and perpendicular to the field. Put $u=\tanh(a)/(2a)$, $v=(1-2u)/(2a)$. Comparing coefficients gives
$Q=I-utZ+t^2(u^2 I-vX)/2+t^3(\xi Z-uv XZ/6)+O(t^4)$
with real $\xi$. Thus $Q^*[Q,Z]=-vt^2XZ-4uvt^3X/3+O(t^4)$. The mean of $XZ$ vanishes, and averaging over the sectors gives $-4uv\tanh(a)\tanh(b)\tanh(d)w^3/3+O(w^4)$ for the spurious mean. This is the commutator in \eqref{eq:rec}.
\end{example}

If $D_*$ is distance from the center to the nearer test, the second line costs $Ce^{-cD_*}$. For large $D_*$ choose $h$ near $D_*/2$ so $[P_h,T]=0$. Use $2s\|P\|\|P-P_h\|$ and enlarge $A$ if necessary. Unsafe shells require $h+H_0\ge D_*$ and their raw numerators cost at most $\|J_h\|$. Use a constant for bounded distances. After charging this error, unsafe branches have zero continuing trace. For counting, draw their actual shell and perform the same losses, then continue with deterministic successes. No conditioning on safety is used.

On safe failure merge the enlarged interval into one filter. Its log condition number is bounded by the touched sum plus a numerical constant, hence by $C\eta(h+1)+C$. Discard all live cells whose closed site footprints meet the enlargement. A fully traversed cell costs $a_i$ of mass. Extensions along old intervals have no internal live cuts, so at most $C(1+h)/a_i$ cells are hit. On each side discard also the nearest $\lceil C'(1+h)/a_i\rceil$ live cells or all if fewer, marking only these additional cells' fresh mass spent. From any remaining live cut a segment first reaching the new filter crosses this full allowance on its own side. Choose $C'$ large compared to $1/\eta$ to pay the whole new weight. Untouched weights are covered by old spent masses, disjoint from the new allowance. This restores the invariant even if the segment stops at first contact. The loss consists of at most
\[
 D_i(h)=\lceil C_3(1+b_i)^2(1+h)\rceil
\]
consecutive positions in the then live list including the trial cell. All bounds hold given the actual past, including deleted weak terms and filters of arbitrary total condition number. More explicitly, conditional on the history before a live trial,
\[
 \Pr(\text{success}\mid\text{past})\ge e^{-Ck_i},\qquad
 \Pr(\text{failure index }\ge h\mid\text{past})
 \le C\min(k_i,1)e^{-ch}\quad(h\ge0).
\]
The partial traces used for localization commute with simultaneous exchange of copies. Thus the projected evolutions, enlarged shells and new sandwich filters preserve the required exchange symmetry. A previously deleted term has zero coefficient in all subsequent transports. In particular, if $k_i=0$ a trial causes neither loss nor error. The choice of $\eta$ uses only real-time localization, $A$ is fixed after conjugation and the discard constant after $A$. None depends on $C_0$ or the number of levels.

\subsection{Survival and endpoint errors}
Rank the $N$ eligible cells once after guard removal. If $S$ counts successful centers still live at level end, we claim, for $0<p\le p_*$ numerical,
\begin{equation}\label{eq:survive}
 \E(e^{-pS}\mid\text{entering history})\le e^{-p\alpha_i N},
 \qquad\alpha_i=e^{-C_4 b_i}.
\end{equation}
For $b_i\le b_*$ small try each rank in order while live. Then $S\ge N-\sum_{\rm failures}D_i(h)$. Each conditional exponential loss moment is $\le1+Cpk_i$ by $e^x-1\le xe^x$ and the shell tail, for $p_*$ small. Iterate and use $1-Ck_i\ge e^{-C_4 b_i}$.

Otherwise mark ranks $1,1+g,\ldots$ at stride $g=\lceil C_5(1+b_i)^3\rceil$. Try marked ranks in order when live, retaining spacers. Count skipped marks as virtual successes. In a connected component of finally deleted original ranks before dropping spacers, every deletion contributing there lies wholly there, since gaps it straddled were already deleted. With $f\ge1$ failures the number of erased marks is at most
\[
 1+\left\lfloor\sum D_i(h)/g\right\rfloor
 \le f+\sum_{D_i(h)>g/2}D_i(h)/g .
\]
For $f=1$ separate the two sizes, otherwise use $1+f/2\le f$. Thus $S$ dominates the sum of actual and virtual success indicators less these large penalties. At each marked trial the conditional moment of minus $p$ times this gain is at most
\[
 1-(1-e^{-p})e^{-C k_i}+
 \sum_{D_i(h)>g/2}q_h(e^{pD_i(h)/g}-1)\le1-cpe^{-C k_i}.
\]
Indeed $D_i(h)/g\le C(1+h)/(C_5(1+b_i))$ and the tail starts at $h\ge c'C_5(1+b_i)$. It costs $\le Cp e^{-c'' C_5(1+b_i)}$. Fix $C_5$ large since $k_i\le b_i$. Virtual successes obey the bound too. Iterate over $\lceil N/g\rceil$ marks and take $C_4$ large using $b_i>b_*$. This proves \eqref{eq:survive}.

For $y\ge1$ retire the first and last $m_i=\lceil C_6(1+b_i)^2(y+I-i+1)\rceil$ entering cells, all if they meet. Keep their mass. Count trial distances from both ends of the original entering list. Each further rank adds at least $a_i$ to the one-sided distance even after discards. Summing both exponentials in \eqref{eq:rec} bounds the error per history per level by
\[
 C e^{-c m_i a_i}/(1-e^{-c g a_i})\le C e^{-c'y-(I-i)}
\]
for $C_6$ large, with $g=1$ for small $b_i$. The reversed marks have the same spacing regardless of alignment. The denominator stays uniformly positive since $g a_i$ is bounded below in both regimes. The ranks here refer to positions before any losses in the level, so discarding cells never shortens the measured distances. Each error is weighted only by probability of reaching its node. The expected path sum is $\le Ce^{-c'y}$. Shell sums converge absolutely. A live success at level zero kills the continuing numerator by prefix exchange.

For extinction from $N$ entering cells use the bound $\min(1,e^{A_i-p_iN})$, where $p_0=p_*\alpha_0$, $A_0=2m_0p_0$ and
\[
 r_i=\min(p_*,2p_{i-1}),\quad p_i=\alpha_i r_i,\quad
 A_i=2m_i p_i+\frac{r_i}{2p_{i-1}}A_{i-1}.
\]
At level zero use $\1_{S=0}\le e^{-p_*S}$. For $2S$ descending cells raise the capped bound to power $r_i/(2p_{i-1})$ and use \eqref{eq:survive} with $(N-2m_i)_+$. Iteration gives
\[
 \frac{R_I A_I}{p_I}=2\sum_{i=0}^I R_i m_i e^{C_4\sum_{j=i+1}^I b_j},\qquad
 \frac{R_I}{p_I}=p_*^{-1}\max_{i\le I} R_i e^{C_4\sum_{j=i}^I b_j}.
\]
Since $z_I=\max_{i\le I}(C_0\sum_{j=i}^I b_j-\delta(I-i))$, choose $C_0\ge C_4+2$ to absorb $(1+b_i)^2$. The residual series $\sum_{t\ge0}(1+t)2^{-t/2}$ converges. The displays are bounded respectively by $C(y+1)\Lambda$ and $C\Lambda$ for $\Lambda=R_I e^{z_I}$. For large $n/\Lambda$ take $y=\gamma n/\Lambda$ with small numerical $\gamma$, leaving extinction exponent at most $-p_I n/(2R_I)$ including rounding. For smaller ratios use a constant. This proves Lemma~\ref{l:mix}.

\subsection{Adding the scales back}
Two exterior changes give four partitions $Z_{uv}$. Attach controlling classical bits with weights $e^{xu+yv}$, $x+y=\log(Z_{00}/Z_{11})$, $x-y=\log(Z_{01}/Z_{10})$. Their signs have covariance $\tanh(\frac14\log(Z_{00}Z_{11}/(Z_{01}Z_{10})))$. Lemma~\ref{l:mix} bounds the mixed log difference by $Ce^{-cn/\Lambda}$ once the covariance bound is $\le1/2$. One bit gives the mean comparison used in Section~\ref{s:labels}.

For fields of curvature at most one throughout a real joint unit square, center at the origin. By Hessian positivity the real log increment is at most $(|x|+|y|)^2/2$. Trace H\"older as above bounds the entire centered partition ratio on the complex unit bidisc by $e^2$, also with a contraction inserted. Cauchy estimates keep the denominator within $1/2$ of one on a smaller numerical bidisc. Thus the log and normalized contraction mean have bounded third derivatives on a smaller square. A rectangular difference bounded by $\varepsilon$ for every small step $h$ gives mixed derivative $O(\varepsilon/h^2+h)$, hence $O(\varepsilon^{1/3})$ for small $\varepsilon$. This retains exponential decay without controlling field norms.

Fix a volume ceiling $N$. At each stage let $M$ be the supremum of onsite susceptibility over all allowed chains up to this ceiling with $\sum\|U_j\|^2=1$, including all dimensions and onsite fields. It is $\le N$ by variance and starts at one. Add bands in increasing order, using the final envelope for each prefix. Call $z_i\le1$ good, also the empty prefix at size one.

At a good band turn up its list by a factor $t\in[0,1]$. In $R_i$-site blocks group probes into $Y_j$ with squared norm sums of constituents $w_j^2$. Group new terms by starting block into $W_p$ on at most two blocks of norm $\le C k_i$. Differentiate the unnormalized curvature. Its $(p,j,l)$ term is the mixed field derivative of $\langle W_p\rangle$. To estimate it normalize $Y_j$ by $w_j\sqrt{M(t)}$, omitting zeros. All real tilts are onsite. Pair corners across the field farther from $p$, with the other field fixed at each value. The one-bit estimate and the derivative bound above, using the direct analytic bound nearby, give after restoring factors
\[
 C k_i M(t) w_jw_l e^{-c\max(|j-p|,|l-p|)} .
\]
Sum using $\sum_p w_{p+u}w_{p+v}\le\sum w_j^2$. Integrate for each list then take the supremum. Every fractional list is a scaling of an allowed list, and the bounded supremum of continuous functions is measurable. Thus $M(t)\le M(0)+C k_i\int_0^t M(v)\,dv$, a factor $e^{Ck_i}$.

For a maximal bad run $a,\ldots,b$ let $s=R_{a-1}$ or one if $a=0$, $k=\sum_a^b k_i$, and $M_-$ the previous bound. For one $s$-block put $U=Y/(w\sqrt{M_-})$. Extend the block by $H_1s$ sites both ways, clipping at ends, $H_1$ numerical and large. Drop new terms meeting it at norm cost $Ck$, since each span $d\ge s$ has at most $(2H_1+1)s+d$ relevant starts. Compare the increment for $xU$ with the pre-run increment by removing the two remaining new exteriors in turn. Where an exterior exists there is a full buffer crossed only by old terms. The two-bit comparison for the preceding good prefix costs a constant for every real $x$, zero for an empty prefix. Restore dropped terms by log Lipschitz continuity. For the post-run $f(x)=\log Z(G+xU)$,
\[
 f(x)+f(-x)-2f(0)\le x^2+C(1+k).
\]
Each centered increment is nonnegative and bounded by this sum. Apply Cauchy's estimate on the unit circle to $e^{-zf'(0)}Z(G+zU)/Z(G)$ using trace H\"older. Its second derivative gives $f''(0)\le e^{C(1+k)}$, at all onsite backgrounds. Normalize groups now by $w_j\sqrt{M_- e^{C(1+k)}}$. The two-bit mixed derivative estimate at prefix $b$ and curvature Cauchy--Schwarz nearby give row sum $\le C(1+R_b e^{z_b}/s)$. Hence the run costs a factor $\exp[C(1+k+b-a+1+z_b)]$. Finally
\[
 \sum_{i=0}^I\min(z_i,\delta)=C_0\sum_{i=0}^I b_i-(z_I-\delta)_+\le CK .
\]
There are at most $CK$ bad indices and each run ends with $z_b\le1+C_0\sum_{i=a}^b b_i$. Total log cost is $O(K)$. No per-band prefactor was charged at good indices. In particular the constant at $K=0$ remains one. Remove the volume ceiling.

For length $\ell$ probes separate starts modulo $\ell$ and block in each alignment, padding with trivial sites. A span $d$ starting at offset $v$ crosses $\lfloor(v+d)/\ell\rfloor$ block boundaries. Summing these numbers over $0\le v<\ell$ gives $d$, so the blocked per-start envelope costs at most $K$. Apply the onsite result and combine by the seminorm triangle inequality and scalar Cauchy--Schwarz. This proves \eqref{eq:susc}.

\section{Two exponential factors and stationary windows}\label{a:window}
Here constants may depend on a bounded first-moment envelope $K_*$. In a nearest-neighbor chain suppose logs $H,J$ agree across a buffer of $d$ cells, with bond norms at most $K_*$ there. Allow independent left and right changes to either or both logs exterior to the buffer, indexed by $a,b\in\{0,1\}$. For
$Z_s=\Tr e^{sH}e^{(1-s)J}$, $N_s=Z(H)^s Z(J)^{1-s}$, use subscripts $ab$ to denote the choices. We claim for $0\le s\le s_0(K_*)$,
\begin{equation}\label{eq:two}
 |Z_{11}Z_{00}-Z_{10}Z_{01}|\le Ce^{-c\sqrt d}(N_{11}N_{00}+N_{10}N_{01}).
\end{equation}

\paragraph{Separated deletions.}
Compare assignments $(11,00)$ and $(10,01)$ in doubled space. Add $2K_* I$ to each selected doubled bond in both logs so its weight $W$ lies between 0 and $4K_* I$. Both sides scale equally, including the normalizing majorants. In particular we seek an absolute estimate in units of the separate partitions. The two-log overlap itself can be arbitrarily small. Deleting any nonempty subset of selected bonds in both logs equates the paired traces by exchanging the right copies at one deletion. Thus we may replace each trace by its alternating sum over subsets.

For either log $D_\lambda=D_0+\lambda W$ use the transport in Appendix~\ref{a:scale} with generator
$B_\lambda=(\sigma/2)\int f(t)e^{it\sigma D_\lambda}W e^{-it\sigma D_\lambda}\,dt$
for $\sigma=s,1-s$. The inverse of the insertion deletes by congruence. With several deletions take a fixed order, using the current log after the preceding deletions in each transport. The restricted neighborhoods do not meet other deleted bonds, so each restricted operator is independent of the subset of earlier deletions. Its singular values lie in $[e^{-2K_*\sigma},1]$ and its distance from $I$ is $\le2K_*\sigma$ by $0\le B_\lambda\le2K_*\sigma I$ and the inverse equation. Restricting to the $h$-neighborhood of the bond costs $Ce^{-ch}$, uniformly in earlier cuts. Indeed Duhamel comparison at the two boundary bonds uses the commutator with the restricted evolution. In the onsite interaction picture iteration over overlapping bonds gives at most three next choices, of weight at most twice their norms, with ordered volumes $|t|^j/j!$. This follows by differentiating a commutator, removing the homogeneous commutator by a unitary and iterating the remaining Jacobi term. Reaching an edge takes $h-O(1)$ steps. Weighting steps by $e$ gives $C\min(1,e^{C|t|-h})$ for the evolution error. Split the kernel integral at $h/(2C)$ and integrate the inverse equation.

Choose $m$ such neighborhoods disjoint with an unused cell between, interior to the buffer. Call the restricted deletions $P_j,R_j$ respectively. For $R_j$ use also a contraction $S_j$ within $\epsilon$ by replacing $f$ by a smooth compactly supported probability density close in $L^1$. Then $\|[H,S_j]\|\le C_{K_*,\epsilon}$. Indeed integration by parts against the smoothed kernel bounds the commutator of the generator with its restricted log by $\|W\|\|f_{\rm sm}'\|_1/2$. Only a fraction of $W$ and two edge bonds are missing in passing to $H$. Integrate the commuted inverse equation.

Write $E=e^{sH},F=e^{(1-s)J}$ now for doubled logs, $D_j=P_j^*R_j$. For a subset $U$ the restricted trace is $\Tr F D_U^* E D_U$ using the product on $U$. Telescoping contractions and Schatten H\"older at $p=1/s$, $p'=1/(1-s)$ cost $Cm e^{-ch}$ times the doubled majorant per subset. The alternating sum applies the product of maps
\[
 X\longmapsto (I-D_j^*D_j)X+D_j^*[D_j-S_j,X]+D_j^*[S_j,X]
\]
to $E$. The identity behind this decomposition is $X-D_j^*XD_j=(I-D_j^*D_j)X+D_j^*[D_j,X]$. The first two terms cost $1-e^{-4K_*}$ and $4K_*s+2\epsilon$ in Schatten $p$ norm. Commute last-type derivations through other indices onto $E$, keeping their own multipliers to the left. For $k$ distinct indices the iterated commutator has norm $\le(sC_{K_*,\epsilon})^k\|E\|_p$. Indeed $[S_i,[S_j,H]]=0$ for $i\ne j$ by separation. Duhamel gives only first insertions in $k!$ orders of simplex volume $1/k!$, using exponents $p/a$ on $e^{asH}$. For clarity, with $k$ last-type choices the other terms are bounded using left and right multiplication by contractions and the displayed norm costs. The separated commutators act only on $E$ and no index repeats. Summing the binomial expansion therefore costs at most
\[
 (1-e^{-4K_*}+4K_*s+2\epsilon+s C_{K_*,\epsilon})^m\|E\|_p.
\]
Choose $\epsilon<e^{-4K_*}/8$, then $s_0$ small. The total relative bound is $(1-e^{-4K_*}/2)^m+C2^m m e^{-ch}$. Use $m=\lfloor a\sqrt d\rfloor$, $h=\lfloor d/(8m)\rfloor$ with $a$ small, and H\"older for small $d$. At $s=0$ commutators of $I$ vanish. This proves \eqref{eq:two}.

\paragraph{Summing spans.}
Write $T_s(G,A)=\partial_z^2\log Z_s(G+zA/\sqrt s,G)|_0$. When adding span $r\ge2$ in increasing order, for onsite $A=\sum A_i$,
\begin{equation}\label{eq:stage}
 |\Delta g_G(A,A)|+|\Delta T_s(G,A)|\le Crj_r\sum_i\|A_i\|^2,\qquad 0<s\le s_0.
\end{equation}
Interpolate that span, block $r$ sites and group probes by cell. Normalize two groups $U,V$ by the Euclidean norms of their constituent norms and center at the intermediate base. The new terms from cell $p$ give a third mark $W$ on $p,p+1$ after dividing by $rj_r$. Omit zero groups. Consider
\[
 f(a,b,c)=Z_s(G+cW+(aU+bV)/\sqrt s,G+cW)/Z(G).
\]
For the static version put the unscaled fields in the second log at $s=0$. The real majorant $N_s/Z(G)$ is at most $\exp(|c|+C(|a|+|b|)^2)$ by putting $cW$ in last and using \eqref{eq:susc} on all onsite tilts. This bounds $|f|$ with real parts on complex discs by $\|e^{D+iH}\|_p\le(\Tr e^{pD})^{1/p}$ from product formula and H\"older. A smaller fixed polydisc has $|f-1|\le1/2$ and uniform log derivatives through order four. A largest gap between marks has size $\ge D/2-O(1)$ with $D=\max(|i-p|,|j-p|)$ for probe cells $i,j$. For each assignment of real parameters the centered majorant is bounded and the normalized trace is at least $1/2$ on the smaller cube. Only here do we pass from \eqref{eq:two} to logs. The log differs from the sum of the two separate logs by $Ce^{-c\sqrt D}$. The third mixed difference kills the sum. Use step proportional to $e^{-c\sqrt D/4}$ and fourth derivative control. The resulting $Ce^{-c'\sqrt D}$ sums over both offsets. Restoring factors and summing over $p$ uses Cauchy--Schwarz as in Appendix~\ref{a:scale}. This proves \eqref{eq:stage}, including the individual mixed derivative bound for one marked interval.

For fixed probe spans $\le l$ block $\max(r,l)$, allow marks to extend one cell, and apply \eqref{eq:susc} by span. Static constants can depend on $l$, and for $T_s$ here also on fixed $s$. Normalized tilts raise the envelope by a bounded amount while the untouched gap retains its bound. For fixed ranges the same largest-gap argument for up to four local marks gives summable decay of mixed log derivatives in diameter using one further Cauchy derivative. Bulk convergence at fixed offsets follows by the bit comparison on real tilted increments, followed by finite differences. Summation yields locally uniform convergence per site through order four in finite coordinates.

For general bases truncate by \eqref{eq:stage} in the static version uniformly on compact sets by finite nets. Probe truncation costs $O(l^{-1/2})$ on the unit ball of $\mathcal B$ by \eqref{eq:susc} and the seminorm triangle inequality. Hence normalized open Hessians converge in bilinear norm uniformly on compact sets. Gradients at zero converge in dual norm by complete-start counting. Integrate on segments twice. Continuity follows on each convergent sequence with its limit, so pressure is Fr\'echet $C^2$. Slot derivatives give consistent stationary marginals by spatial averaging of open expectations.

\paragraph{High frequencies.}
In an eigenbasis of $\rho_G$ with eigenvalues $p_i$ put mass
$L(p_i,p_j)|\bar A_{ij}|^2$ at $\lambda=|\log p_i-\log p_j|$, where $L$ is the logarithmic mean. This measure $\mu$ has total $g_G(A,A)$. Ordered differentiation gives
\[
 T_s=\frac2s\int_0^s(s-u)\Tr\rho_G^{1-u}\bar A\rho_G^u\bar A\,du\le s\Var_{\rho_G} A .
\]
For $\lambda\ge1/s$ integrate the larger weight times $e^{-u\lambda}$ up to $s/2$ to obtain $\mu[1/s,\infty)\le2T_s/(1-e^{-1/2})$. At fixed span cutoff $l$ the double commutator $\rho_G([A,[-G,A]])=\int\lambda^2\,d\mu$ is bounded by $4\sum_{r\le l}r^2j_r\sum_i\|A_i\|^2$ for onsite lists, by summing squared norms of intersecting groups. The variance multiplier $(\lambda/2)\coth(\lambda/2)\le1+\lambda/2$ now bounds the cutoff variance. Thus \eqref{eq:stage} gives
\[
 T_s\le(s C_l+C\sum_{r>l}rj_r)\sum_i\|A_i\|^2 .
\]
Fix the envelope, choose $l$ then $s$. Fixed-span probes reduce to onsite lists by residue blocking in each alignment, using the triangle inequality for the square root of the tail mass. For $G=G_n(x)$, $A=G_n(v)/\sqrt n$ truncate $v$ using \eqref{eq:susc}. This proves tightness uniformly in $n$ for the fixed pair.

Divided differences for $\psi(t)=\sqrt{\rho_{G+tA}}$ give
$\|\psi'(0)\|_2^2=\int\tanh(\lambda/4)\,d\mu/\lambda$
with multiplier $1/4$ at zero. This stays positive uniformly for large $n$ if $g_x(v,v)>0$. The Hilbert--Schmidt Taylor remainder is uniformly $O(t^2)$. Indeed $e^{(G+z\bar A)/2}/\sqrt{Z(G)}$ in squared Hilbert--Schmidt norm and the absolute centered partition ratio are bounded on a fixed disc by $e^{C|z|^2}$ by real curvature and complex H\"older. Use Cauchy on a smaller disc with bounded inverse square root of the ratio. Thus for fixed small $t>0$,
$\|\rho_{G+tA}-\rho_G\|_1\ge\|\psi(t)-\psi(0)\|_2^2\ge ct^2$.
For the first inequality test the difference of squares against the sign of the difference and take diagonals in its eigenbasis.

\paragraph{Recovering open states.}
Cut out an internal $n$-interval by deleting all terms crossing either boundary once, of total norm $\le2K_*$. Signed transport gives $Q\rho Q^*=\alpha\rho_{\rm cut}$, $\|Q^{\pm1}\|\le e^{K_*}$, $e^{-2K_*}\le\alpha\le e^{2K_*}$. For any $\epsilon>0$ approximate $Q$ within $\epsilon$ on two radius-$m$ boundary neighborhoods uniformly on a compact interaction segment, $n>2m$, exteriors at least $m$. To see this, truncate the transported observable at span $l$ at cost twice the crossing tail. For real evolution of each remaining term use internal evolution on its interval and iterate the Duhamel error over terms exiting the interval, enlarging to the hull at each exit. The exit norm sum is at most $2K_*$ at every stage. After $k$ exits the remainder costs $\|O\|(4K_*|t|)^k/k!$. On bounded times choose $k$ large, then discard exits longer than $L$ by replacing one exit sum by twice the crossing tail, uniformly small by compactness. For $m>l+kL+2$ the remaining internal evolutions agree with the restricted ones. Truncate kernel time by integrability and integrate the transport equation. The two restricted insertions give $Q_m(z)$ continuous in the interaction $z$, with the same inverse bound. The argument also proves bulk norm convergence of real evolutions.

Average unnormalized outputs over positions before taking ambient volume to infinity. The exact middle numerator is an average scalar times the open state. Its approximation differs by at most $2e^{K_*}\epsilon$ in trace norm. After normalization the map
\[
 \sigma\mapsto \Tr_{\rm ends}(Q_m(z)\sigma Q_m(z)^*)/\Tr(Q_m(z)\sigma Q_m(z)^*)
\]
recovers the open state within $C\epsilon$ from the stationary $R=n+2m$ window. It is Lipschitz in $\sigma,Q_m$ by telescoping and the inverse bound. Compare $z=x,x+bv/\sqrt R$. The averaging here is over the input windows of the original open Gibbs matrix. Placing the same two restricted transports at every such position makes the unnormalized operation linear, so the averaged input tends to the stationary marginal by the pressure gradient limit. Choose small $b$, then $\epsilon\ll cb^2$, then $m$, and let $R\to\infty$ using $t=b\sqrt{n/R}$. The operator change tends to zero. Larger $b$ reduce by tracing down to a fixed smaller fraction of the window (the small-$t$ estimate is uniform). This proves discrimination.

\paragraph{Identifying the gauge.}
Let interactions $H,G$ give the same state $\omega$. The bulk evolutions $\alpha_D^t(U)=\lim e^{-itG_n(D)}Ue^{itG_n(D)}$ are isometric groups by the exit estimate and approximation, preserving $\omega$ by spatial averaging. Their local derivatives are the absolutely convergent commutator sums by integration. Smear a local $Y$ under $\alpha_H$ with $k_\epsilon(t)=(\pi\epsilon)^{-1/2}e^{-t^2/\epsilon}$ to obtain $A$. Shifting to $k_\epsilon(t-z)$ bounds $\alpha_H^z(A)$ by $e^{1/\epsilon}\|Y\|$ on $0\le\Im z\le1$ also in finite volume. Finite cyclicity and bulk approximation give $\omega(C\alpha_H^i(A))=\omega(AC)$ for every quasi-local $C$.

Average the finite $G$ expectations of $\alpha_H^z(A)\alpha_G^z(U)$ for local $U$ over common translates. H\"older on the two powers $\Im z,1-\Im z$ of the $G$ density bounds the strip functions uniformly. Bottom and top limits are $\omega(\alpha_H^t(A)\alpha_G^t(U))$ and $\omega(\alpha_G^t(U)\alpha_H^{t+i}(A))$ by cyclicity, hence equal. Edge convergence is locally uniform. Apply the maximum principle to differences times $e^{z^2}$ on expanding rectangles. The closed-strip limit glues to a bounded entire periodic function by Morera and is constant. Let $\epsilon\downarrow0$ and use invariance to get $\omega(\alpha_H^t(Y)(\alpha_G^t(U)-\alpha_H^t(U)))=0$.

If $\omega(C^*C)=0$, then $\omega(A^*C^*CA)=\omega(C^*CA\alpha_H^i(A^*))=0$ by Cauchy--Schwarz. Density gives this for all local unitary conjugations. Haar averaging on growing intervals converges in norm to product trace times identity by local approximation. Thus positive partial traces onto each finite interval vanish and converge in norm to $C^*C$. Faithfulness and the pairing imply equality of evolutions. Equality of generators makes the sum of difference terms meeting an interval commute with its full algebra. Tracing away the exterior leaves a scalar within $2K(H-G)$ of its internal sum. Divide by length and take arbitrary stationary expectations. The converse follows by integrating stationary derivatives. This completes Lemma~\ref{l:detect}.

\section{Limit of arbitrary signed block tests}\label{a:signed}
We prove Lemma~\ref{l:signed}. Align $r$-cells with $I$ and normalize probe groups by $\sqrt r$. Straddling probe terms at the seams cost $O_v(r^{-1/2})$ by their norm and the summable largest-gap bound of Lemma~\ref{l:sort}. At each fixed offset cut the two background joins at cost $O(K)$ by an extra bounded insertion on the centered disc. Dominated summation removes all exterior groups. The isolated functional is therefore $\Tr W\rho''(0)$ up to $o(1)$ uniformly, with $\rho(t)$ the normalized exponential at tilt $tG_r(v)/\sqrt r$. As in Appendix~\ref{a:window} its analytic square root has uniformly bounded Hilbert--Schmidt norm on a small disc. Squaring gives a uniform trace norm third derivative bound, so divided symmetric differences have error $O(|t|)$. At fixed real tilt trace change is bounded by integrated BKM speed by testing contractions. This costs $O(\sqrt r(K+\|\text{onsite error}\|))$ for interpolation to product by \eqref{eq:susc}. Shrinking the step last proves the extra-rate assertion.

In general split into $k\to\infty$ almost equal pieces so slowly that $k(K+r^{-1/2})\to0$. The removed log at each fixed tilt has norm $o(1)$, including straddlers. The normalized tilt on piece $i$ of length $d_i$ has parameter $b_i t$, $b_i=\sqrt{d_i/r}$. We analyze the tensor product directly.

\paragraph{A finite set of frequencies.}
On each piece write $A=G_{d_i}(v)/\sqrt{d_i}$, $E=\sqrt{\rho(0)}$, $D=(\sqrt\rho)'(0)$. In an eigenbasis of $\rho(0)$ put mass $|D_{ij}|^2$ at $x=\log p_i-\log p_j$, using local matrix indices. Then
\[
 D_{ij}=\sqrt{p_j}\frac{e^{x/2}-1}{x}\bar A_{ij}.
\]
At product the limiting symmetric measure $\nu$ is finite atomic. Indeed decompose each centered local term by log differences on its support. Disjoint translates have zero product pairing at each frequency, by centering at zero and zero diagonal elsewhere. Only bounded offsets remain in the column-weighted sum of squares per site. Multiply by the squared displayed factor with value $1/4$ at zero. Equivalently multiply BKM mass by $\tanh(x/4)/x$.

The mixed derivative of the two exponentials of Lemma~\ref{l:sort} for normalized probes integrates
\[
 k_s(x)=1-\frac{\cosh((s-1/2)x)-1}{\cosh(x/2)-1},\qquad k_s(0)=4s(1-s)
\]
against the piece measure, by multiplying the exponential divided differences and centering. By \eqref{eq:sorted} this tends to the product value. Compactify $|x|$ by infinity where $k_s=1$ for $0<s<1$. At $s=1/2$ total mass converges. Twice differentiating any subsequential limit in interior $s$ gives up to sign the bilateral Laplace transform of the symmetric finite part weighted by $x^2/(\cosh(x/2)-1)$, positive also at zero. Exponential domination on compact substrips permits analytic continuation. Fourier uniqueness identifies the finite part and total mass excludes escape. This holds uniformly over pieces by the sequence criterion.

\paragraph{Observed algebra.}
In symmetric Fock space over the positive-mass atoms use normalized exponential vectors
$e(z)=e^{-\|z\|^2/2}\bigoplus_{k\ge0}z^{\otimes k}/\sqrt{k!}$,
and $W(u)e(z)=e^{-i\operatorname{Im}\langle u,z\rangle}e(z+u)$ with inner product linear in the second entry. Set $d_*=(\sqrt{\nu_x})_x$. Let $\mathcal L$ be the von Neumann algebra generated by Weyls on the real planes $i(c,e^{x/2}\bar c)$ for each pair $x,-x$, $x>0$, $c\in\mathbb C$, and $i\R$ at zero. We claim
\begin{equation}\label{eq:weyl}
 b=\sup_{T=T^*\in\mathcal L,\ \|T\|\le1}
 \left.\partial_t^2\langle e(td_*),T e(td_*)\rangle\right|_{t=0}.
\end{equation}
The right planes $i(e^{x/2}c,\bar c)$ and the same zero line generate exactly $\mathcal L'$. Indeed the transformation $(z,w)\mapsto(Cz+S\bar w,Cw+S\bar z)$, $S/C=e^{-x/2}$, $C^2-S^2=1$, sends the left planes to second axes and right planes to first axes. In position representation it is a real linear coordinate change and inverse transpose on momenta, implemented by change of variables with square root Jacobian. Here one may identify the occupation basis with normalized Hermite functions, where the creation and annihilation recurrences give position and momentum. Translations and modulations generate all operators on a full axis since commuting with both forces a translation-invariant multiplier. At zero one has the maximal abelian position multipliers on both sides. This proves the commutant assertion.

\paragraph{Approximating the generators.}
For smooth compactly supported $f$ with $f(-x)=\overline{f(x)}$ put
$M_{ij}=f(x)D_{ij}/(\sqrt{p_i}+\sqrt{p_j})$.
This is Hermitian and centered. The vectors $iME,iEM$ multiply $D$ entrywise by $if(x)/(1+e^{x/2})$ and by $e^{x/2}$ times that. Joint Gram matrices with $D$ converge by the measure convergence, realizing the indicated planes by interpolation.

For projections with $\Tr\rho P\to0$, $\|PD\|_2\to0$ uniformly. Relative entropy of $\rho(t)$ against $\rho$ is $O(t^2)$ by integrating tilted curvature. Binary data processing gives
\[
 u\Tr\rho(t)P\le Ct^2+\log(1+(e^u-1)\Tr\rho P).
\]
Let the probability vanish, then $u\to\infty$, then use root difference quotients as $t\to0$. Indeed the preceding bound gives $\|P\sqrt{\rho(t)}\|_2=o(1)$ at each fixed $t$, and the root Taylor error divided by $|t|$ is $O(|t|)$ uniformly. The multiplier for $ME$ is a Fourier integral of modular conjugations of $D$ with integrable density since the multiplier is smooth of compact support. Conjugating $P$ preserves its probability, so the same estimate holds for $ME$. Since $\|ME\|_2$ is bounded, apply it to $P=\1_{|M|>N}$. Spectral truncation and recentering cost $o(1)$ on both vectors by adjunction. Take $N\to\infty$ with $N^3\max b_i\to0$ by a diagonal choice for countably many dense parameters.

For any fixed word of left and right multiplication unitaries generated by these centered $i b_i M_i$, consider its piece matrix element between roots at $b_i t,b_i s$. Write $u_j$ for each skew generator without $b_i$ applied to $E$. The linear term vanishes since $\langle E,D\rangle=0$ and the generators are centered. The coefficient of $b_i^2$ is
\[
 -\tfrac12(t-s)^2\|D\|_2^2-\tfrac12\sum_j\|u_j\|^2
 -\sum_{j<l}\langle u_j,u_l\rangle+
 \sum_j(t\langle D,u_j\rangle-s\langle u_j,D\rangle).
\]
The root acceleration along $E$ is real and determined by normalization. This expansion uses operator order on Hilbert--Schmidt space also for right actions. Remainders sum to $O_{\rm word}((1+N)^3\max b_i)$ for fixed parameters. Since $\sum b_i^2=1$, multiplying yields the Weyl matrix element by the exponential vector formula, including its phase. Adjoints yield all word Gram limits. Even the right vacuum orbit is total since the right plane is a real form in each factor and the unnormalized exponential vector transform is entire.

\paragraph{Upper bound and recovery.}
For any sequence of left Hermitian contractions extract simultaneous matrix-element limits on this countable orbit including rational tilts. Gram convergence and the norm bound define a Hermitian contraction on the whole limit space. Exact commutation with right words passes to the form by testing enlarged words. Strong continuity and the commutant calculation put the limit in $\mathcal L$. In detail, if $R$ is any right word and $v,w$ are in the test orbit, the limiting form satisfies $B(Rv,w)=B(v,R^*w)$. It descends through any null relations since $|B(v,w)|\le\|v\|\|w\|$. This proves the assertion even for tests depending on all the pieces jointly. For any fixed rational step $t\ne0$ the limsup of the signed symmetric second difference is therefore bounded by the supremum of the same difference over contractions in $\mathcal L$.

For the converse we detail the bounded approximation. Given a self-adjoint contraction $T\in\mathcal L$, self-adjoint left Weyl polynomials $P$ approximate $T$ strongly on any finite set of vectors. Indeed they are weakly dense by the definition of the generated von Neumann algebra and symmetrization. The tuples of images form a convex subset of a finite direct sum, so weak closure equals norm closure there. The parameters can be chosen in the dense set by strong continuity. Direct this approximation by finite sets and accuracy. Then $(P\pm i)^{-1}\to(T\pm i)^{-1}$ strongly, by the resolvent identity tested on $(T\pm i)^{-1}\xi$ and the inverse bound one. Choose a real continuous cutoff $f$ of compact support equal to the identity on $[-1,1]$, with $|f|\le1$. Polynomials in the two resolvent functions approximate $f$ uniformly by Stone--Weierstrass on the one-point compactification. Hence $f(P)\to T$ strongly, even without a common bound on $P$.

Lift a fixed $P$ preserving adjoints and apply $f$ to the finite spectrum. Before this operation the norm is bounded by the sum of absolute coefficients. Uniform polynomial approximation of $f$ on that fixed interval and word convergence give convergence of the required matrix elements to those of $f(P)$. For a fixed step it suffices to approximate on $e(0),e(\pm td_*)$. This gives the reverse bound for the supremum at that step. Both suprema differ from their second-derivative versions by $O(|t|)$ uniformly, by testing the trace norm Taylor estimates against contractions. Take size to infinity first, approximation error to zero next and difference step to zero last. Uniform third derivative bounds also hold for limit vector expectations by direct differentiation. This proves \eqref{eq:weyl} and the lemma.

A Weyl cosine with nonzero displacement pairing and appropriate sign gives $b>0$. At frequency zero alone the position distribution is a unit Gaussian translated by $2t\|d_*\|$, giving $b=\kappa a$. The unrestricted vector second derivative has trace norm $2(1+\sqrt3)\|d_*\|^2$ by expanding sectors zero through two. For the transverse example only frequencies $\pm2h$ occur, giving the asserted upper bound. The larger vector algebra need not give the observed optimum.

\paragraph{An elementary reduction when only frequency zero remains.}
There is also a direct way to obtain $\kappa a$ without the algebra argument. It covers the small-defect use below. Suppose the piece curvatures tend to $a$ and the squared root derivative norms to $a/4$ uniformly over the pieces. The ratio $4\tanh(x/4)/x$ forces the derivative mass outside any neighborhood of zero to vanish. Cut into a fixed number $k$ of pieces first. Pinch each $D_i$ in bins of log eigenvalues of width $\epsilon$ with uniformly shifted origin. The expected squared error integrates $\min(1,|x|/\epsilon)$ against the derivative mass. Choose a good shift and send $\epsilon$ slowly to zero. Round $E_i$ to a scalar on each bin, normalize it and subtract the parallel component of the new $D_i$. All Hilbert--Schmidt errors are $o(1)$ since the root entries change relatively by $O(\epsilon)$. In a common eigenbasis write $X_i=2d/e$ with weights $e^2$ for the resulting entries $d,e$. Then $\E X_i=0$ and $\E X_i^2\to a$. These squares are uniformly integrable in the limit. Indeed the negative parts of the rounded $E_i\pm zD_i$ have Hilbert--Schmidt norm $O(z^2)+o(1)$ by comparison with the true positive roots at fixed small $z>0$. On $|X_i|>4/z$ one of the parts is at least $z|d|/2$, giving limsup tail second moment $O(z^2)$.

Before rounding, replace the second root derivatives by their parallel parts $-\|D_i\|_2^2 E_i$. The discarded vectors on the tensor product are mutually orthogonal, with bounded norms and weights $b_i^2$. This costs $O((\sum b_i^4)^{1/2})$ also for the state second derivative by Schatten H\"older. Now make the commuting replacements at cost $o_k(1)$ for fixed $k$. Differentiating the square of the tensor root gives trace norm, up to those errors,
\[
 \E\left|\left(\sum b_iX_i\right)^2-
 \tfrac12\sum b_i^2(X_i^2+\E X_i^2)\right|.
\]
Use independent coordinates and let $k$ grow sufficiently slowly by diagonal selection, retaining the tail estimates successively at $z=1/j$ for large integers $j$. Uniform integrability gives the weighted law of large numbers by truncation and the Lindeberg condition. The weighted sum tends to a centered normal of variance $a$ with convergence of second moments. The displayed value tends to $\kappa a$. The fixed-step comparison at the cuts applies as before, so this is a trace norm result against all contractions.

\section{Uniform relative error at small defect density}\label{a:rare}
We prove Lemma~\ref{l:rare}. The vacuum split and inverse excitation energy are familiar from local Schrieffer--Wolff transformations \cite[Section 4.4, (4.19)--(4.22)]{bdl}. Here a fixed-order absolute error could exceed the whole response. We control coherent amplitudes before estimating errors.

\subsection{Collecting creation columns}
Use $j_1=|u|$, $j_r=\|x_r\|$ for longer terms, $b=\sum rj_r\le|u|+2B$, $\eta=\sqrt{d/\delta}$. Each off-diagonal vacuum column has norm $\le j_r$. Cauchy over placements costs $\sqrt r$ and the square root of the length weight another $\sqrt r$. Minkowski gives
$\sum_T\ell_T|c_T|^2\le b^2$, and $|u|\le\sqrt D+2B$ by the singleton component. Always compute $D$ with the full list.

In the following construction $L$ truncates interactions in the Hamiltonian only. The columns used to rotate it are built from the full $c_T$, even on partial cells. On an interval $I$ of length $l\le M L_0$ include internal terms through $L_0\le L\le M L_0$. Write $H=1+N_I$ and $\|Y\|_H=\|H^{-1/2}YH^{-1/2}\|$. Assign $F=T+i\subset I$ to the least dyadic $j\ge\ell_T$ and grid cell $[a,a+j)$ containing $i$. On $J=I\cap[a-2j,a+4j)$ put, for $\alpha=(j,a)$,
\[
 A_\alpha^+=\sum_{F\mapsto\alpha}c_T|F\rangle\langle0^J|,\qquad
 S_\alpha^+=\sum_{F\mapsto\alpha}(c_T/k_T)|F\rangle\langle0^J|.
\]
Use identity on spectators. Add the adjoint for $A_\alpha$, subtract it for $S_\alpha$, and sum to $A,S$. Thus $[S,N_I]=-A$. At most $j$ anchors occur, each receiving column norm $\le\sqrt r j_r$ from span $r$. Hence
\[
 \|A_\alpha\|+\max_\pm\|H^{\pm1/2}S_\alpha H^{\mp1/2}\|
 \le C b_j^*,\quad b_j^*=\sum_{r\ge j/2}\sqrt{jr}\,j_r,\qquad
 \sum_{j\ {\rm dyadic}}b_j^*\le C b ,
\]
since $1/k_T$ absorbs either weight ratio at any spectator count.

We claim $V_I=A+Q$ with $\|Q\|_H\le C_M b$. Old excited-to-excited blocks cost at most $2j_r N_{\rm old}$ as absolute forms, summing to $2bN_I$. Complete the creation columns with missing starts, retaining patterns contained in $I$ on the clipped old window. The $\le2(r-1)$ crossing starts and, for $r>L$, at most $l$ additional internal starts cost $O_M(B)$ in norm since $l/L\le M$. Move each column to the first dyadic scale at least $r$, splitting by at most two anchor cells. Then move shorter patterns down to children until they reach their assigned scale. For a move from window $J_1$ to $J_2$, each of its patterns lies in both. The two columns send the joint vacuum to the same vector, and their adjoints annihilate it. Each move plus adjoint therefore changes an operator by a difference killing the vacuum of the union and costing at most twice the group norm times the count on that union as a form. The first move costs $O(rj_r)$ per site summed over starts. At later parent scale $j$ only boundedly many parents cover a site, each with $O(r)$ old starts. For each parent the sum over starts of squared moved column norms is $\le j j_r^2$, since a given original basis pattern places its first defect in this parent for at most $j$ starts. Thus the cost per site at this scale is $O(\sqrt{jr}j_r)$, summing geometrically to $O(rj_r)$. Equal patterns now use identical vacuum projections. Summability gives the claim for infinite lists.

For any subcollection in a working interval of size $w$ at scales $O(w)$ with $H_w=1+N_w$,
\begin{equation}\label{eq:local}
 \|A\|_{H_w}+\|S H_w^{-1/2}\|+\|H_w^{1/2}S H_w^{-1}\|\le C\sqrt{wD}.
\end{equation}
For $A$ merge upwards on the grid, clipping to the working interval. Distinct patterns anchored in one cell have summed squared amplitudes weighted by $1/k_T$ at most $jD$. Conditioning on spectators gives form norm $\le\sqrt{jD}$ for the merged column plus adjoint. Enlarging to a parent changes it by a form of norm $\le2\sqrt{jD}$ killing the union vacuum. There $1+N\le2N$ on the complement, so the cost is $C\sqrt{jD}N_{\rm parent}$. Bounded overlap per scale and geometric summation up to size comparable with $w$, where boundedly many groups remain, give the first estimate.

For $S^+$ fix an output with $z\ge1$ defects. Eligible $F$ consist of all output defects in their window. Intersecting eligible sets are nested. A pattern assigned at scale $j$ lies within $[a,a+2j)$ before clipping, at least $2j$ from either outer edge of the enlarged window. A smaller or equal scale pattern sharing a defect with it lies entirely in that enlarged window. All the defects of the output in this window belong to the larger pattern, proving the inclusion even after clipping. The family has at most $2z-1$ members by adjoining the root and singletons and counting branching vertices. With $k=|F|$, $y=z-k$,
\[
 \sum_F\frac1{k(y+1)}\le C,\qquad \sum_F\frac{z+1}{k(y+1)^2}\le C .
\]
Below half size use cardinality, above it use at most one set per size (for the first sum the harmonic sum is divided by $z$). Apply Cauchy to the output amplitude with these weights respectively for $S^+$ and $H_w^{1/2}S^+$. Summing outputs costs at most $wD$ times input weights $y+1,(y+1)^2$. For annihilation first use $\sum_F|c_T|^2/k\le wD$ at the smaller output, then sum back at the larger input. The remaining sums of $1/k$ and $(y+1)/k$ are bounded by $2z$ and $2z(z+1)$. This proves \eqref{eq:local}.

Group overlapping commutators by the larger window index $\alpha$, resolving ties once and including self terms. Both orderings lie in a padded interval $R_\alpha$ of size comparable with $j$ clipped to $I$, with bounded overlap per scale. For $[S_\alpha,A_{\rm small}]$ combine the conjugated norm bound with \eqref{eq:local}. For $[S_{\rm small},A_\alpha]$ pair $S_{\rm small}\psi$ with $A_\alpha\psi$. Each Hermitian group has local form norm $\le a_j=C b_j^*\sqrt{jD}$. After removing its vacuum diagonal, splitting off the local vacuum bounds its absolute form by
$C a_j(\langle N_{R_\alpha}\rangle_\psi+\|\psi\|\sqrt{\langle N_{R_\alpha}\rangle_\psi})$,
also with entangled spectators. Cauchy over $O(l/j)$ groups gives total form norm $O(b_j^*\sqrt{lD})$ per scale. On the vacuum $S|0\rangle$ and $A|0\rangle$ have coefficients $c_T/k_T$ and $c_T$ on each placed nonempty pattern. Since $S^*=-S$, the commutator expectation is $-2D_I$. Thus
\begin{equation}\label{eq:comm}
 \|[S,A]+2D_I I_{\rm id}\|_H\le C b\sqrt{lD},\quad
 D_I=\sum_{\emptyset\ne F\subset I}|c_{T(F)}|^2/|F|,\quad 0\le lD-D_I\le b^2 ,
\end{equation}
the last bound by counting missing starts.

\subsection{Rotating the readout and restoring bonds}
Keep $U_z=e^{-zS/h}$ fixed with respect to the field, $0\le z\le1$, $U=U_1$, $e_I=\sqrt{lD}/h\le C_M\eta$. Differentiate the $H$ form using $[S,H]=-A$ to get $\|H^{1/2}U_z^{\pm1}H^{-1/2}\|\le e^{Ce_I}$. Integrating with $S$ acting first gives $\|H^{1/2}(U_z^{\pm1}-1)H^{-1}\|\le C_M e_I$ by \eqref{eq:local}. Direct integration yields
\begin{align*}
 U(-hN+A)U^*&=-hN-h^{-1}\int_0^1 z U_z[S,A]U_z^*\,dz,\\
 UNU^*&=N+A/h-h^{-2}\int_0^1(1-z)U_z[S,A]U_z^*\,dz .
\end{align*}
After removing the affine scalar $D_I/h+tD_I/h^2$ the rotated log is
\[
 (-h+t)N+t A/h+UQU^*+R_0+tR_1,\qquad
 \|R_0\|_H+h\|R_1\|_H\le C_M b e_I,\quad \|UQU^*\|_H\le C_M b .
\]
In particular the scalar shifts the density without contributing curvature.

For finitely many bounded form perturbations and bounded complex parameters the real part is at most $-hN+C_M H$. Its exponential trace is bounded by $e^{C_M}(1+e^{-h+C_M})^l=O_M(1)$. The unperturbed trace is at least one. Trace H\"older and Cauchy give bounded log differences on smaller discs, also for two half exponentials with independent fields. Take small $t$ since $A/h$ has bounded form norm. Expand in the $O_M(b)$ terms to first order with error $O_M(b^2)$ through two derivatives. Dropping $tA/h$ in this linear coefficient and discarding $R_i$ costs $O_M(b\eta)$. The diagonal of $UQU^*-Q$ on count $k$ strings costs $\le C_M b e_I(1+k)^{3/2}$ by the two unitary bounds. The corresponding absolute thermal moments stay bounded on the small disc. The diagonal of $Q$ equals that of $V_I$.

For the remaining product source $N+A/h$, terms linear in $A$ vanish. Its added curvature is
\[
 \frac2{h^3}\sum_{\emptyset\ne F\subset I}\frac{|c_{T(F)}|^2}{|F|}
 (1-s)^{|J(F)|}(1-e^{-h|F|})\le2D_I/h^3
\]
by the logarithmic mean since each transition determines its flipped set. Restoring the scalar gives cell derivatives $l(s+d),l a_s$ plus internal product derivatives within $C_M\mathcal E$, $\mathcal E=b^2+b\eta+\eta^2/h$. For the mixed derivative of the log two-half trace the baseline is $l a_s/4$ and the error $O_M(b+\eta)$ by the same discs. At coincidence that derivative equals the squared Hilbert--Schmidt norm of the normalized root derivative by factoring out the separate normalizations.

Restore bonds through $L$ between length-$L$ cells, allowing a partial last cell. Use the original bonds here, keeping the vacuum scalar separately. Their norms remain $\le B$ after rotation and the scalar drops out of the field derivatives. Multiply bonds by $w/B$ and divide out cell traces. For a fixed ordered list of insertions the intervening exponential factors have nonnegative time lengths adding to one. On every touched cell apply Schatten H\"older with exponents reciprocal to those lengths, using the real-part estimate above and the lower bound for the unperturbed cell denominator on the small discs. This costs a constant per touched cell, including in a partial last cell. In the ordered exponential series disjoint runs of occupied bonds factor by summing time interleavings. A run of $k$ bonds has weight at most $C_M^{k+1}(e^{|w|}-1)^k$ by H\"older and the multiplicity factorials, also for two halves since the time lengths sum to one. For the normalized prefix trace $P_i$ through cell $i$, a terminal run of $k$ bonds contributes its weight times $P_{i-k-1}$, with empty prefix one. In $P_i/P_{i-1}$ division thus costs $\le2^k$ inductively if earlier ratios are within $1/2$ of one. Small fixed $|w|$ closes induction. Taylor beyond first order at $w=B$ costs $O_M(B^2)$ per cell including derivatives. For the scalar log the first-order bond expectation can use the product and undo the test rotation at cost $O_M(B(b+\eta))$ by the disc bounds and the same basis estimates. This restores exactly the omitted product starts.

With $s_t=\operatorname{logistic}(\operatorname{logit}s+t)$ we have proved at zero for each fixed $M$ and $L_0\le L\le M L_0$,
\begin{equation}\label{eq:initial}
 f_L'=s+d+\partial_t\E_{s_t}V_{\le L}+O_M(\delta\mathcal E),\qquad
 f_L''=a_s+\partial_t^2\E_{s_t}V_{\le L}+O_M(\delta\mathcal E).
\end{equation}
The expectation is of diagonals per site. On isolated length $n$ use internal starts and errors $C_M(1+n/L_0)\mathcal E$ before division, or $C_M(1+n/L_0)(b+\eta)$ for the mixed comparison. Product derivatives per site cost $O_M(Bs)$ since $rs$ is bounded and nonvacuum count moments of orders one and two are $O_M(rs)$. The same bounds hold on fixed compact real tilt intervals by replacing $h$ by $h-t$ since $s_t+D/(h-t)^2\asymp\delta$ and only bounded length ratios entered the estimates.

\subsection{Spans beyond the initial cells}
Start with scalar curvature $\le C_0(1+n/L_0)/2$ on every isolated length $n$ with a real field margin by \eqref{eq:initial}. Add dyadic bands $(R/2,R]$, $R=2^j L_0$, in span order. For band charge $k_j$ the integrated insertion norm per start cell is $\le C k_j$. Use fields $N_i/\sqrt{R\delta}$ on $R$-cells. Reserve a real margin $c/\sqrt{R\delta}$ per band with fixed multiplicity for simultaneous fields. Their sum fits the initial margin for small $c$.

At any partial stage isolate the field cells by cutting boundary bonds and deleting the current band inside them. This changes real logs by $O(B+k_j)$ also at tilted fields. Center at the isolated preceding means. The previous curvature bound controls the centered increments, including partial cells. In fact for a field cell of length $w\le R$ the quadratic cost is bounded by $C_0(1+w/L_0)|z|^2/(R\delta)$ at normalized argument $z$. This is uniformly bounded since $R\delta\ge1$. In a two-half trace center each half at its isolated mean and use H\"older for the two majorants. The loss from deleting the band is paid at both ends of an increment and does not require bounds on derivatives of an exterior state. These are the disc hypotheses of Lemma~\ref{l:sort}, allowing one additional contraction. Apply its separated derivative estimate to one interaction and one or two sources, also in separate halves. Restoring scales costs on length $n$ at most
\[
 C k_j(1+n/R)(\sqrt{R\delta}+R\delta)\le C' k_j(1+n/L_0),
\]
since a nonempty stage has $n>R/2$. Fix $C_0$ first then $B$ small to close the induction by summation. Thus tails cost $C\delta$ per charge in first and second pressure derivatives. Since $b\le4B+h\sqrt\delta\,\eta$ and $h\sqrt\delta\to0$, we obtain the first assertion of Lemma~\ref{l:rare}. Indeed $\delta b\eta\le4B\delta\eta+h\sqrt\delta\,d$ and $\delta b^2\le32B^2\delta+2h^2\delta\,d$.

Suppose now $d=O(B\delta)$, so $\eta=O(\sqrt B)$ and $\mathcal E=o(B)$. At any stage of maximum span $r$ with $r\delta\to\infty$ and any contraction $W$ in an $r$-interval,
\[
 |\partial_W\partial_t\log Z|=O(\sqrt{r\delta}),\qquad
 \limsup |\partial_W\partial_t^2\log Z|/(r\delta)\le\kappa .
\]
Indeed align $r$-cells with the mark. The same normalized discs work since $r$ is comparable with the current band size. At each fixed offset cut both boundaries at cost $O(B)$ by an additional insertion. Summable gap domination leaves the isolated normalized derivative with field $N_I/\sqrt{r\delta}$. Split into $k$ almost equal pieces with $k\to\infty$ so slowly that $kB\to0$ and $r\delta/k\to\infty$. At fixed normalized real tilt this costs $o(1)$ in trace norm. Uniform normalized Taylor bounds follow from the curvature induction on isolated intervals by the centered trace argument. On a piece of length $w$ the BKM curvature for $N_w/\sqrt{w\delta}$ tends to one and the squared root derivative norm to $1/4$ by \eqref{eq:initial} and the band bounds, since $s/\delta\to1$. Consequently all limiting root mass is at frequency zero, because $4\tanh(x/4)/x$ is uniformly below one away from zero. More explicitly, the integral of $1-4\tanh(x/4)/x$ against the piece BKM measure tends to zero. The piece sizes need only satisfy $w\delta\to\infty$, and the estimates hold for both possible sizes. Their root measures therefore converge weakly, including their masses, to $\tfrac14\delta_0$. Apply the elementary reduction at the end of Appendix~\ref{a:signed} with $a=1$, choosing the number of pieces slowly enough for the cuts and the replacements simultaneously. This controls all signed tests and gives $\kappa$.

Since $\kappa<3/e$, a sequence violating a strict gap beyond every fixed $M L_0$ would contradict this last estimate. The first derivative adjustment there costs $O(1/\sqrt{r\delta})$ in units $(r-1)\delta$. Integrate over the remaining spans at the fixed field, counting at most $n$ starts each before passing to pressure. In \eqref{eq:initial} subtract $(1-2s)(p-s)$ and add $(p-s)^2$ to compare with $a_p$. Here $p-s=O(B\delta)$ and $s\sim\delta$, so replacing $-(1-2s)d$ by $-d$ costs $o(Bp)$. This proves \eqref{eq:rare}, with the equality version by the absolute band estimate.

\begin{samepage}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.

Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.
\end{samepage}


\begin{thebibliography}{99}
\bibitem{nag} H. Nagaoka. The exponential family of Markov chains and its information geometry. \arx{1701.06119v1}.
\end{thebibliography}
\end{document}